\documentclass[11pt]{amsart}
\usepackage[margin=1.13in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\usepackage{xurl}
\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.16}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\MV}{\mathrm{MV}}

\title[The algebraic degree of the biggest little polygon]{On the algebraic degree of the area of the biggest little polygon}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\smallskip
  \begingroup\centering\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}\par
  \endgroup}
\makeatother

\begin{document}
\begin{abstract}
The largest area of a unit-diameter polygon with $n=2h+2$ sides is an algebraic number whose degree is at most the number $N_h$ of complex critical points of the underlying optimization problem (when these are finite in number), with equality for $6$ to $14$ sides and, from numerically reconstructed polynomials, for $16$ to $20$ sides ($N_h=10$, $42$, $152$, $526$, $1762$, $5806$, $18884$, $60846$ for $h=2,\dots,9$). We study $N_h$ for general $h$. In the polygon's rotation invariants, the critical equations become a chain of $h+1$ cubics, each involving at most three consecutive invariants. We prove that these cubics define a curve of degree $3^{h+1}$ with no multiple components, and determine all of its branches at infinity in closed form via a combinatorial rule marking each corner as active or a break. The growth of the last side along these branches yields the exact count $D_h$ of critical points for a generic direction of the last side, with generating function
\[ \sum_{h\ge0}D_hx^{h+1}=\frac{x\,(1-3x^2)\sqrt{1-x}}{(1-3x)^{3/2}\sqrt{(1+x)(1-x-4x^2)}}, \]
so $D_h\sim\frac{2}{\sqrt\pi}\,3^h\sqrt h$ and $N_h\le D_h$. In the other direction, Morse theory on a compact manifold whose Betti numbers we compute gives $N_h\ge2^{h-1}$ whenever the real critical points are nonsingular, which holds for $h\le10$.

The gap $D_h-N_h$ comes from critical points escaping to infinity as the last side approaches the required direction. Each segment (a maximal group of active corners joined by like breaks) carries an explicit integer constant, and critical points escape precisely along the branches that have no active corners, or that begin and end with a break and on which both the exponents and these constants cancel. Let $s_h$ be half the number of such branches, and $x_h$ the number on which the second term in the expansion of the last direction also vanishes ($x_h=0$ for $h\le12$, $x_{13}=8$). We prove that the critical points are finite in number for $h\le12$ and, using a first-variation formula for the area along the branches, that $N_h\le D_h-s_h-x_h$ whenever they are finite in number. Together with certified numerical solutions, this gives $N_h=D_h-s_h$ for $h\le10$ (including $N_{10}=194490$ for $22$ sides); for $24$ sides, numerical continuation finds $D_{11}-s_{11}=617610$ solutions. We conjecture that $N_h=D_h-s_h-x_h$ for all $h$, predicting $1950320$ and $6130026$ for $26$ and $28$ sides.
\end{abstract}
\maketitle

\section{Introduction}

A polygon is \emph{small} if its diameter is $1$. For odd $n$ the regular $n$-gon has the largest area
among small $n$-gons (Reinhardt~\cite{Reinhardt}). For even $n\ge 6$ it does not (already noted in \cite{Reinhardt}),
and the optimal area is an algebraic number of high degree: $10$ for the hexagon
(Graham~\cite{Graham}), $42$ for the octagon (the optimal octagon was found in \cite{AHMX} and the polynomial, for the axially symmetric octagon, in \cite{AHS}), $152$ for the decagon \cite{Hurst,OEIS}, and $526$, $1762$,
$5806$, $18884$ for $12$, $14$, $16$, and $18$ sides \cite{BLP} (for $12$ sides see also \cite{OEIS12}). For $20$ sides we find that it is $60846$ (Section~\ref{sec:poly20}). (From the octagon on, these polynomials are those of the mirror-symmetric polygon, which is the optimal one; see below.) In each of these cases the minimal
polynomial has been computed, and its degree equals the number of complex solutions of the equations
satisfied by a critical point. In the terminology of Nie and Ranestad \cite{NR}, this number is the algebraic degree of the underlying optimization problem. This number roughly triples with each pair of sides, which limits such computations.
In this paper we study the \emph{number} of critical points for all $h$.

Write $n=2h+2$ with $h\ge2$. By Foster and Szab\'o \cite[Theorem~4]{FS}, in an optimal small $n$-gon the pairs of vertices at
distance $1$ form a cycle through $n-1$ vertices together with one pendant edge. For $n\ge8$ the optimal
polygon is unique up to Euclidean motions and reflection \cite[Theorem~1]{Trela}, and it is symmetric in the line of the pendant edge. Indeed, its mirror image, with the vertices of the cycle labeled in the reverse order, is again optimal, so it has the same labeled radial data \cite[Theorem~3 and Section~7]{Trela} and differs from the polygon by an orientation-preserving motion \cite[Lemma~9]{Trela};
hence an orientation-reversing isometry maps the polygon to itself, fixing the vertex of the cycle on the pendant edge and the pendant vertex, and such an isometry is a reflection in the line of the pendant edge. For $n=6$ the symmetry of the optimal hexagon is stated in \cite{Graham}, where the proof is omitted; proofs are given in \cite{Yuan} and \cite[Section~2]{AHS}. The area is then a function of the $h$ directions of the sides of half the cycle,
subject to one closing condition, and its critical points satisfy a polynomial system in $2h+1$ unknowns (Section~\ref{sec:energy}). We write $N_h$ for the number of isolated complex solutions of this system.

The system has rational coefficients. If the optimal polygon is an isolated solution, which is the case when the solutions are finite in number, its coordinates are algebraic, each of its Galois conjugates is again an isolated solution, and the area is a polynomial with rational coefficients in the coordinates; so the degree of the optimal area is at most $N_h$. The optimal polygon is known to be an isolated solution for $8\le n\le64$. For these $n$, Ayala Hoffmann and L\'opez Guti\'errez \cite[Theorem~7.1]{AL} prove, using interval arithmetic, that some small $n$-gon with the above diameter graph is a strict local maximum of the area with a negative definite reduced Hessian. Because the uniqueness proof of \cite{Trela} uses only local maximality and the diameter graph, this polygon is the optimal one, and hence mirror-symmetric. Its Hessian remains negative definite on the mirror-symmetric variations, so it is a nonsingular solution by Proposition~\ref{prop:variational}.
Equality holds exactly when the areas of the $N_h$ isolated critical points are distinct and form a single Galois orbit, that is, when the eliminant of the area (the polynomial whose roots are the areas of the critical points) is irreducible of degree $N_h$. This is the case for the polynomials computed for $2\le h\le8$ \cite{BLP} and for $h=9$ (Section~\ref{sec:poly20}). (For $h=1$, the optimal area $\frac12$ is achieved by every small quadrilateral with perpendicular unit diagonals, including the square, and is rational while $N_1=2$; the two critical points of the pendant-edge system are a kite and a dart of area $\frac12$.)
\begin{conjecture}\label{conj:degree}
For every $h\ge2$ the largest area of a small polygon with $2h+2$ sides is an algebraic number of degree $N_h$.
\end{conjecture}
\noindent The conjecture concerns the irreducibility of the eliminant of the area, which we do not study. The subject of the paper is the number $N_h$, which is the degree of the area for $2\le h\le9$ (for $h\ge7$ with the reservation of Section~\ref{sec:poly20}), an upper bound for it when the critical points are finite in number, and conjecturally the degree in general.

\subsection*{The structure of the equations}
Trela \cite{Trela} observed that the critical equations have a conserved quantity, which we call the \emph{energy} $E$: at every corner $v_i$ of the half-cycle, $2|v_i|^2+u_{i-1}\cdot u_i=E$, where $u_i=v_{i+1}-v_i$.
Dropping the condition that fixes the direction of the last side leaves a one-parameter family of solutions, which we call \emph{chains}; the critical points are the chains whose last side has the right direction.
Our first result describes this family through the rotation invariants $c_i=u_{i-1}\cdot u_i$.

\begin{theorem}[Sections~\ref{sec:gram}, \ref{sec:curve}, and~\ref{sec:infinity}]\label{thm:A}
In the unknowns $(y_0^2,E,c_1,\dots,c_h)$ the chain equations become $h+1$ cubic equations, each involving at most three consecutive $c_i$. For every $h$ they define a curve $G$ of degree exactly $3^{h+1}$, all of whose components have multiplicity $1$ in the intersection of the cubics, and on which the energy is a finite map.
The map from chains to $G$ is finite and surjective, and two-to-one outside a finite set. So a generic value of the energy is taken by exactly $3^{h+1}$ points of $G$ and by exactly $2\cdot3^{h+1}$ chains.
\end{theorem}

\subsection*{The generic count}
Since $E$ is a finite map on the curve of chains, the number of chains on which the last direction $z_h$ takes a given value can be read off from the growth of $z_h$ along the
branches of the curve as $E\to\infty$ (Lemma~\ref{lem:poles}). We determine these branches for every $h$. They are described by the following \emph{run model}: each of the $h+1$ corners is either \emph{active} or a \emph{break}; a set $R$ of active corners is carried by $2^{h+1-|R|}$ branches of $G$; maximal runs of
active corners carry signs, all choices of signs being equally frequent; and a run of $k$ corners with sign $\sigma$ contributes $\sigma\ell$ to the growth exponent of $z_h$, where $\ell=k$ minus one half for each end of the run that is not an end of the chain. A single break between two runs is \emph{like} or \emph{unlike} according as the two runs have the same sign or opposite signs, and runs joined by like breaks form a \emph{segment}.
Let $D_h$ be the number of chains whose last side has a generic direction.

\begin{theorem}[Theorem~\ref{thm:runs}, Corollary~\ref{cor:D}, Proposition~\ref{prop:genfun}]\label{thm:B}
For every $h\ge1$,
\begin{equation}\label{eq:introformula}
 D_h=\sum_{\emptyset\ne R\subset\{0,\dots,h\}}2^{\,h+1-|R|}\;\mathbb E\,\Bigl|\sum_{\text{runs }r\text{ of }R}\sigma_r\ell_r\Bigr|,
\end{equation}
where the expectation is over independent fair signs $\sigma_r=\pm1$ on the runs of $R$. Equivalently,
with $D_0=1$,
\[ \sum_{h\ge0}D_hx^{h+1}=\frac{x\,(1-3x^2)\sqrt{1-x}}{(1-3x)^{3/2}\sqrt{(1+x)(1-x-4x^2)}},\qquad\text{so that}\qquad D_h\sim\frac{2}{\sqrt\pi}\,3^h\sqrt h. \]
The number of isolated critical points satisfies $N_h\le D_h$.
\end{theorem}
The proof solves, in closed form, the systems of leading terms of the cubics along every branch; the degree $3^{h+1}$ of the curve shows that no branch is missed. The signs of the runs come from the identities that govern the lift of a point of $G$ to a chain.
The factor $\sqrt h$ has a simple origin: the last direction is a product of rotation factors that grow or decay with independent signs from run to run, so its exponent performs a random walk.
The bound $N_h\le D_h$ holds without any hypothesis on the critical points. It is smaller than the B\'ezout bound $4^h$ of the original equations for every $h\ge2$ in Table~\ref{tab:formula}, and it grows at the exponential rate $3$, which is conjecturally the rate of $N_h$ (Conjecture~\ref{conj:asym}).

\subsection*{A lower bound}
\begin{theorem}[Theorem~\ref{thm:morse}]\label{thm:C}
The real critical points are the critical points of the area on a compact manifold $M_h$ of dimension $h-1$ whose Betti numbers add up to $B_h=2^h$ for odd $h$ and $2^h-\binom{h}{h/2}$ for even $h$.
If all real critical points are nonsingular solutions, then $N_h\ge B_h\ge2^{h-1}$.
\end{theorem}
The hypothesis holds for $h\le10$ (Section~\ref{sec:numerics}). This bound grows at the exponential rate $2$, and the method cannot give more, because it counts real critical points, whose number roughly doubles at each step (Table~\ref{tab:counts}).

\subsection*{The lost chains and the value of \texorpdfstring{$N_h$}{N\_h}}
The direction required by the polygon problem is not generic: as the direction of the last side tends to it, some of the $D_h$ chains escape to infinite energy. These \emph{lost chains} run along branches on which $z_h\to-1$, and to find them one needs the limit of $z_h$ along the branches on which it neither grows nor decays.
We determine them. Each segment of a branch (active corners joined by like breaks) carries an explicit integer constant $K$ (Proposition~\ref{prop:K}). On a branch whose first and last corners are breaks and on which $z_h$ neither grows nor decays, the limit of $z_h^2$ is the product of the squares of these constants, with exponents given by the signs of the segments; if the first and last corners are both active, the limit is negative; and if exactly one of them is active, $z_h$ grows or decays.

\begin{theorem}[Section~\ref{sec:lost}]\label{thm:lostintro}
The branches of $G$ along which $z_h^2\to1$ are those whose first and last corners are breaks and on which the exponents and the constants of the segments both cancel, $\sum_s\sigma_s\ell_s=0$ and $\prod_sK_s^{\sigma_s}=1$. Let $s_h$ be half their number. If the critical points are finite in number, then
\[ N_h\le D_h-s_h, \]
with equality if the critical points are nonsingular solutions and the lost chains escape at the slowest possible rate, $|z_h+1|\asymp|E|^{-1/2}$. For $h\le12$ the critical points are finite in number.
A lost chain on which $z_h$ is not identically $-1$ escapes at this rate if and only if $\Omega\ne0$, where $\Omega$ is a sum of explicit algebraic numbers attached to the sets of consecutive breaks of the branch (Theorem~\ref{thm:second}, Proposition~\ref{prop:gaps}). This is the case on every lost chain for $h\le12$, and for every $h$ on the lost chains whose second corner is active or which have no active corner; for $h=13$ it fails on exactly $8$ lost chains.
\end{theorem}
The numbers $s_h$ are given in Table~\ref{tab:formula}. By the theorem, $N_h\le D_h-s_h$ for $h\le12$, with equality when the critical points are nonsingular solutions.
For $h\le10$ there are $D_h-s_h$ solutions certified by interval arithmetic to be distinct and nonsingular, so that $N_h=D_h-s_h$ and every critical point is a nonsingular solution; in particular $N_{10}=194490$. For $h=11$ a numerical computation finds $D_{11}-s_{11}=617610$ solutions (Section~\ref{sec:numerics}).

The number $\Omega$ is the coefficient of the second term of $z_h^2$, and for $h\ge13$ it can vanish; the first instance is $\sqrt3+1-\sqrt3-1=0$. Let $x_h$ be the number of lost branches with $\Omega=0$. On the lost chains of these branches $|z_h+1|=O(|E|^{-3/2})$, because the area of the configuration, continued along the chains, has minus the energy as its derivative with respect to the direction of the last side (Lemma~\ref{lem:area}); hence
\[ N_h\le D_h-s_h-x_h \]
when the critical points are finite in number. Numerical computations for $13\le h\le21$ indicate that the rate on these chains is exactly $\frac32$ (Section~\ref{sec:area}), which leads to the conjecture
\[ N_h=D_h-s_h-x_h \]
(Conjectures~\ref{conj:lost} and~\ref{conj:nondeg}); here $x_h=0$ for $h\le12$ and $x_{13}=8$.
Given a uniform bound for the rates and the nonsingularity of the critical points, $N_h$ has the asymptotics of $D_h$ (Corollary~\ref{cor:asym}); in particular $N_h/N_{h-1}\to3$.
Finally, $D_h$ equals the mixed volume of the critical system for every $h\le18$, and conjecturally for every $h$ (Conjecture~\ref{conj:generic}).

\begin{table}[ht]
\begin{tabular}{rrrrrrl}
\toprule
$h$ & sides & $D_h$ & $s_h$ & $x_h$ & $D_h-s_h-x_h$ & $N_h$\\
\midrule
1 & 4 & 4 & 2 & 0 & 2 & 2\\
2 & 6 & 14 & 4 & 0 & 10 & 10\\
3 & 8 & 50 & 8 & 0 & 42 & 42\\
4 & 10 & 170 & 18 & 0 & 152 & 152\\
5 & 12 & 570 & 44 & 0 & 526 & 526\\
6 & 14 & 1876 & 114 & 0 & 1762 & 1762\\
7 & 16 & 6106 & 300 & 0 & 5806 & 5806\\
8 & 18 & 19674 & 790 & 0 & 18884 & 18884\\
9 & 20 & 62910 & 2064 & 0 & 60846 & 60846\\
10 & 22 & 199860 & 5370 & 0 & 194490 & 194490\\
11 & 24 & 631574 & 13964 & 0 & 617610 & 617610 (numerical)\\
12 & 26 & 1986800 & 36480 & 0 & 1950320 & \\
13 & 28 & 6226058 & 96024 & 8 & 6130026 & \\
14 & 30 & 19445920 & 254840 & 16 & 19191064 & \\
15 & 32 & 60560798 & 681028 & 56 & 59879714 & \\
16 & 34 & 188129858 & 1829374 & 112 & 186300372 & \\
17 & 36 & 583119650 & 4931624 & 328 & 578187698 & \\
18 & 38 & 1803851508 & 13329304 & 648 & 1790521556 & \\
\bottomrule
\end{tabular}
\smallskip
\caption{The generic count $D_h$ of Theorem~\ref{thm:B}, which is an upper bound for $N_h$; the number $s_h$, which is half the number of lost chains (Theorem~\ref{thm:lostintro}), and the number $x_h$ of lost chains on which the second term vanishes; the value $D_h-s_h-x_h$, which is an upper bound for $N_h$ when the critical points are finite in number and is conjecturally equal to $N_h$; and the values of $N_h$ that are proved ($h\le10$) or found numerically ($h=11$); see Table~\ref{tab:counts}. In all eighteen rows $D_h$ is also the mixed volume of the critical system.}\label{tab:formula}
\end{table}

\subsection*{Status of the results}
Theorems~\ref{thm:A}--\ref{thm:lostintro} are proved under the hypotheses stated, and so are the finiteness of the set of critical points for $h\le12$ and the bound $N_h\le D_h-s_h-x_h$ for finitely many critical points (Corollary~\ref{cor:area}, \eqref{eq:Nbound2}, Proposition~\ref{prop:finite}); without the hypothesis of finiteness, Proposition~\ref{prop:finite} gives the weaker bound $N_h\le D_h-s_h+\frac12x_h$ for the isolated critical points. The proofs do not depend on computations, with one exception: the statements about $h\le12$ and $h=13$, and the values of $x_h$, rest on a finite enumeration of words in exact arithmetic.
The values $N_h=D_h-s_h$ for $h\le10$ rest in addition on numerical solutions certified by interval arithmetic. For $h=11$ the equality $N_h=D_h-s_h$ is supported by a numerical count of the critical points, and the equality $N_h=D_h-s_h-x_h$ is a conjecture for $h\ge12$.
That the degree of the area is $N_h$ for $16$, $18$, and $20$ sides rests on polynomials reconstructed from numerical roots (\cite{BLP} and Section~\ref{sec:poly20}), and the equality of $D_h$ with the mixed volume for $h\le18$ is a computation.
The equality of $D_h$ with the mixed volume for $h>18$ and the asymptotics of $N_h$ are also conjectures. We have no unconditional exponential lower bound for $N_h$.

The conserved energy, the ``radial variables'' $|v_i|^2$, and a reconstruction of the real optimal polygon from them are due to Trela \cite{Trela}, who uses them to prove uniqueness of the maximizer. The contribution of this paper is the algebraic form of the resulting equations over
the complex numbers, the curve they define, and the counts that follow from it.

\subsection*{Organization}
Sections~\ref{sec:energy} and~\ref{sec:gram} set up the equations and the chain of cubics. Section~\ref{sec:curve} proves that it defines a curve of degree at most $3^{h+1}$, with equality when multiplicities are counted, and Section~\ref{sec:morse} the lower bound.
Section~\ref{sec:infinity} determines the branches at infinite energy and proves the formula for the generic count, and Section~\ref{sec:lost} determines the lost chains, their escape rates, and the resulting bounds on $N_h$. Section~\ref{sec:numerics} describes the computations on which the numerical statements rest, and Section~\ref{sec:conj} lists open problems.

\section{The energy form of the critical equations}\label{sec:energy}

Let $v_0,v_1,\dots,v_{2h}$ be the vertices of the cycle of unit diagonals and $p$ the pendant vertex, at distance $1$ from $v_0$. We use coordinates in which the
mirror line is the $y$-axis, so that
$v_0=(0,y_0)$, $p=(0,y_0+1)$, and $v_{2h+1-k}$ is the mirror image of $v_k$ (indices modulo $2h+1$; in particular
$v_{-1}$ and $v_{h+1}$ are the mirror images of $v_1$ and $v_h$). Put $u_i=v_{i+1}-v_i$, and let $t$ be the $y$-coordinate of $u_0$. The origin is the point of the mirror line for which the critical equations take the form below; these are the momentum-centered coordinates of \cite[Section~4]{Trela}, and the equations are derived in Proposition~\ref{prop:variational}.
The critical equations are, as in \cite{BLP},
\begin{align}
|u_i|^2&=1 && (0\le i\le h), \label{eq:unit}\\
(v_{i-1}+v_i+v_{i+1}+v_{i+2})\cdot u_i&=0 && (1\le i\le h-1), \label{eq:local}\\
(v_{-1}+v_0+v_1+v_2)\cdot u_0&=-(1-t)(1+2t). \label{eq:pendant}
\end{align}
For $i=h$, \eqref{eq:unit} says that $v_h$ has $x$-coordinate $\pm\tfrac12$; we write $\xi_h$ for this coordinate and normalize $\xi_h=\tfrac12$, so that $u_h=(-1,0)$. There
are $2h+1$ unknowns $y_0,v_1,\dots,v_h$ and $2h+1$ equations.

\begin{proposition}[Conserved energy; Trela \cite{Trela}]\label{prop:energy}
For $1\le i\le h$ put $E_i=2|v_i|^2+u_{i-1}\cdot u_i$. Given \eqref{eq:unit}, equations
\eqref{eq:local} and \eqref{eq:pendant} hold if and only if
\[ E_1=E_2=\dots=E_h=2y_0^2-t. \]
\end{proposition}
\begin{proof}
For arbitrary points,
\[ E_{i+1}-E_i=2(v_{i+1}+v_i)\cdot u_i+u_i\cdot(u_{i+1}-u_{i-1})
 =(v_{i-1}+v_i+v_{i+1}+v_{i+2})\cdot u_i, \]
because $u_{i+1}-u_{i-1}=v_{i+2}-v_{i+1}-v_i+v_{i-1}$. Hence \eqref{eq:local} is $E_{i+1}=E_i$ for
$1\le i\le h-1$. The same identity with $i=0$ and $E_0:=2|v_0|^2+u_{-1}\cdot u_0$ gives
$E_1-E_0=(v_{-1}+v_0+v_1+v_2)\cdot u_0$. Writing $u_0=(x,t)$ with $x^2+t^2=1$, the mirror symmetry gives
$u_{-1}=(x,-t)$, so $E_0=2y_0^2+1-2t^2$, and \eqref{eq:pendant} becomes
$E_1=2y_0^2+1-2t^2-(1-t)(1+2t)=2y_0^2-t$.
\end{proof}

\begin{remark}
In \cite[Section~4]{Trela} the quantity $M_i=v_i\times P_i-|v_i|^2-\frac12d_{i-1}\cdot d_i$
is shown to be constant along the cycle away from the pendant vertex, and in momentum-centered coordinates this
becomes $|v_i|^2+C=\frac12\cos\gamma_i$ \cite[(17)]{Trela}, with the modified relation $|v_0|^2+C=\frac12\cos\theta$
at the marked vertex \cite[(18)]{Trela}. In our notation $C=-E/2$, $\cos\gamma_i=-u_{i-1}\cdot u_i$, and $\cos\theta=t$.
We include the short verification above because we start from the local form \eqref{eq:unit}--\eqref{eq:pendant} and assume mirror symmetry.
\end{remark}

\subsection*{Complex coordinates}
Identify the plane with $\C$ and write $u_k=z_k$ with $z_k\bar z_k=1$. To count complex solutions we
treat $w_k=1/z_k$ as an independent unknown in place of $\bar z_k$. With
\[ P_i=\ii y_0+z_0+\dots+z_{i-1},\qquad Q_i=-\ii y_0+w_0+\dots+w_{i-1}, \]
which stand for $v_i$ and $\bar v_i$, the system of Proposition~\ref{prop:energy} is
\begin{equation}\label{eq:zw}
\begin{aligned}
 z_kw_k&=1 && (0\le k\le h),\\
 2P_iQ_i+\tfrac12\bigl(z_{i-1}w_i+z_iw_{i-1}\bigr)&=E:=2y_0^2-\frac{z_0-w_0}{2\ii} && (1\le i\le h),\\
 P_hw_h+Q_hz_h&=-1, \qquad z_h=-1.
\end{aligned}
\end{equation}
The last line replaces ``$u_h=(-1,0)$ and $v_h$ has $x$-coordinate $\frac12$'' by the equivalent pair
``$2v_h\cdot u_h=-1$ and $u_h=(-1,0)$''. We call $2v_h\cdot u_h=-1$ the \emph{mirror condition}: it says
that $v_h$ and $v_h+u_h$ are equidistant from the origin. Unlike the \emph{direction condition} $z_h=-1$
it does not depend on the choice of axes.

\begin{definition}
A \emph{chain} is a point $(y_0,z_0,\dots,z_h,w_0,\dots,w_h)$ satisfying all equations of \eqref{eq:zw}
except the direction condition. The set of chains is the affine variety $W\subset\C^{2h+3}$. A
\emph{critical point} is a chain with $z_h=-1$, and $N_h$ is the number of isolated critical points.
\end{definition}
$W$ is cut out by $2h+2$ equations in $2h+3$ unknowns, so each of its irreducible components has
dimension at least $1$. Reflection in the mirror line, $z_k\mapsto -w_k$, $w_k\mapsto -z_k$ with $y_0$ fixed,
maps $W$ to itself; it exchanges $P_i$ and $-Q_i$. It sends $z_h=\zeta$ to $z_h=-1/\zeta$, so the reflection of a critical point is a chain but not a critical point.

\section{Rotation invariants and a chain of cubics}\label{sec:gram}

For a chain put, for $1\le i\le h$,
\[ \rho_i=P_iQ_i,\quad c_i=\tfrac12(z_{i-1}w_i+z_iw_{i-1}),\quad \sigma_i=\tfrac12(z_iw_{i-1}-z_{i-1}w_i),\]
\[ \alpha_i=P_iw_{i-1}+Q_iz_{i-1},\quad \gamma_i=P_iw_{i-1}-Q_iz_{i-1},\quad \beta_i=P_iw_i+Q_iz_i, \]
and $\rho_0=P_0Q_0=y_0^2$, $\beta_0=P_0w_0+Q_0z_0$. For a real configuration these are $|v_i|^2$, the
cosine and $\ii$ times the sine of the turn at $v_i$, $2v_i\cdot u_{i-1}$, $2\ii$ times the cross product of
$v_i$ and $u_{i-1}$ up to sign, and $2v_i\cdot u_i$.

\begin{lemma}\label{lem:ident}
For arbitrary $y_0$ and nonzero $z_k$ with $w_k=1/z_k$, with $\rho_{h+1}:=(P_h+z_h)(Q_h+w_h)$, and for $1\le i\le h$:
\begin{align}
\alpha_i&=\rho_i-\rho_{i-1}+1, & \beta_i&=\rho_{i+1}-\rho_i-1, \label{eq:ab}\\
\gamma_i^2&=\alpha_i^2-4\rho_i, & \sigma_i^2&=c_i^2-1, \label{eq:squares}\\
\beta_i&=\alpha_ic_i-\gamma_i\sigma_i, \label{eq:step}\\
0&=\alpha_i^2+\beta_i^2-2c_i\alpha_i\beta_i-4\rho_i(1-c_i^2), \label{eq:gram}
\end{align}
and $\beta_0=2y_0t$ with $t=(z_0-w_0)/(2\ii)$.
\end{lemma}
\begin{proof}
\eqref{eq:ab} follows by expanding $\rho_{i\pm1}=(P_i\pm z)(Q_i\pm w)$ with the appropriate $z,w$.
\eqref{eq:squares} is $(a+b)^2-(a-b)^2=4ab$ with $ab=\rho_i$, respectively $ab=1$. For \eqref{eq:step},
write $\tau=z_iw_{i-1}$, so $c_i=\frac12(\tau+\tau^{-1})$, $\sigma_i=\frac12(\tau-\tau^{-1})$, and
$\beta_i=P_iw_{i-1}\tau^{-1}+Q_iz_{i-1}\tau=\tfrac12(\alpha_i+\gamma_i)(c_i-\sigma_i)+\tfrac12(\alpha_i-\gamma_i)(c_i+\sigma_i)$.
Finally \eqref{eq:step} and \eqref{eq:squares} give
$(\alpha_ic_i-\beta_i)^2=\gamma_i^2\sigma_i^2=(\alpha_i^2-4\rho_i)(c_i^2-1)$, which rearranges to
\eqref{eq:gram}.
\end{proof}
Equation \eqref{eq:gram} is the vanishing of the Gram determinant of the three plane vectors
$v_i,u_{i-1},u_i$.

On a chain the energy equations say $\rho_i=\tfrac12(E-c_i)$ for $1\le i\le h$, the mirror condition says
$\beta_h=-1$, and $t=2y_0^2-E$. Substituting into Lemma~\ref{lem:ident} expresses everything through
the $h+2$ quantities $(\rho_0,E,c_1,\dots,c_h)$.

\begin{definition}\label{def:G}
Let $A=\C^{h+2}$ with coordinates $(\rho_0,E,c_1,\dots,c_h)$. Define polynomials on $A$ by
$\rho_i=\frac12(E-c_i)$, $\alpha_i=\rho_i-\rho_{i-1}+1$ for $1\le i\le h$,
$\beta_i=\rho_{i+1}-\rho_i-1$ for $1\le i\le h-1$, $\beta_h=-1$, $t=2\rho_0-E$, and
\begin{align*}
 F_0&=(\rho_1-\rho_0-1)^2-4\rho_0t^2,\\
 F_i&=\alpha_i^2+\beta_i^2-2c_i\alpha_i\beta_i-4\rho_i(1-c_i^2)\qquad(1\le i\le h).
\end{align*}
Let $G=V(F_0,\dots,F_h)\subset A$, and let $\pi\colon W\to A$ send a chain to
$\bigl(y_0^2,\;2y_0^2-\tfrac{z_0-w_0}{2\ii},\;c_1,\dots,c_h\bigr)$.
\end{definition}
Every $F_i$ has degree $3$. For $2\le i\le h-1$, $F_i$ involves only $E,c_{i-1},c_i,c_{i+1}$: it is a three-term recurrence
with parameter $E$,
\[ a^2+b^2+2c_i\,ab=2(E-c_i)(1-c_i^2),\qquad a=1+\tfrac12(c_{i-1}-c_i),\quad b=1+\tfrac12(c_{i+1}-c_i). \]

\begin{proposition}\label{prop:gram}
$\pi(W)\subset G$.
\end{proposition}
\begin{proof}
On a chain, $F_i=0$ for $i\ge1$ is \eqref{eq:gram}, using \eqref{eq:ab}, the energy equations, and (for
$i=h$) the mirror condition. $F_0=0$ is the square of $\beta_0=\rho_1-\rho_0-1$, the case $i=0$ of \eqref{eq:ab} (whose proof does not use $i\ge 1$), with $\beta_0=2y_0t$.
\end{proof}

\begin{lemma}[Reconstruction]\label{lem:finite}
The map $\pi\colon W\to G$ is surjective and finite. If $x\in W$ has $t(x)\ne0$ and $\gamma_i(x)\ne0$ for all
$1\le i\le h$, then $\pi^{-1}(\pi(x))$ consists of $x$ and its reflection in the mirror line, which are different.
\end{lemma}
\begin{proof}
Fix $g=(\rho_0,E,c)\in G$ and put $t=2\rho_0-E$. A chain over $g$ is built as follows. First, $y_0$ must satisfy
$y_0^2=\rho_0$ and $2y_0t=\rho_1-\rho_0-1$, where $\rho_1=\frac12(E-c_1)$. Since $F_0(g)=0$ says
$(\rho_1-\rho_0-1)^2=4\rho_0t^2$, such a $y_0$ exists: it is $(\rho_1-\rho_0-1)/(2t)$ if $t\ne0$, and either square
root of $\rho_0$ if $t=0$. Next, $z_0$ must be a
root of $z^2-2\ii t z-1=0$; both roots are nonzero and they are exchanged by the reflection. Then the chain has
$P_1Q_1=y_0^2+1+\beta_0=\rho_0+1+2y_0t=\rho_1$. Suppose
$z_0,\dots,z_{i-1}$ have been chosen so that the chain so far has the prescribed $t$ and $c_1,\dots,c_{i-1}$, and $\rho_j=\frac12(E-c_j)$ for $j\le i$. Then
$\alpha_i$ has the value prescribed in Definition~\ref{def:G} by \eqref{eq:ab}, and $z_i=z_{i-1}\tau$ where $\tau$ is a root of
$\tau^2-2c_i\tau+1=0$; the two roots $\tau^{\pm1}$ give $\sigma_i=\pm\frac12(\tau-\tau^{-1})$. By
\eqref{eq:step} the chain continues correctly, that is, $\beta_i$ takes its prescribed value, exactly when
\begin{equation}\label{eq:choice}
 \gamma_i\sigma_i=\alpha_ic_i-\beta_i,
\end{equation}
where the right-hand side is a polynomial in $g$. Since $F_i(g)=0$ says
$(\alpha_ic_i-\beta_i)^2=(\alpha_i^2-4\rho_i)(c_i^2-1)=\gamma_i^2\sigma_i^2$, one of the two signs of
$\sigma_i$ satisfies \eqref{eq:choice}. For $i<h$ this gives $\rho_{i+1}=\frac12(E-c_{i+1})$, and for $i=h$ it
gives the mirror condition. So a chain over $g$ exists and $\pi$ is surjective.

For the fiber, note that $\gamma_i$ depends only on $y_0,z_0,\dots,z_{i-1}$, and that when $\gamma_i\ne0$,
\eqref{eq:choice} determines $\sigma_i$ and hence $\tau=c_i+\sigma_i$ and $z_i$. Let $x$ have $t(x)\ne0$ and all
$\gamma_i(x)\ne0$, and let $y\in\pi^{-1}(\pi(x))$. Both chains satisfy $2y_0t=\rho_1-\rho_0-1$ with the same
right-hand side and the same $t\ne0$, so $y_0(y)=y_0(x)$. Every chain satisfies \eqref{eq:choice}, by \eqref{eq:step} and because its $\beta_i$ has the prescribed value. If $z_0(y)=z_0(x)$ then inductively
$\gamma_i(y)=\gamma_i(x)\ne0$ and $z_i(y)=z_i(x)$ for all $i$, so $y=x$. Otherwise $z_0(y)=-w_0(x)$, which is
$z_0$ of the reflection $x'$; reflection preserves $\pi$ and changes the sign of every $\gamma_i$, so $x'$ also has all
$\gamma_i\ne0$ and the same argument gives $y=x'$. The two are different: a chain fixed by the reflection has $z_0+w_0=0$, and then $\gamma_1=\ii y_0(z_0+w_0)=0$.

Finally, $\pi$ is finite: on $W$ the functions $z_0$ and $w_0$ are roots of the monic polynomials
$z^2-2\ii tz-1$ and $w^2+2\ii tw-1$, and $\tau_i^{\pm1}=(z_iw_{i-1})^{\pm1}$ are roots of
$\tau^2-2c_i\tau+1$, with coefficients in $\pi^*\C[A]$. Hence $z_k=z_0\tau_1\cdots\tau_k$ and
$w_k=w_0\tau_1^{-1}\cdots\tau_k^{-1}$ are integral over $\pi^*\C[A]$, and so is $y_0$, a root of $y^2-\rho_0$. So the coordinate ring of
$W$ is integral over $\pi^*\C[A]$.
\end{proof}

\begin{definition}
A chain $x$ is \emph{nondegenerate} if $t(x)\ne0$ and $\gamma_i(x)\ne0$ for $1\le i\le h$. For a real configuration
this says that the first side $v_0v_1$ is not perpendicular to the mirror line and that the origin, $v_{i-1}$, and $v_i$ are never collinear. An irreducible component of $W$ is
nondegenerate if it contains a nondegenerate chain.
\end{definition}

\section{The invariant curve}\label{sec:curve}

Let $\overline G\subset\PP^{h+2}$ be the projective closure of $G$ and $H_\infty\cong\PP^{h+1}$ the hyperplane at infinity,
with homogeneous coordinates $(\rho_0:E:c_1:\dots:c_h)$. Write $x_0=\rho_0$ and $x_i=\frac12(E-c_i)$ for the
leading parts of $\rho_0,\rho_i$. The degree-$3$ parts of the $F_i$ are
\begin{equation}\label{eq:tops}
\begin{aligned}
 T_0&=-4x_0(2x_0-E)^2,\\
 T_i&=2c_i\bigl(2x_ic_i-(x_i-x_{i-1})(x_{i+1}-x_i)\bigr)\qquad(1\le i\le h-1),\\
 T_h&=4x_hc_h^2,
\end{aligned}
\end{equation}
because the leading parts of $\alpha_i$ and $\beta_i$ are $x_i-x_{i-1}$ and $x_{i+1}-x_i$, and $\beta_h$ is constant. Every point of $\overline G\cap H_\infty$ is a common zero of $T_0,\dots,T_h$.

\begin{lemma}\label{lem:triangular}
The forms $T_0,\dots,T_h$ and $E$ have no common zero in $\PP^{h+1}$.
\end{lemma}
\begin{proof}
Let $E=0$, so that $c_i=-2x_i$ for $i\ge1$. Then $T_0=-16x_0^3$ and $T_h=16x_h^3$, so $x_0=x_h=0$, and for
$1\le i\le h-1$ the equation $T_i=0$ says
\begin{equation}\label{eq:quadric}
 x_i=0\qquad\text{or}\qquad (x_i-x_{i-1})(x_{i+1}-x_i)=-4x_i^2.
\end{equation}
Suppose some $x_i\ne0$ and let $a\ge1$ be the least such index, so $x_{a-1}=0$. We show by induction on $k\ge0$ that
\[ x_{a+k}=(-1)^k\,\frac{(k+1)(k+2)}2\,x_a ,\qquad x_{a+k}-x_{a+k-1}=(-1)^k(k+1)^2x_a \]
as long as $a+k\le h$. For $k=0$ this is $x_{a-1}=0$. If it holds for $k$ and $a+k\le h-1$, then $x_{a+k}\ne0$, so the second
alternative of \eqref{eq:quadric} holds at $i=a+k$ and gives
\[ x_{a+k+1}-x_{a+k}=\frac{-(k+1)^2(k+2)^2x_a^2}{(-1)^k(k+1)^2x_a}=(-1)^{k+1}(k+2)^2x_a, \]
hence $x_{a+k+1}=(-1)^{k+1}x_a\bigl((k+2)^2-\tfrac12(k+1)(k+2)\bigr)=(-1)^{k+1}\tfrac12(k+2)(k+3)x_a$. Taking $a+k=h$ gives
$x_h\ne0$, a contradiction. So all $x_i$ vanish, and with $E=0$ all coordinates vanish.
\end{proof}
The numbers that appear are the triangular numbers with alternating signs: along the second alternative of
\eqref{eq:quadric} a solution that starts from zero never returns to zero.

\begin{theorem}\label{thm:curve}
For every $h\ge1$:
\begin{enumerate}
\item[(i)] $G$ is a curve: each of its irreducible components has dimension $1$. The same holds for $W$.
\item[(ii)] $\overline G$ meets $H_\infty$ in finitely many points, and $E\ne0$ at each of them.
\item[(iii)] The sum of the degrees of the irreducible components of $G$ is at most $3^{h+1}$, and it equals
$3^{h+1}$ when each component is counted with its multiplicity in the intersection of the $h+1$ cubics.
\item[(iv)] For every $e\in\C$ the hyperplane $E=e$ meets every irreducible component of $G$, and it meets $G$ in at most $3^{h+1}$ points.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $Z\subset H_\infty$ be the common zero set of $T_0,\dots,T_h$. By Lemma~\ref{lem:triangular} it does not meet the
hyperplane $E=0$ of $H_\infty$, so $\dim Z\le0$: $Z$ is finite. Since $\overline G\cap H_\infty\subset Z$, this is (ii). The homogenizations of the $F_i$ are $h+1$ cubics in $\PP^{h+2}$; their common zero set $X$ is not empty and each of its
components has dimension at least $1$, so no component lies in the finite set $X\cap H_\infty=Z$. Hence $G$ is not empty, $X=\overline G$, and each irreducible component $K$ of $G$ has dimension $d\ge1$ because $G$ is cut out by $h+1$
equations in $\C^{h+2}$. The closure of $K$ meets $H_\infty$ in a set of dimension $d-1$ contained in $Z$, so $d=1$.
Since $\pi\colon W\to G$ is finite and every component of $W$ has dimension at least $1$, $W$ is a curve too. This is (i).

The set $X=\overline G$ has pure dimension $1$, so the $h+1$ cubics intersect properly in $\PP^{h+2}$, and B\'ezout's theorem for proper intersections \cite[Proposition~8.4 and equation~(1) of Section~8.4]{Fulton} gives
$\sum_Km_K\deg K=3^{h+1}$, the sum being over the irreducible components of $G$, with intersection multiplicities $m_K$ that are positive integers \cite[Proposition~8.2(a) and Example~8.2.1]{Fulton}. In particular $\sum_K\deg K\le3^{h+1}$. This is (iii).

For (iv), let $K$ be a component. Its closure contains a point of $H_\infty$, where $E\ne0$ by (ii), so the rational
function $E$ has a pole there; hence it is not constant on $K$, and it takes every value $e\in\C$ on the closure of $K$. It does so at an affine point, because $E$ has a pole at every point of the closure at infinity. The points of $K$ with
$E=e$ number at most $\deg K$, because $K$ is not contained in that hyperplane.
\end{proof}
\begin{remark}
Statement (iv) is a count at fixed energy: for every value of the energy there are at most $3^{h+1}$ points of $G$,
hence at most $2\cdot3^{h+1}$ nondegenerate chains, with that energy. For a generic value the number of points of $G$ is exactly
$\sum_K\deg K$. In Section~\ref{sec:infinity} we show that all $m_K$ equal $1$, so that the generic number is $3^{h+1}$ (Theorem~\ref{thm:runs}).
\end{remark}
\section{A lower bound from the real critical points}\label{sec:morse}

Let $T^h=(\mathbb R/2\pi\mathbb Z)^h$ with coordinates $\theta=(\theta_0,\dots,\theta_{h-1})$ and
\[ M_h=\Bigl\{\theta\in T^h:\ \sum_{j=0}^{h-1}\cos\theta_j=\tfrac12\Bigr\}. \]
For $\theta\in M_h$ and $y_0\in\mathbb R$ put $u_j=(\cos\theta_j,\sin\theta_j)$, $v_0=(0,y_0)$, $v_k=v_0+u_0+\dots+u_{k-1}$ for $k\le h$, let
$v_{2h+1-k}$ be the mirror image of $v_k$ in the $y$-axis, and $p=(0,y_0+1)$. Then $v_h$ has $x$-coordinate $\frac12$, consecutive points of the
cycle $v_0,v_1,\dots,v_{2h}$ are at distance $1$, and so are $p$ and $v_0$: the points of $M_h$ are the mirror-symmetric real
configurations with the prescribed unit distances, up to translation along the axis. With $a\times b=a_xb_y-a_yb_x$ and indices modulo $2h+1$, let
\[ \mathcal A(\theta)=\tfrac12\Bigl(\sum_{i=0}^{2h}v_i\times v_{i+2}\;-\;v_{2h}\times v_1+v_{2h}\times p+p\times v_1\Bigr), \]
the signed area of the closed polygon $v_0,v_2,\dots,v_{2h},p,v_1,v_3,\dots,v_{2h-1}$, which is the boundary order of the vertices when the
cycle is a convex star polygon, as it is for the optimal configuration. The same formulas define the configuration and $\mathcal A$ for every $\theta\in T^h$
(only the distance between $v_h$ and $v_{h+1}$ is then not $1$), and $\mathcal A$ does not depend on $y_0$. For $h=1$, $M_1$ consists of two points.

\begin{proposition}\label{prop:variational}
A point $\theta\in M_h$ is a critical point of $\mathcal A|_{M_h}$ if and only if there is $y_0\in\mathbb R$ such that the configuration
satisfies \eqref{eq:local} and \eqref{eq:pendant}; this $y_0$ is unique. The resulting bijection between the critical points of $\mathcal A|_{M_h}$ and the real
solutions of \eqref{eq:unit}--\eqref{eq:pendant} matches nondegenerate critical points, in the sense of Morse theory, with nonsingular solutions.
\end{proposition}
\begin{proof}
$M_h$ is a smooth compact hypersurface: the differential of $f=\sum_j\cos\theta_j$ vanishes only where every $\sin\theta_j=0$, and there $f$ is an
integer. Let $J$ be the rotation by a quarter turn, so $a\times b=Ja\cdot b$. For a vertex $v_k$ other than $v_0$, the terms of $2\mathcal A$ that contain $v_k$ are
$v_{k-2}\times v_k+v_k\times v_{k+2}$, where for $k=1$ the point $v_{-1}=v_{2h}$ is to be replaced by $p$ (the term $v_{2h}\times v_1$ of the sum cancels).
Hence $\nabla_{v_k}\mathcal A=\frac12J(v_{k-2}-v_{k+2})$ with that convention. Vary $\theta_j$ with $v_0$ and $p$ fixed: then $v_k$ moves with velocity $Ju_j$
for $j<k\le h$, the mirror images move with the mirrored velocities, and the other vertices do not move. The reflection in the $y$-axis combined with the relabeling
$v_k\leftrightarrow v_{2h+1-k}$ reverses both the orientation of the plane and the cyclic order of the polygon, so it preserves $\mathcal A$; hence the gradient at $v_{2h+1-k}$ is the mirror image of the gradient at $v_k$,
and the mirror images contribute the same amount as the $v_k$ themselves (this also covers the vertex $v_{2h}$, whose neighbor $v_1$ in the sum is replaced by $p$). Therefore
\[ \frac{\partial\mathcal A}{\partial\theta_j}=2\sum_{k=j+1}^{h}\nabla_{v_k}\mathcal A\cdot Ju_j
 =u_j\cdot\sum_{k=j+1}^h(v_{k-2}-v_{k+2})=u_j\cdot(S_j-V), \]
where $S_j=v_{j-1}+v_j+v_{j+1}+v_{j+2}$ (with $v_{-1}$ replaced by $p$ when $j=0$) and
$V=v_{h-1}+v_h+v_{h+1}+v_{h+2}$, because the sum telescopes. By the mirror symmetry $V=(0,V_y)$.

Since $df=-\sum_j\sin\theta_j\,d\theta_j$ does not vanish on $M_h$, $\theta$ is critical for $\mathcal A|_{M_h}$ exactly when there is a real $\mu$, necessarily unique,
with $\partial\mathcal A/\partial\theta_j=\mu\sin\theta_j$ for all $j$, that is,
\begin{equation}\label{eq:lagrange}
 u_j\cdot\bigl(S_j-(0,V_y+\mu)\bigr)=0\qquad(0\le j\le h-1).
\end{equation}
Translating the configuration by $(0,-\frac14(V_y+\mu))$ turns \eqref{eq:lagrange} into $u_j\cdot S_j=0$, which is \eqref{eq:local} for $1\le j\le h-1$. For $j=0$ it is
$(p+v_0+v_1+v_2)\cdot u_0=0$, and since $(v_{-1}-p)\cdot u_0=(-x,t-1)\cdot(x,t)=-(1-t)(1+2t)$ for $u_0=(x,t)$, this is \eqref{eq:pendant}. So critical points correspond to real
solutions, with $y_0$ determined by $\mu$ through $4y_0=-\mu-2(Y_{h-1}+Y_h)$, where $Y_k=\sum_{j<k}\sin\theta_j$ is the height of $v_k$ above $v_0$: an affine change of the last unknown whose coefficients depend only on $\theta$. More precisely, for all $(\theta,y_0)\in T^h\times\mathbb R$ and $\mu=-4y_0-2(Y_{h-1}+Y_h)$,
\begin{equation}\label{eq:identity}
 u_j\cdot S_j+\delta_{j0}\,(1-t)(1+2t)=\frac{\partial}{\partial\theta_j}\bigl(\mathcal A+\mu f\bigr)\qquad(0\le j\le h-1),
\end{equation}
where on the left $S_j$ is formed with the vertices $v_{j-1},\dots,v_{j+2}$ themselves and $\mu$ is held fixed in the derivative.

By \eqref{eq:identity}, in the unknowns $(\theta,y_0)$ the equations \eqref{eq:local}--\eqref{eq:pendant} together with $f=\frac12$ are obtained from the Lagrange system
$\{f=\frac12,\ \nabla(\mathcal A+\mu f)=0\}$ by an invertible change of the unknown $\mu$, so the two systems are nonsingular at the same points; and the Jacobian
of the Lagrange system is the bordered Hessian, which is invertible exactly when the critical point of $\mathcal A|_{M_h}$ is nondegenerate. Finally, the system
\eqref{eq:unit}--\eqref{eq:pendant} in the Cartesian unknowns $y_0,u_0,\dots,u_{h-1}$ is nonsingular at a real solution exactly when the system in $(\theta,y_0)$ is: the equations $|u_j|^2=1$ have independent differentials and
are solved by $u_j=(\cos\theta_j,\sin\theta_j)$, and the remaining unit equation is $4\xi_h^2=1$ with $\xi_h=f$, which has the same nonsingular zeros near $\xi_h=\frac12$ as $f-\frac12$; in these coordinates the Jacobian is block triangular with an invertible block.
\end{proof}

\begin{lemma}\label{lem:betti}
The sum of the Betti numbers of $M_h$ (with rational coefficients) is
\[ B_h=\begin{cases}2^h,& h\text{ odd},\\[2pt] 2^h-\binom{h}{h/2},& h\text{ even}.\end{cases} \]
\end{lemma}
\begin{proof}
The function $-f$ is a Morse function on $T^h$ whose critical points are the points of $\{0,\pi\}^h$; the one with $k$ coordinates equal to $\pi$ has
index $k$ and $f=h-2k$. Since $\frac12$ is a regular value, $A=\{f\ge\frac12\}$ is a compact manifold with boundary $M_h$, orientable as a subset of $T^h$ of full dimension. Let $K=\lfloor(h-1)/2\rfloor$, so that $A$ contains exactly the critical points
with $k\le K$. By Morse theory \cite[Theorems~3.1 and~3.2, Remark~3.3, and the remark following the proof of Theorem~3.5]{Milnor} $A$ has the homotopy type of a CW complex with $\binom hk$ cells of dimension $k$ for $k\le K$ and no others, and
$T^h$ is obtained from $A$, up to homotopy equivalence, by attaching cells of dimension greater than $K$. Hence $b_k(A)\le\binom hk$ for all $k$, and $H_k(A)\to H_k(T^h)$ is an isomorphism for $k<K$ and
surjective for $k=K$; as $b_k(T^h)=\binom hk$, we get $b_k(A)=\binom hk$ for $k\le K$ and $b_k(A)=0$ for $k>K$.

By Lefschetz duality $H_k(A,M_h)\cong H^{h-k}(A)=0$ for $k<h-K$, so the exact sequence of the pair gives $H_k(M_h)\cong H_k(A)$ for $k\le h-K-2$, and Poincar\'e duality
gives $b_{h-1-k}(M_h)=b_k(M_h)$. If $h=2m$ then $K=m-1=h-K-2$, so $b_k(M_h)=\binom hk$ for $k\le m-1$ and by duality these account for all degrees:
$B_h=2\sum_{k<m}\binom{2m}k=2^{2m}-\binom{2m}m$. If $h=2m+1$ then $K=m$ and the above determines $b_k(M_h)=\binom hk$ for $k\le m-1$ and, dually, for $k\ge m+1$. The middle
Betti number follows from $\chi(M_h)=2\chi(A)=2\sum_{k\le m}(-1)^k\binom hk$, valid because $A$ is an odd-dimensional compact manifold with boundary $M_h$: it gives $b_m(M_h)=2\binom hm$, and
$B_h=2\sum_{k\le m}\binom{2m+1}k=2^{2m+1}$.
\end{proof}
For example $M_2$ is a circle and $M_3$ is a closed surface of genus $3$.

\begin{theorem}\label{thm:morse}
Suppose that every real solution of \eqref{eq:unit}--\eqref{eq:pendant} (with the normalizations of Section~\ref{sec:energy}: $\xi_h=+\frac12$ and the pendant vertex at $(0,y_0+1)$) is nonsingular. Then there are at least $B_h$ real solutions. In particular
\[ N_h\ \ge\ B_h\ \ge\ 2^{h-1}. \]
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:variational} the hypothesis says that $\mathcal A|_{M_h}$ is a Morse function on the compact manifold $M_h$, and the real solutions are its critical points.
By the Morse inequalities \cite[Theorem~5.2]{Milnor} their number is at least $B_h$ (Lemma~\ref{lem:betti}). Nonsingular solutions are isolated, so they are counted by $N_h$. Finally $\binom h{h/2}\le2^{h-1}$ for even $h\ge2$.
\end{proof}

\begin{remark}
The hypothesis holds for $h\le10$, where every complex solution is nonsingular (Section~\ref{sec:numerics}). The numbers of real solutions are compared with $B_h$ in Table~\ref{tab:counts}: they exceed $B_h$ by a factor between $2$ and $5$ for $4\le h\le11$ and roughly double at each step.
\end{remark}

\section{Branches at infinite energy and the generic count}\label{sec:infinity}

In this section we determine the branches of the curves $G$ and $W$ as $E\to\infty$, for every $h$, and deduce the exact number of chains whose last side has a prescribed generic direction (Theorem~\ref{thm:runs}, Corollary~\ref{cor:D}), its generating function and asymptotics (Proposition~\ref{prop:genfun}), and its comparison with the mixed volume (Conjecture~\ref{conj:generic}).

\subsection{Counting by growth exponents}
The map $E\colon G\to\C$ is finite: by Theorem~\ref{thm:curve}(ii) the closure $\overline G$ does not meet the subspace $E=0$ of $H_\infty$, which is the center of the projection $E$. Since $\pi\colon W\to G$ is finite, so is $E\colon W\to\C$. We call a point of $G$ \emph{nondegenerate} if $t\,g_1\cdots g_h\ne0$ there, with $g_i=\alpha_i^2-4\rho_i$; these are the images of the nondegenerate chains. Let $d$ be the number of chains over a generic value of $E$. A \emph{branch} of $W$ is a place $p$ of $W$ over $E=\infty$ together with one of the $r$ determinations of $E^{-1/r}$, where $r$ is the order of the pole of $E$ at $p$; so $W$ has $d$ branches, which are followed by the $d$ chains as $E\to\infty$.
Along a branch $b$ a regular function $f$ on $W$ has the growth exponent $g_b(f)=-\operatorname{ord}_p(f)/r\in\mathbb Q$, so that $|f|\asymp|E|^{g_b(f)}$.

\begin{lemma}\label{lem:poles}
Let $W'$ be a union of irreducible components of $W$ and $f$ a regular function on $W'$ that vanishes identically on none of them. Then the number of zeros of $f$ on $W'$, counted with multiplicity on the normalization, is
$\sum_bg_b(f)$, the sum over the branches of $W'$ at $E=\infty$.
\end{lemma}
\begin{proof}
On the smooth projective model of each component the divisor of $f$ has degree $0$, and $f$ has no poles at the affine places, so the number of affine zeros is
$-\sum_p\operatorname{ord}_p(f)$ over the places at infinity. All of these lie over $E=\infty$; a place $p$ where $E$ has a pole of order $r$ carries $r$ branches, with $g_b(f)=-\operatorname{ord}_p(f)/r$ on each of them.
\end{proof}

Let $a_b=g_b(z_h)$. Since $z_h$ and $1/z_h=w_h$ are both regular on $W$, the lemma gives $\sum_ba_b=0$ on every component on which $z_h$ is not constant, and $a_b=0$ for the branches of the other components.
Let $\zeta\ne0$ be a value that is not the limit of $z_h$ along any branch with $a_b=0$. Then $g_b(z_h-\zeta)=\max(a_b,0)$ on every branch, so the number of zeros of $z_h-\zeta$ on $W$ is
\begin{equation}\label{eq:Dsum}
 D_h=\sum_b\max(a_b,0)=\tfrac12\sum_b|a_b|,
\end{equation}
the sums being over all $d$ branches of $W$. For all but finitely many $\zeta$ these zeros are simple and lie at points over which the normalization is bijective. So for all but finitely many $\zeta$ there are exactly $D_h$ chains with $z_h=\zeta$; we call $D_h$ the \emph{generic count}.

For $\zeta=-1$, let $W'$ be the union of the components of $W$ on which $z_h$ is not identically $-1$. A branch of $W'$ with $a_b=0$ on which $z_h\to-1$ contributes a negative exponent $-\kappa_b$ instead of $0$, where $|z_h+1|\asymp|E|^{-\kappa_b}$, and the number of zeros of $z_h+1$ on the normalization of $W'$ is
\begin{equation}\label{eq:Nsum}
 D_h-\varkappa_h,\qquad \varkappa_h=\sum_{b\subset W':\ z_h\to-1}\kappa_b.
\end{equation}
An isolated critical point lies on no component on which $z_h$ is identically $-1$, so it is the image of at least one of these zeros. Hence
\begin{equation}\label{eq:NleD}
 N_h\le D_h-\varkappa_h\le D_h,
\end{equation}
and $N_h=D_h-\varkappa_h$ if all critical points are nonsingular solutions (Conjecture~\ref{conj:nondeg}): then $W'=W$, the curve $W$ is smooth at the critical points, and the zeros of $z_h+1$ are simple.
We call the branches of $W$ with $z_h\to-1$ the \emph{lost chains}: as $\zeta\to-1$, some of the $D_h$ chains with $z_h=\zeta$ leave every bounded set. They are determined in Corollary~\ref{cor:lost}.

Since $z_h=z_0\tau_1\cdots\tau_h$ with $\tau_i=z_iw_{i-1}$, the exponent of $z_h$ along a branch is
\[ a=e_0+e_1+\dots+e_h,\qquad e_0=g(z_0),\quad e_i=g(\tau_i), \]
one term for each corner $i=0,\dots,h$ of the chain.

\subsection{The run model}
The branches are described by the following combinatorial objects.

\begin{definition}\label{def:word}
A \emph{word} marks each of the corners $0,\dots,h$ as \emph{active} or as a \emph{break}. A \emph{run} is a maximal set of consecutive active corners. A break $i$ with $1\le i\le h-1$ whose two neighbors are active is a \emph{single break},
and the word also records, for each single break, whether it is \emph{like} or \emph{unlike}. The \emph{weight} of a word is the product of a factor $2^j$ for every maximal set of $j$ consecutive breaks that is not a single break.

A \emph{sign pattern} of a word gives each run a sign $\pm1$, in such a way that two runs separated by a like break have the same sign and two runs separated by an unlike break have opposite signs. Its \emph{exponents} are
\[ e_i=\sigma\quad\text{if corner $i$ belongs to a run of sign $\sigma$},\qquad e_i=-\tfrac12(\sigma+\sigma')\quad\text{if corner $i$ is a break}, \]
where $\sigma,\sigma'\in\{0,\pm1\}$ are the signs of the runs to which the two neighbors of the break belong ($0$ for a neighbor that is a break or is missing).
\end{definition}
So a break has $e_i=\mp\frac12$ next to one run of sign $\pm$, $e_i=0$ if it is unlike or has no active neighbor, and $e_i=\mp1$ if it is a like break between two runs of sign $\pm$. The sum of the exponents is
\begin{equation}\label{eq:aword}
 a=\sum_{i=0}^he_i=\sum_{\text{runs }r}\sigma_r\ell_r,\qquad \ell_r=k_r-\tfrac12\,\#\{\text{ends of the run $r$ that are not ends of the chain}\},
\end{equation}
where $k_r$ is the length of the run: a run contributes its $k_r$ corners and half of each adjacent break.

The words with a given set $R$ of active corners differ in the types of the single breaks, and their weights add up to $2^{h+1-|R|}$, a factor $2$ for each break; so the weights of all words add up to $\sum_R2^{h+1-|R|}=3^{h+1}$.
If the word has $q\ge1$ runs, its sign patterns up to a change of all signs are $2^{n}$ in number, where $n$ is the number of pairs of consecutive runs separated by at least two breaks. Summing over the words with a given $R$, every one of the $2^{q-1}$ assignments of signs to the runs, up to a change of all signs,
receives the same total weight $2^{h+1-|R|}/2^{q-1}$, if the weight of each word is divided equally among its sign patterns.

The \emph{orders} of a word are $x_0\in\{0,\frac12\}$ and $\theta_1,\dots,\theta_h\in\{0,\frac12,1\}$: $x_0=0$ if corner $0$ is active and $x_0=\frac12$ if it is a break, and for $1\le i\le h$
\[ \theta_i=\begin{cases}1&\text{if corner $i$ is active or a like break,}\\ \frac12&\text{if it is a break with exactly one active neighbor,}\\ 0&\text{otherwise.}\end{cases} \]
Thus $\theta_i=|e_i|$ for every sign pattern. Different words can have the same orders, since $\theta_i=1$ both at a like break and at an active corner. Figure~\ref{fig:runs} shows an example.
Signs of runs and of segments are written $\sigma$, $\sigma'$, $\sigma_r$, $\sigma_s$; with a corner index, $\sigma_i$ always denotes the invariant of Section~\ref{sec:gram}, and $\sigma_0$ its extension introduced before Lemma~\ref{lem:lift}. Likewise $\theta_i$ denotes an order throughout this section and the next, except in Lemma~\ref{lem:area} and its proof, where $\theta_j$ are angles as in Section~\ref{sec:morse}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm, y=1cm, every node/.style={font=\small}]
\def\act{1,2,4,6,10}
\draw[gray] (0,0)--(10,0);
\foreach \i in {0,...,10} \node[circle, draw, fill=white, inner sep=0pt, minimum size=7pt] (c\i) at (\i,0) {};
\foreach \i in \act \node[circle, draw, fill=black, inner sep=0pt, minimum size=7pt] at (\i,0) {};
\foreach \i in {0,...,10} \node at (\i,-0.5) {$\i$};
\node[anchor=east] at (-0.6,-0.5) {corner};
\draw[thick] (0.75,0.35)--(0.75,0.5)--(2.25,0.5)--(2.25,0.35); \node at (1.5,0.8) {$+$};
\draw[thick] (3.75,0.35)--(3.75,0.5)--(4.25,0.5)--(4.25,0.35); \node at (4,0.8) {$-$};
\draw[thick] (5.75,0.35)--(5.75,0.5)--(6.25,0.5)--(6.25,0.35); \node at (6,0.8) {$-$};
\draw[thick] (9.75,0.35)--(9.75,0.5)--(10.25,0.5)--(10.25,0.35); \node at (10,0.8) {$+$};
\node[anchor=east] at (-0.6,0.8) {sign of run};
\foreach \i/\e in {0/-\frac12,1/1,2/1,3/0,4/-1,5/1,6/-1,7/\frac12,8/0,9/-\frac12,10/1} \node at (\i,-1.1) {$\e$};
\node[anchor=east] at (-0.6,-1.1) {$e_i$};
\foreach \i/\e in {1/1,2/1,3/0,4/1,5/1,6/1,7/\frac12,8/0,9/\frac12,10/1} \node at (\i,-1.7) {$\e$};
\node at (0,-1.7) {$x_0=\frac12$};
\node[anchor=east] at (-0.6,-1.7) {orders $\theta_i$};
\foreach \a/\b/\l in {0.75/2.25/1, 3.75/4.25/0, 5.75/6.25/0, 9.75/10.25/\frac12} \node at ({(\a+\b)/2},1.3) {$\l$};
\node[anchor=east] at (-0.6,1.3) {$\ell$};
\end{tikzpicture}
\caption{A word for $h=10$ with a sign pattern: active corners are filled, breaks are open; corner $3$ is an unlike break and corner $5$ a like break. The exponent of $z_h$ is $a=\sum e_i=\sum\sigma_r\ell_r=\frac32$. The word has weight $2^4$, and each of its two sign patterns, up to a change of all signs, is carried by $2^3$ branches of $G$.
The last row gives the orders.}\label{fig:runs}
\end{figure}

\begin{theorem}\label{thm:runs}
Let $h\ge1$.
\begin{enumerate}
\item[(i)] For every $e\in\C$ with $|e|$ large enough, the hyperplane $E=e$ meets $G$ in exactly $3^{h+1}$ points. Consequently all the multiplicities $m_K$ of Theorem~\ref{thm:curve} are $1$, and $\sum_K\deg K=3^{h+1}$.
\item[(ii)] For $s=e^{-1/2}$ near $0$, each of these points is of the form
\begin{equation}\label{eq:form}
 \rho_0=x_0E+r\,E^{\theta_0},\qquad c_i=m_i\,E^{\theta_i}\quad(1\le i\le h),
\end{equation}
where $(x_0;\theta_1,\dots,\theta_h)$ are the orders of a word, $\theta_0\in\{-\frac12,0,\frac12\}$ is determined by the word (Section~\ref{sec:branches}), and $r$ and the $m_i$ are analytic in $s$ with $m_i(0)\ne0$ whenever $\theta_i>0$. We call such a family a \emph{branch of $G$}. Every branch belongs to a word in this way, and the number of branches that belong to a given word is its weight.
\item[(iii)] For $|E|$ large the points of every branch of $G$ are nondegenerate, so that exactly two chains lie over each of them, exchanged by the reflection. Every irreducible component of $W$ is nondegenerate, and a generic value of the energy is taken by exactly $2\cdot3^{h+1}$ chains.
\item[(iv)] Along the two chains over a branch of $G$ that belongs to a word, the growth exponents $(e_0,\dots,e_h)$ of $z_0,\tau_1,\dots,\tau_h$ are the exponents of a sign pattern $\sigma$ of the word and of $-\sigma$. The branches that belong to a word are equally distributed among its sign patterns up to a change of all signs.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:D}
For every $h\ge1$ and all but finitely many $\zeta\in\C$, the number of chains with $z_h=\zeta$ is
\begin{equation}\label{eq:runformula}
 D_h=\sum_{\emptyset\ne R\subset\{0,\dots,h\}}2^{\,h+1-|R|}\;\mathbb E\,\Bigl|\sum_{\text{runs }r\text{ of }R}\sigma_r\ell_r\Bigr|,
\end{equation}
where the expectation is over independent fair signs $\sigma_r=\pm1$ on the runs of $R$ and $\ell_r$ is as in \eqref{eq:aword}. The number of isolated critical points satisfies $N_h\le D_h$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:runs}(iii) the branches of $W$ are the two lifts of each branch of $G$, with exponents $a$ and $-a$, where by (iv) and \eqref{eq:aword} $a=\sum_r\sigma_r\ell_r$ for a sign pattern of the word. By \eqref{eq:Dsum}, $D_h$ is the sum of $|a|$ over the branches of $G$.
By (ii) and (iv) this is the sum over the words and their sign patterns up to a change of all signs, each word contributing its weight divided equally among its sign patterns; by the remark after Definition~\ref{def:word}, for each $R$ this is $2^{h+1-|R|}$ times the average of $|a|$ over all assignments of signs to the runs.
The last statement is \eqref{eq:NleD}.
\end{proof}
For $h=1$ the three terms of \eqref{eq:runformula} are $2+1+1=4$, for $R=\{0,1\}$, $\{0\}$, and $\{1\}$. The values of $D_h$ for $h\le18$ are in Table~\ref{tab:formula}, and Proposition~\ref{prop:genfun} gives their generating function.

The proof of Theorem~\ref{thm:runs} occupies the next three subsections. Parts (i) and (ii) are proved by solving, in closed form, the systems of leading terms of the cubics $F_i$; the count $3^{h+1}$ of Theorem~\ref{thm:curve} shows that no branch is missed.
Parts (iii) and (iv) follow from the identities that govern the lift of a point of $G$ to a chain.

\subsection{Leading systems}\label{sec:branches}
Fix $x_0\in\{0,\frac12\}$, $\theta_0\in\{-\frac12,0,\frac12\}$, and $\theta_1,\dots,\theta_h\in\{0,\frac12,1\}$, with $\theta_0\ne-\frac12$ if $x_0=0$. Substitute $E=s^{-2}$, $\rho_0=x_0s^{-2}+rs^{-2\theta_0}$, and $c_i=m_is^{-2\theta_i}$ in $F_0,\dots,F_h$. Each $F_i$ becomes a Laurent polynomial in $s$
with coefficients in $\mathbb Q[r,m_1,\dots,m_h]$; let $s^{-k_i}L_i$ be its term of lowest degree in $s$, so that $\Phi_i=s^{k_i}F_i$ is a polynomial in $(r,m,s)$ with $\Phi_i|_{s=0}=L_i$. A point $u^*=(r^*,m^*)$ is an \emph{admissible solution} of the leading system if
\[ L_0(u^*)=\dots=L_h(u^*)=0,\qquad \det\frac{\partial(L_0,\dots,L_h)}{\partial(r,m_1,\dots,m_h)}(u^*)\ne0, \]
$m_i^*\ne0$ for every $i$ with $\theta_i>0$, and $r^*\ne0$ unless $\theta_0$ is the smallest value allowed ($0$ for $x_0=0$ and $-\frac12$ for $x_0=\frac12$).

\begin{lemma}\label{lem:leading}
The admissible solutions of all the leading systems together are finite in number. Let $n$ be their number. Then $n\le3^{h+1}$, and for $|e|$ large the hyperplane $E=e$ meets $G$ in at least $n$ points. If $n=3^{h+1}$, it meets $G$ in exactly $n$ points, one for each admissible solution $u^*$, given by
\eqref{eq:form} with the orders of the leading system of $u^*$ and with $(r,m)$ analytic in $s=e^{-1/2}$ and equal to $u^*$ at $s=0$; and all $m_K$ are $1$.
\end{lemma}
\begin{proof}
Admissible solutions are isolated zeros of polynomial systems, so there are finitely many. By the implicit function theorem an admissible solution $u^*$ extends to an analytic solution $u(s)$ of $\Phi(u(s),s)=0$ with $u(0)=u^*$, and for small $s\ne0$ this gives a point of $G$ with $E=s^{-2}$. Fix $e$ with $|e|$ large and one square root $s$ of $1/e$.
Two admissible solutions of the same leading system give different points, because the substitution is invertible for $s\ne0$ and $u(s)$ is close to $u^*$. Solutions of different leading systems also give different points, because the orders can be read off from the point: $c_i$ is bounded if $\theta_i=0$ and
$|c_i|\asymp|e|^{\theta_i}$ otherwise, since $m_i(0)\ne0$; $\rho_0/e$ is close to $x_0$; and $\rho_0-x_0e$ grows like $|e|^{1/2}$, tends to a nonzero limit, tends to $0$ (for $x_0=\frac12$), or stays bounded (for $x_0=0$) according to $\theta_0$.
Since there are finitely many families, each analytic in $s$, this holds for all sufficiently small $s$. So the hyperplane contains at least $n$ points of $G$. By the proof of Theorem~\ref{thm:curve}(iv) it contains at most $\sum_K\deg K\le\sum_Km_K\deg K=3^{h+1}$ points. Hence $n\le3^{h+1}$, and if $n=3^{h+1}$ all these are equalities.
\end{proof}

So it is enough to exhibit $3^{h+1}$ admissible solutions, and no leading system has to be excluded. For a word we use the leading system with the orders of the word, with $\theta_0=0$ if corner $0$ is active, and with $\theta_0=\frac12,0,-\frac12$ according as $\theta_1=1,\frac12,0$ if corner $0$ is a break.
In its leading forms only the following coefficients occur. For $1\le i\le h$ let $\lambda_i=m_i$ if $\theta_i=1$ and $\lambda_i=0$ otherwise, and let $\mu_i=m_i$ if $\theta_i=\frac12$ and $\mu_i=0$ otherwise; put $\lambda_0=1-2x_0$ and $\mu_0=0$.
So for $i\ge1$, $\lambda_i$ and $\mu_i$ are the coefficients of $E$ and of $E^{1/2}$ in $c_i$; $\lambda_0$ is the coefficient of $E$ in $E-2\rho_0$, the quantity that takes the place of $c_0$ in $F_1$, and $\lambda_0=1$ exactly when corner $0$ is active. (The coefficient of $E^{1/2}$ in $E-2\rho_0$ is not zero when $\theta_0=\frac12$; the convention $\mu_0=0$ is used only in leading forms with $\theta_1<1$, where it is correct.)

\begin{lemma}\label{lem:forms}
Up to nonzero constant factors, the leading forms of the leading system of a word are as follows.
\begin{enumerate}
\item[(a)] If $\theta_i=1$: $L_i=\lambda_i\bigl(4\lambda_i(1-\lambda_i)-(\lambda_{i-1}-\lambda_i)(\lambda_i-\lambda_{i+1})\bigr)$ for $i<h$, and $L_h=\lambda_h^2(1-\lambda_h)$.
\item[(b)] If $\theta_i=\frac12$: $L_i=\frac14(\lambda_{i-1}^2+\lambda_{i+1}^2)-\frac12\mu_i\bigl(\lambda_{i-1}(\mu_i-\mu_{i+1})+\lambda_{i+1}(\mu_i-\mu_{i-1})\bigr)+2\mu_i^2$ for $i<h$, and $L_h=\frac14\lambda_{h-1}^2+2\mu_h^2$.
\item[(c)] If $\theta_i=0$ and corner $i$ is an unlike break: $L_i=\lambda_{i-1}^2+\lambda_{i+1}^2+2m_i\lambda_{i-1}\lambda_{i+1}$. Otherwise (if $\theta_i=0$): $L_i=\frac14(\mu_{i-1}^2+\mu_{i+1}^2+2m_i\mu_{i-1}\mu_{i+1})-2(1-m_i^2)$ for $i<h$, and $L_h=\frac14\mu_{h-1}^2-2(1-m_h^2)$.
\item[(d)] $L_0=\frac14(1-\lambda_1)^2-4r$ if corner $0$ is active; if it is a break, $L_0=\frac14m_1^2-8r^2$ when $\theta_1>0$ and $L_0=(\frac12m_1+1)^2-8r^2$ when $\theta_1=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $2\le i\le h-1$ we have $F_i=\alpha_i^2+\beta_i^2-2c_i\alpha_i\beta_i-2(E-c_i)(1-c_i^2)$ with $\alpha_i=1+\frac12(c_{i-1}-c_i)$ and $\beta_i=-1+\frac12(c_i-c_{i+1})$. For $i=1$ the same holds with $c_0$ replaced by $E-2\rho_0$, whose coefficient of $E$ is $\lambda_0$ and whose coefficient of $E^{1/2}$ is zero when $\theta_1<1$, by the choice of $\theta_0$; for $i=h$, $\beta_h=-1$.
In case (a) the terms of order $E^3$ are $-\frac12\lambda_i(\lambda_{i-1}-\lambda_i)(\lambda_i-\lambda_{i+1})+2\lambda_i^2(1-\lambda_i)$. In case (b) exactly one of $\lambda_{i-1},\lambda_{i+1}$ is not identically zero, and the terms of order $E^2$ are those listed: $\frac14\lambda_{i\mp1}^2$ from $\alpha_i^2+\beta_i^2$, the middle term from $-2c_i\alpha_i\beta_i$, and $2\mu_i^2$ from the last term.
In case (c), for an unlike break the terms of order $E^2$ come from $\alpha_i^2+\beta_i^2-2c_i\alpha_i\beta_i$ with $\alpha_i\approx\frac12\lambda_{i-1}E$ and $\beta_i\approx-\frac12\lambda_{i+1}E$; otherwise $\alpha_i\approx\frac12\mu_{i-1}E^{1/2}$ and $\beta_i\approx-\frac12\mu_{i+1}E^{1/2}$ up to bounded terms, and the terms of order $E$ are those listed.
Finally $F_0=(\rho_1-\rho_0-1)^2-4\rho_0(2\rho_0-E)^2$, where $\rho_1-\rho_0-1=\frac12(E-c_1)-\rho_0-1$, and (d) lists its terms of order $E^2$ in the first case, of orders $E^2$ and $E$ in the second, and of order $1$ in the third.
\end{proof}

\subsection{The solutions of the leading systems}
Fix a word. Its \emph{segments} are the maximal sets of consecutive corners that are active or like breaks; they are the corners with $\theta_i=1$, together with corner $0$ if it is active. By Lemma~\ref{lem:forms}(a) the leading forms on a segment involve only the unknowns of that segment:
with $\lambda_i=0$ at the breaks that bound the segment, they are $\lambda_i$ times
\begin{equation}\label{eq:bvp}
 f_i=4\lambda_i(1-\lambda_i)-(\lambda_{i-1}-\lambda_i)(\lambda_i-\lambda_{i+1})\qquad(i<h),
\end{equation}
and $\lambda_h^2(1-\lambda_h)$ at $i=h$. In the coordinate $\lambda=1-2x$ the equation $f_i=0$ is the equation for the points of $Z$ in Section~\ref{sec:curve}.
Its solutions are alternating quadratics:

\begin{lemma}\label{lem:quad}
Let $q(k)=Ak^2+Bk+C$ with $B^2=4AC+A^2+4$; for instance, $q(k)=a\,k(k+1)+\omega(2k+1)$ with $\omega=\pm1$ and $a\in\C$. Then $\lambda_k=\frac12\bigl(1-(-1)^kq(k)\bigr)$ satisfies $4\lambda_k(1-\lambda_k)=(\lambda_{k-1}-\lambda_k)(\lambda_k-\lambda_{k+1})$ for all $k\in\mathbb Z$.
\end{lemma}
\begin{proof}
The left-hand side is $1-q(k)^2$, and the right-hand side is $-\frac14\bigl(q(k)+q(k-1)\bigr)\bigl(q(k+1)+q(k)\bigr)$. With $d=2Ak+B$ we have $q(k\pm1)=q(k)\pm d+A$, so
$\bigl(q(k)+q(k-1)\bigr)\bigl(q(k+1)+q(k)\bigr)=(2q(k)+A)^2-d^2=4q(k)^2-4$, because $d^2=4A\,q(k)+A^2+4$ by the hypothesis on $B$.
\end{proof}

Call an active corner \emph{flat} if it belongs to a run of length at least $2$, or is corner $0$, or is corner $h$; breaks are never flat. A \emph{stretch} is a maximal set of consecutive flat corners. The other corners of a segment form \emph{pieces}: a piece consists of the corners $k$ with $s<k<e$, where each of $s$ and $e$ is either a break outside the segment or a flat corner,
and no corner strictly between them is flat. In a piece active corners and like breaks alternate; the corner next to a break is active, and the corner next to a flat corner is a like break. We write $j=e-s\ge2$.

\begin{lemma}[Segments]\label{lem:seg}
Put $\lambda_i=1$ at every flat corner, and for a corner $k$ of a piece, with $s$, $e$, $j$ as above,
\begin{equation}\label{eq:piece}
 \lambda_k=1+\frac{(k-s)(e-k)}{j+1}\quad\text{if $k$ is active},\qquad \lambda_k=-\frac{(k-s)(e-k)}{j+1}\quad\text{if $k$ is a like break.}
\end{equation}
Then:
\begin{enumerate}
\item[(1)] all leading forms of the corners of the segments vanish, and all $\lambda_i\ne0$;
\item[(2)] two consecutive corners of a segment have different values unless both are flat; a corner of a segment next to a break outside it has $1\le\lambda<2$; and a like break next to a flat corner has $-1<\lambda<0$;
\item[(3)] the Jacobian matrix of the leading forms of the corners $i\ge1$ of a segment, with respect to the unknowns $\lambda_i$ of these corners, is nonsingular.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Consider a piece and put $\omega=1$ if $s$ is a break and $\omega=-1$ if $s$ is flat. By the alternation, the corner $k$ is active when $(-1)^{k-s}=-\omega$ and a like break when $(-1)^{k-s}=\omega$, so \eqref{eq:piece} says that $1-2\lambda_k=(-1)^{k-s}q(k-s)$ with
\[ q(k)=\omega\Bigl(1+\frac{2k(j-k)}{j+1}\Bigr)=a\,k(k+1)+\omega(2k+1),\qquad a=-\frac{2\omega}{j+1}. \]
This formula also gives the values at the two ends: $\lambda_s=\frac12(1-\omega)$, which is $0$ at a break and $1$ at a flat corner, and $1-2\lambda_e=(-1)^j\omega$, where $(-1)^{j-1}=-\omega$ if $e$ is a break and $(-1)^{j-1}=\omega$ if $e$ is flat, so that $\lambda_e$ is $0$ at a break and $1$ at a flat corner.
By Lemma~\ref{lem:quad}, $f_k=0$ for $s<k<e$. At a flat corner $i$ with $1\le i\le h-1$ one of the neighbors is flat, so both terms of $f_i$ vanish, and at $i=h$ the form $\lambda_h^2(1-\lambda_h)$ vanishes. Since $0<(k-s)(e-k)$ in a piece, no $\lambda_i$ vanishes.

(2) In a piece the values are larger than $1$ at the active corners and negative at the like breaks, and they are $0$ or $1$ at $s$ and $e$; so consecutive values differ. Next to a break $s$ the value is $1+\frac{j-1}{j+1}<2$, or $1$ at a flat corner; next to a flat corner $s$ it is $-\frac{j-1}{j+1}>-1$. The same holds at $e$.

(3) Since the forms are $\lambda_if_i$ with $\lambda_i\ne0$ and $f_i=0$ (and $\frac14\lambda_hf_h$ with $f_h=4\lambda_h(1-\lambda_h)$ at $i=h$), it is enough to consider the matrix $M=(\partial f_i/\partial\lambda_k)$. It is tridiagonal, with
\[ \frac{\partial f_i}{\partial\lambda_{i-1}}=-(\lambda_i-\lambda_{i+1}),\qquad\frac{\partial f_i}{\partial\lambda_{i+1}}=\lambda_{i-1}-\lambda_i,\qquad\frac{\partial f_i}{\partial\lambda_i}=4-8\lambda_i+(\lambda_i-\lambda_{i+1})-(\lambda_{i-1}-\lambda_i) \]
for $i<h$. In the row of a flat corner $i$, the entry in column $i-1$ vanishes if $i+1$ is flat or $i=h$, and the entry in column $i+1$ vanishes if $i-1$ is flat. So the rows of a stretch have no nonzero entries outside the columns of the stretch (a stretch consisting of one corner is $\{h\}$, or $\{0\}$, which has no row), and $\det M$ is the product of the determinants of the diagonal blocks of the stretches and of the pieces.

For a stretch, let $y$ and $y'$ be the values at the corners before its first and after its last corner; by (2), $-1<y,y'\le0$. Its block has the diagonal entry $-4$ at a corner both of whose neighbors are flat, $-(3+y)$ at the first corner and $-(3+y')$ at the last corner, when these have a neighbor that is not flat, and $-4$ at corner $h$; the rows of the corners with two flat neighbors, and of corner $h$, have no other entry. Expanding the determinant along these rows leaves a diagonal matrix,
unless the stretch consists of two corners $i$, $i+1$ with $i\ge1$ and $i+1<h$; in that case the block is $\left(\begin{smallmatrix}-(3+y)&y-1\\y'-1&-(3+y')\end{smallmatrix}\right)$ with determinant $4(2+y+y')$.
In all cases the determinant is not zero.

For a piece, let $M_P$ be its block, with rows and columns $s<k<e$. Its entries above the diagonal are $\lambda_{k-1}-\lambda_k\ne0$. Let $\lambda_k(a)$ be the family $q(k)=ak(k+1)+\omega(2k+1)$ of Lemma~\ref{lem:quad}, in the index $k-s$ and with $\omega$ fixed (so that $\lambda_s=\frac12(1-\omega)$ does not depend on $a$), which contains our solution, and let $v_k=d\lambda_k/da$. Differentiating $f_k(\lambda_{k-1}(a),\lambda_k(a),\lambda_{k+1}(a))=0$ gives
$M_Pv=-(0,\dots,0,(\lambda_{e-2}-\lambda_{e-1})\,v_e)$, where $v=(v_{s+1},\dots,v_{e-1})$, $v_{s+1}=1$, and $v_e=-\frac12(-1)^jj(j+1)\ne0$. If $M_Px=0$, the first $j-2$ rows determine $x$ from its first entry, because the entries above the diagonal do not vanish; the vector $v$ satisfies the same rows, so $x=x_{s+1}v$, and the last row gives $x_{s+1}=0$. So $M_P$ is nonsingular.
\end{proof}

For example, a segment between two breaks consisting of a single active corner has $\lambda=\frac43$; three corners, the middle one a like break, have $\frac85,-\frac45,\frac85$; and two runs of length $2$ separated by a like break have $1,1,-\frac13,1,1$.

It remains to solve for the breaks and for $r$. We call a break with $\theta_i=\frac12$ a \emph{half break}; it has exactly one neighbor in a segment, and we write $\lambda$ for the value there (for $i=1$ this may be corner $0$, with $\lambda_0=1$). By Lemma~\ref{lem:seg}(2), $1\le\lambda<2$.

\begin{lemma}[Breaks]\label{lem:breaks}
Given the values of Lemma~\ref{lem:seg}, the remaining leading forms of the word vanish for the following values, and only for them.
\begin{enumerate}
\item[(H1)] A half break $i<h$ whose other neighbor is not a half break: $\mu_i^2=-\dfrac{\lambda^2}{8-2\lambda}$.
\item[(H2)] The half break $i=h$: $\mu_h^2=-\frac18\lambda^2$.
\item[(H3)] Two adjacent half breaks $i,i+1$, with the values $\lambda$ at $i-1$ and $\lambda'$ at $i+2$: $(\mu_i,\mu_{i+1})=\pm(\lambda U,\lambda'\kappa U)$, where either
\[ \kappa=-1,\quad U^2=-\frac{1}{2(4-\lambda-\lambda')},\qquad\text{or}\qquad \kappa=\frac{4-\lambda}{4-\lambda'},\quad U^2=-\frac{4-\lambda'}{8(4-\lambda)}. \]
\item[(B1)] An unlike break $i$, with the values $\lambda$, $\lambda'$ at its neighbors: $m_i=-\dfrac{\lambda^2+\lambda'^2}{2\lambda\lambda'}$.
\item[(B2)] Any other break $i\ge1$ with $\theta_i=0$: $m_i$ is one of the two roots of $8m^2+2\mu_{i-1}\mu_{i+1}m+\mu_{i-1}^2+\mu_{i+1}^2-8=0$, where $\mu_{h+1}=0$. These roots are real and different, with $1\le m_i^2<\frac98$ if $\mu_{i-1}\mu_{i+1}=0$.
\item[(C)] Corner $0$: $r=\frac1{16}(1-\lambda_1)^2$ if it is active; $r=\pm m_1/\sqrt{32}$ if it is a break and $\theta_1>0$; $r=\pm(m_1+2)/\sqrt{32}$ if it is a break and $\theta_1=0$.
\end{enumerate}
The number of solutions obtained in this way is the weight of the word. In all of them the unknowns $\mu_i$ are nonzero, $r\ne0$ if corner $0$ is a break, and the Jacobian determinant of the leading system is nonzero.
\end{lemma}
\begin{proof}
The forms are those of Lemma~\ref{lem:forms}. (H1), (H2): the form is $\frac14\lambda^2+(2-\frac12\lambda)\mu_i^2$, respectively $\frac14\lambda^2+2\mu_h^2$; the two roots are simple and nonzero. Note that $-1<\mu_i^2<0$ in (H1).
(H3): with $\mu_i=\lambda U$ and $\mu_{i+1}=\lambda'V$ the two forms are $\lambda^2$ and $\lambda'^2$ times
\[ \tfrac12(4-\lambda)U^2+\tfrac12\lambda'UV+\tfrac14,\qquad \tfrac12(4-\lambda')V^2+\tfrac12\lambda UV+\tfrac14. \]
Their difference vanishes exactly when $V=\kappa U$ with $(4-\lambda')\kappa^2-(\lambda'-\lambda)\kappa-(4-\lambda)=0$, that is, $\kappa=-1$ or $\kappa=(4-\lambda)/(4-\lambda')$, and then the first form gives $U^2=-1/\bigl(2(4-\lambda+\lambda'\kappa)\bigr)$, which is the value stated.
These are four different common zeros of two conics that have no common zero at infinity, since their parts of degree $2$ are $\frac12U\bigl((4-\lambda)U+\lambda'V\bigr)$ and $\frac12V\bigl((4-\lambda')V+\lambda U\bigr)$, and a common zero of these would require $\lambda=4$, $\lambda'=4$, or $\lambda+\lambda'=4$. By B\'ezout's theorem each is a simple zero, so the Jacobian determinant of the two forms does not vanish at them.
(B1): the form is linear in $m_i$ with coefficient $2\lambda\lambda'\ne0$. (B2): the neighbors of such a break that are half breaks are of type (H1), so $\mu_{i\pm1}^2\in(-1,0]$, and the discriminant of the quadratic is $4(\mu_{i-1}^2-8)(\mu_{i+1}^2-8)>0$; if one of them is $0$, the roots satisfy $m_i^2=1-\frac18\mu^2$, where $\mu$ is the other.
(C): $L_0$ is linear in $r$ in the first case and $\frac14m_1^2-8r^2$ or $(\frac12m_1+1)^2-8r^2$ in the others; here $m_1\ne0$ if $\theta_1>0$, and $m_1\ne-2$ if $\theta_1=0$ by (B2), since then $\mu_0=0$. So $r$ takes two simple nonzero values.

\emph{The Jacobian.} Order the unknowns, and the forms of the same corners, as follows: the corners of the segments, the half breaks, the other breaks, and $r$ with $L_0$. By Lemma~\ref{lem:forms} the forms of the segments involve only the unknowns of the segments, those of the half breaks involve in addition only the $\mu$'s, each form in (B1), (B2) involves, besides these, only its own $m_i$, and $L_0$ involves $r$ and $m_1$.
So the Jacobian matrix is block triangular, and its determinant is the product of the determinants of Lemma~\ref{lem:seg}(3), of the derivatives $\partial L_i/\partial\mu_i$ in (H1), (H2), the $2\times2$ determinants in (H3), the derivatives $\partial L_i/\partial m_i$ in (B1), (B2), and $\partial L_0/\partial r$. None of these vanishes.

\emph{The count.} A maximal set of $j$ consecutive breaks that lies between two runs gives no choice if $j=1$ (a like break belongs to a segment, an unlike one is (B1)), four solutions (H3) if $j=2$, and for $j\ge3$ two solutions (H1) at each end and two solutions (B2) at each of the $j-2$ breaks between them: $2^j$ in all.
A set of $j$ breaks after the last run consists of corner $h$ alone, with two solutions (H2), or of a half break (H1) and $j-1$ breaks (B2); a set of $j$ breaks before the first run consists of corner $0$, with two values of $r$, a half break (H1) if $j\ge2$, and $j-2$ breaks (B2); in the word without active corners all breaks $i\ge1$ are of type (B2).
In each case there are $2^j$ solutions, and the product is the weight of the word.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:runs}\,(i) and (ii)]
By Lemmas~\ref{lem:seg} and~\ref{lem:breaks} every word has as many admissible solutions of its leading system as its weight: the unknowns $m_i$ with $\theta_i>0$ are the $\lambda_i$ and $\mu_i$, which do not vanish; $r$ may vanish only when corner $0$ is active, where $\theta_0=0$ is the smallest value allowed; and the Jacobian determinant does not vanish.
Solutions that belong to different words are different, even if the words have the same orders: such words differ in the position of the like breaks of a segment, and by \eqref{eq:piece} $\lambda_i<0$ exactly at the like breaks.
The weights add up to $3^{h+1}$. By Lemma~\ref{lem:leading} these are all the admissible solutions of all leading systems, and (i) and (ii) follow.
\end{proof}

\subsection{From the curve to the chains}
The lift of a point of $G$ to a chain is governed by a few polynomial identities. Put $\sigma_0=(z_0+w_0)/(2\ii)$, so that $z_0=\ii(t+\sigma_0)$ and $\sigma_0^2=t^2-1$, and extend the notation of Section~\ref{sec:gram} to corner $0$ by
\[ c_0=t,\qquad \alpha_0=2y_0,\qquad \beta_0=2y_0t,\qquad \gamma_{h+1}=P_hw_h-Q_hz_h. \]
For $0\le i\le h$ let
\[ S_i=\alpha_ic_i-\beta_i,\qquad S'_i=\alpha_i-\beta_ic_i,\qquad \Gamma_i=\alpha_i\beta_i-4\rho_ic_i,\qquad g_i=\alpha_i^2-4\rho_i. \]
\begin{lemma}\label{lem:lift}
For arbitrary $y_0$ and nonzero $z_k$ with $w_k=1/z_k$, and for $1\le i\le h$,
\[ \sigma_i\gamma_i=S_i,\qquad \sigma_i\gamma_{i+1}=S'_i,\qquad \gamma_i\gamma_{i+1}=\Gamma_i,\qquad \gamma_i^2=g_i,\qquad \alpha_{i}=\beta_{i-1}+2, \]
and $\sigma_0\gamma_1=S'_0$. Consequently, for $0\le i<j\le h$,
\begin{equation}\label{eq:rel}
 \sigma_j\,S'_i\prod_{i<l<j}\Gamma_l=\sigma_i\,S_j\prod_{i<l<j}g_l.
\end{equation}
Moreover $S_i^2=g_i\,(c_i^2-1)$ and $S_i'^2=g_{i+1}\,(c_i^2-1)$ wherever both sides are defined.
\end{lemma}
\begin{proof}
With $\tau=z_iw_{i-1}$ as in the proof of Lemma~\ref{lem:ident}, $\gamma_{i+1}=P_iw_i-Q_iz_i=\frac12(\alpha_i+\gamma_i)(c_i-\sigma_i)-\frac12(\alpha_i-\gamma_i)(c_i+\sigma_i)=\gamma_ic_i-\alpha_i\sigma_i$, where we used $(P_i+z_i)w_i-(Q_i+w_i)z_i=P_iw_i-Q_iz_i$.
The first identity is \eqref{eq:step}, and $\gamma_i^2=g_i$, $\sigma_i^2=c_i^2-1$ are \eqref{eq:squares}. Hence $\sigma_i\gamma_{i+1}=S_ic_i-\alpha_i(c_i^2-1)=S'_i$ and $\gamma_i\gamma_{i+1}=g_ic_i-\alpha_iS_i=\Gamma_i$. The relation $\alpha_i=\beta_{i-1}+2$ is \eqref{eq:ab}, with $\beta_0=2y_0t$ from Lemma~\ref{lem:ident}.
For corner $0$, $\gamma_1=(\ii y_0+z_0)w_0-(-\ii y_0+w_0)z_0=\ii y_0(z_0+w_0)=-2y_0\sigma_0$, so $\sigma_0\gamma_1=-2y_0(t^2-1)=S'_0$.
For \eqref{eq:rel}: from $\gamma_{l+1}g_l=\gamma_l\Gamma_l$ we get $\gamma_j\prod_{i<l<j}g_l=\gamma_{i+1}\prod_{i<l<j}\Gamma_l$, and multiplying by $\sigma_i\sigma_j$ gives the claim. The last two identities follow from the first two and \eqref{eq:squares}.
\end{proof}
On $A$ the quantities $c_i,\alpha_i,\beta_i,\rho_i$ with $i\ge1$ are the polynomials of Definition~\ref{def:G}, and $\beta_0=\rho_1-\rho_0-1$, $\alpha_0=\beta_0/t$. The last two identities then hold on $G$: for $i\ge1$ both $S_i^2-g_i(c_i^2-1)$ and $S_i'^2-(\beta_i^2-4\rho_i)(c_i^2-1)$ equal $F_i$,
and $\beta_i^2-4\rho_i=g_{i+1}$ identically; for $i=0$, $F_0=0$ gives $g_1=\beta_0^2-4\rho_0=4\rho_0(t^2-1)=S_0'^2/(t^2-1)$.

Fix a branch of $G$, belonging to a word, with the leading solution of Lemmas~\ref{lem:seg} and~\ref{lem:breaks}. Along it every polynomial in $(\rho_0,E,c)$ is a Laurent series in $s=E^{-1/2}$; we write $f\approx\kappa E^g$ for its leading term. By \eqref{eq:form}, with $\lambda_i$, $\mu_i$ as in Section~\ref{sec:branches},
\begin{equation}\label{eq:orders}
\begin{aligned}
 \alpha_i&=\tfrac12(\lambda_{i-1}-\lambda_i)E+O(E^{1/2}), &\beta_i&=\tfrac12(\lambda_i-\lambda_{i+1})E+O(E^{1/2}),\\
 \alpha_i&=\tfrac12(\mu_{i-1}-\mu_i)E^{1/2}+O(1) &&\text{if }\lambda_{i-1}=\lambda_i=0,\\
 \beta_i&=\tfrac12(\mu_i-\mu_{i+1})E^{1/2}+O(1) &&\text{if }\lambda_i=\lambda_{i+1}=0,
\end{aligned}
\end{equation}
for $1\le i\le h$, respectively $0\le i\le h-1$, while $\beta_h=-1$ and $\rho_i=\frac12(1-\lambda_i)E+O(E^{1/2})$. (For $\alpha_1=\beta_0+2$ this uses the choice of $\theta_0$.)

\begin{lemma}\label{lem:flat}
Along a branch of $G$, $c_i-E$ is bounded for every flat corner $i\ge1$. Consequently $\beta_i$ is bounded whenever $i$ and $i+1$ are flat, $0\le i<h$.
\end{lemma}
\begin{proof}
For a flat corner $i\ge1$ write $c_i=E+d_i$; by \eqref{eq:form}, $d_i=\delta_iE^{1/2}+O(1)$, and we must show that $\delta_i=0$. Put $\delta_0=0$. If corners $0$ and $1$ are active then $\rho_0=r$ is bounded and $\beta_0=-\frac12d_1-\rho_0-1$, so in every case $\beta_i=\frac12(\delta_i-\delta_{i+1})E^{1/2}+O(1)$ when $i$ and $i+1$ are flat, and it is enough to show that all $\delta_i$ vanish.
Consider the terms of order $E^{5/2}$ in $F_i=\alpha_i^2+\beta_i^2-2c_i\alpha_i\beta_i+2d_i(1-c_i^2)$. The last term contributes $-2\delta_i$, and $\alpha_i^2+\beta_i^2=O(E^2)$. If $i-1$ and $i+1$ are flat, or $i=h$, then $c_i\alpha_i\beta_i=O(E^2)$, and so $\delta_i=0$.
If $i<h$ is the first corner of its stretch, then $i+1$ is flat, $\alpha_i\approx\frac12(y-1)E$ with $y=\lambda_{i-1}$, and $-2c_i\alpha_i\beta_i$ contributes $-\frac12(y-1)(\delta_i-\delta_{i+1})$; if $i<h$ is the last corner, with $y'=\lambda_{i+1}$, it contributes $-\frac12(1-y')(\delta_{i-1}-\delta_i)$. So
\[ (y+3)\,\delta_i=(y-1)\,\delta_{i+1},\qquad\text{respectively}\qquad (y'+3)\,\delta_i=(y'-1)\,\delta_{i-1}. \]
By Lemma~\ref{lem:seg}(2), $-1<y,y'\le0$. If the stretch has a corner with two flat neighbors, or contains corner $0$ or corner $h$, these relations give $\delta_i=0$ for all its corners, one after the other. Otherwise it consists of two corners $i,i+1$, and the two relations give $4(2+y+y')\,\delta_i=0$, so again $\delta_i=\delta_{i+1}=0$.
\end{proof}

For the next lemma let $0\le i<h$ and suppose that $|c_i|\to\infty$ and $|c_{i+1}|\to\infty$ along the branch; for $i\ge1$ this means $\theta_i>0$, and for $i=0$ it means that corner $0$ is active or $\theta_0=\frac12$. Put
\[ X'=\frac{S'_i}{c_i}=\frac{\alpha_i}{c_i}-\beta_i,\qquad X=\frac{S_{i+1}}{c_{i+1}}=\beta_i+2-\frac{\beta_{i+1}}{c_{i+1}}. \]
For a chain over a point of the branch, $\sigma_i^2=c_i^2-1$, so $\sigma_i/c_i$ is close to $1$ or to $-1$ when $|E|$ is large; we write $\varepsilon_i=\pm1$ accordingly.
\begin{lemma}\label{lem:adjacent}
Suppose in addition that $\alpha_i/c_i$ and $\beta_{i+1}/c_{i+1}$ have finite limits $\ell$ and $\ell'$.
\begin{enumerate}
\item[(a)] If $|\beta_i|\to\infty$, then $\varepsilon_{i+1}=-\varepsilon_i$ for every chain over a point of the branch with $|E|$ large.
\item[(b)] If $\beta_i$ is bounded and $\ell-\ell'\ne-2$, then $X$ and $X'$ tend to $1+\frac12(\ell-\ell')\ne0$, $g_{i+1}$ tends to the square of this number, and $\varepsilon_{i+1}=\varepsilon_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{eq:rel} with $j=i+1$, divided by $c_ic_{i+1}$, we have $(\sigma_{i+1}/c_{i+1})\,X'=(\sigma_i/c_i)\,X$. In case (a), $X'/\beta_i\to-1$ and $X/\beta_i\to1$, which gives $\varepsilon_{i+1}=-\varepsilon_i$.
In case (b), $X$ and $X'$ are bounded and $X+X'\to2+\ell-\ell'\ne0$. By Lemma~\ref{lem:lift}, $X'^2(1-c_i^{-2})^{-1}=g_{i+1}=X^2(1-c_{i+1}^{-2})^{-1}$, so $(X-X')(X+X')\to0$, hence $X-X'\to0$, and $X$, $X'$, and $g_{i+1}$ have the stated limits.
Then $(\sigma_{i+1}/c_{i+1})X'=(\sigma_i/c_i)X$ gives $\varepsilon_{i+1}=\varepsilon_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:runs}\,(iii)]
We show that $t$ and $g_1,\dots,g_h$ do not vanish identically on a branch of $G$. First $t=2\rho_0-E$ is $-E+2r$ if corner $0$ is active and $2rE^{\theta_0}$ with $r(0)\ne0$ if it is a break (Lemma~\ref{lem:breaks}). For $g_i=\alpha_i^2-4\rho_i$, where $\rho_i=O(E)$, we use \eqref{eq:orders}.
If $\lambda_{i-1}\ne\lambda_i$, then $g_i\approx\frac14(\lambda_{i-1}-\lambda_i)^2E^2$. If $\lambda_{i-1}=\lambda_i=0$, then $g_i\approx\bigl(\frac14(\mu_{i-1}-\mu_i)^2-2\bigr)E$, and the coefficient is not zero, because $(\mu_{i-1}-\mu_i)^2$ is real and not positive: by Lemma~\ref{lem:breaks} it is $0$, or $\mu^2$ for a half break of type (H1), or $(\lambda-\lambda'\kappa)^2U^2$ for a pair of type (H3).
By Lemma~\ref{lem:seg}(2) the remaining case is that $i-1$ and $i$ are flat. Then Lemma~\ref{lem:adjacent}(b) applies to the pair $(i-1,i)$: $\beta_{i-1}$ is bounded by Lemma~\ref{lem:flat}, and by \eqref{eq:orders}
\[ \ell=\tfrac12(\lambda_{i-2}-1)\ \text{ or }\ 0,\qquad \ell'=\tfrac12(1-\lambda_{i+1})\ \text{ or }\ 0, \]
where the value $0$ occurs when the neighbor is flat or missing (for $i-1=0$, $\ell=\lim\beta_0/t^2=0$). By Lemma~\ref{lem:seg}(2) the values $\lambda_{i-2}$, $\lambda_{i+1}$ that occur lie in $(-1,0]$, so $-2<\ell-\ell'\le0$, and $g_i$ has a nonzero limit.

So for $|E|$ large every point of the branch is nondegenerate, and by Lemma~\ref{lem:finite} exactly two chains lie over it, exchanged by the reflection. By (i) this accounts for all chains with $|E|$ large: there are $2\cdot3^{h+1}$ of them for each value of $E$, and all are nondegenerate. Since the number of points in a fiber of the finite map $E\colon W\to\C$ is the same outside a finite set, a generic value of the energy is taken by $2\cdot3^{h+1}$ chains.
Every irreducible component of $W$ contains chains with $|E|$ arbitrarily large, because $E$ is a finite map on it; so every component is nondegenerate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:runs}\,(iv)]
Follow one of the two chains over a branch of $G$ along a ray. If $\theta_i=0$, then $c_i$ is bounded and so are the roots $\tau_i^{\pm1}$ of $\tau^2-2c_i\tau+1$, so $e_i=0$; similarly $e_0=0$ if $t$ is bounded. If $\theta_i>0$, then $\tau_i=c_i+\sigma_i$ and $\tau_i^{-1}=c_i-\sigma_i$,
so $\tau_i/(2c_i)\to1$ if $\varepsilon_i=1$ and $2c_i\tau_i\to1$ if $\varepsilon_i=-1$: thus $e_i=\varepsilon_i\theta_i$. In the same way $e_0=\varepsilon_0$ if corner $0$ is active and $e_0=\frac12\varepsilon_0$ if $\theta_0=\frac12$, which happens exactly when corner $0$ is a break and corner $1$ is active.
So we have to determine the signs $\varepsilon_i$. In each application of Lemma~\ref{lem:adjacent} below, the limits $\ell$ and $\ell'$ are finite by \eqref{eq:orders}; for corner $0$, where the quantity concerned is $\beta_0/t^2$, it tends to $0$ if corner $0$ is active ($\beta_0=O(E)$ and $t\approx-E$), and to $-4/\lambda_1$ if corner $0$ is a break and corner $1$ is active ($\beta_0\approx-\frac12\lambda_1E$ and $t^2\approx4r^2E$ with $r(0)^2=\lambda_1^2/32$).

\emph{Within a run.} Two consecutive corners $i,i+1$ of a run are flat, and Lemma~\ref{lem:adjacent}(b) applies to them, as in the proof of (iii). So $\varepsilon$ is constant on each run; call its value the sign of the run.

\emph{Like breaks and half breaks.} Let $i,i+1$ be consecutive corners of a segment that are not both flat; then $|\beta_i|\approx\frac12|\lambda_i-\lambda_{i+1}|\,|E|\to\infty$ by Lemma~\ref{lem:seg}(2), and Lemma~\ref{lem:adjacent}(a) gives $\varepsilon_{i+1}=-\varepsilon_i$.
A like break is not flat, so its sign is opposite to those of the two runs next to it, which therefore have the same sign $\sigma$, and $e_i=-\sigma$. Next let one of $i,i+1$ be a half break and the other its neighbor in a segment, with value $\lambda$; then $\beta_i\approx\pm\frac12\lambda E$, and again $\varepsilon_{i+1}=-\varepsilon_i$.
So a half break next to a run of sign $\sigma$ has $e_i=-\frac12\sigma$; for corner $0$ this is the case $\theta_0=\frac12$. All this agrees with Definition~\ref{def:word}, and it remains to compare the signs of two consecutive runs that are not separated by a like break.

\emph{Unlike breaks.} Let $i$ be an unlike break, with the values $\lambda,\lambda'$ at $i-1$, $i+1$. By \eqref{eq:orders}, $S'_{i-1}/c_{i-1}\approx-\beta_{i-1}\approx-\frac12\lambda E$, $S_{i+1}/c_{i+1}\approx\alpha_{i+1}\approx-\frac12\lambda'E$, $g_i\approx\frac14\lambda^2E^2$, and $\Gamma_i\approx\alpha_i\beta_i\approx-\frac14\lambda\lambda'E^2$.
Dividing \eqref{eq:rel} for the pair $(i-1,i+1)$ by $c_{i-1}c_{i+1}$ and comparing leading terms gives $\varepsilon_{i+1}\cdot\frac18\lambda^2\lambda'=-\varepsilon_{i-1}\cdot\frac18\lambda^2\lambda'$: the two runs have opposite signs.

\emph{Two breaks between two runs.} Let $k,k+1$ be half breaks of type (H3), with $\mu_k=\lambda U$ and $\mu_{k+1}=\lambda'\kappa U$. Here $\alpha_k/c_k\approx E^{1/2}/(2U)$, $\beta_{k+1}/c_{k+1}\approx-E^{1/2}/(2\kappa U)$, and $\beta_k\approx\frac12(\lambda-\lambda'\kappa)UE^{1/2}$,
so \eqref{eq:rel} for the pair $(k,k+1)$ gives
\[ \varepsilon_{k+1}\bigl(1-(\lambda-\lambda'\kappa)U^2\bigr)=\varepsilon_k\bigl((\lambda-\lambda'\kappa)U^2+\kappa^{-1}\bigr). \]
For $\kappa=-1$ the two brackets are $1+w$ and $-(1+w)$ with $w=(\lambda+\lambda')/(2(4-\lambda-\lambda'))>0$; for $\kappa=(4-\lambda)/(4-\lambda')$ both are equal to $(8-\lambda-\lambda')/(2(4-\lambda))$. So $\varepsilon_{k+1}=-\varepsilon_k$ for the two solutions with $\kappa=-1$ and $\varepsilon_{k+1}=\varepsilon_k$ for the two others.
Since the half breaks have the signs opposite to the adjacent runs, the two runs have opposite signs in the first case and equal signs in the second.

\emph{Three or more breaks between two runs.} Let the breaks be $k,\dots,k+j-1$ with $j\ge3$; the first and the last are half breaks of type (H1), with coefficients $u=\mu_k$, $v=\mu_{k+j-1}$ and adjacent values $\lambda$, $\lambda'$, and the others are of type (B2). We use \eqref{eq:rel} for the pair $(k,k+j-1)$, divided by $c_kc_{k+j-1}$. By \eqref{eq:orders},
\begin{gather*}
 \frac{S'_k}{c_k}\approx\frac{\lambda-u^2}{2u}\,E^{1/2},\qquad\frac{S_{k+j-1}}{c_{k+j-1}}\approx\frac{\lambda'-v^2}{2v}\,E^{1/2},\\
 g_l\approx\bigl(\tfrac14\mu_{l-1}^2-2\bigr)E,\qquad\Gamma_l\approx-\bigl(\tfrac14\mu_{l-1}\mu_{l+1}+2m_l\bigr)E
\end{gather*}
for $k<l<k+j-1$. The first three coefficients are not zero, since $u^2,v^2,\mu_{l-1}^2\le0$. For $j=3$ there is one break in between, with $m=m_{k+1}$ a root of $8m^2+2uvm+u^2+v^2-8=0$, that is, $(8m+uv)^2=(u^2-8)(v^2-8)\ne0$; so the two roots give opposite nonzero values of the coefficient $-\frac14(uv+8m)$ of $\Gamma_{k+1}$, while nothing else changes, and therefore opposite relations $\varepsilon_{k+j-1}=\pm\varepsilon_k$.
For $j\ge4$ no break has two half breaks as neighbors, so $\Gamma_l\approx-2m_lE$ with $m_l\ne0$; the two roots of (B2) at $k+1$ are $m_{k+1}=\pm(1-\frac18u^2)^{1/2}$, no other leading form involves $m_{k+1}$, and none of the other leading coefficients above depends on it. So changing the sign of $m_{k+1}$ maps the solutions of the leading system to each other and reverses the relation between $\varepsilon_k$ and $\varepsilon_{k+j-1}$.
In both cases, for every choice of the other unknowns, half of the solutions give equal signs to the two runs.

\emph{Conclusion.} The signs of the runs form a sign pattern of the word, and the exponents are those of Definition~\ref{def:word}; the reflected chain has the opposite signs. The solutions of the leading system of a word are obtained by independent choices at the maximal sets of consecutive breaks (Lemma~\ref{lem:breaks}),
and we have seen that for each such set of at least two breaks between two runs, half of the choices give equal signs to these runs. So the branches of the word are equally distributed among its sign patterns up to a change of all signs.
\end{proof}

\subsection{The count on the invariant curve}
Both counts can be read off on $G$ itself, through the function $T=(z_h-w_h)/(2\ii)$, which the reflection $z_k\mapsto-w_k$ leaves fixed. Let $a_i=(z_i-w_i)/(2\ii)$ and $b_i=(z_i+w_i)/(2\ii)$. From $z_i=z_{i-1}\tau_i$ we get $a_i=a_{i-1}c_i+b_{i-1}\sigma_i$ and $b_i=b_{i-1}c_i+a_{i-1}\sigma_i$. The reflection fixes $a_i$ and
$x_i:=b_i\gamma_{i+1}$, and by Lemma~\ref{lem:lift}
\begin{equation}\label{eq:Trec}
 a_0=t,\quad x_0=-2y_0(t^2-1),\qquad g_i\,a_i=g_ic_i\,a_{i-1}+S_i\,x_{i-1},\qquad g_i\,x_i=\Gamma_i\,(c_i\,x_{i-1}+S_i\,a_{i-1}),
\end{equation}
where $y_0=(\rho_1-\rho_0-1)/(2t)$. Hence $T$ is the restriction to $G$ of the rational function $a_h$ on $A$ defined by \eqref{eq:Trec}, which is regular where $t\,g_1\cdots g_h\ne0$, that is, at the nondegenerate points of $G$.

\begin{proposition}\label{prop:countG}
The nondegenerate critical points correspond one-to-one with the nondegenerate points of $G$ with $T=0$, and the generic count $D_h$ is the number of nondegenerate points of $G$ at which $T$ takes a generic value.
\end{proposition}
\begin{proof}
Over a nondegenerate point $g\in G$ there are exactly two chains, exchanged by the reflection (Lemma~\ref{lem:finite}), with last directions $z_h$ and $-1/z_h$; these are the two roots of $z^2-2\ii T(g)z-1$. If $T(g)=0$ the roots are $\pm1$ and exactly one of the chains
is a critical point. If $T(g)=(\zeta-\zeta^{-1})/(2\ii)$ with $\zeta^2\ne-1$, exactly one of them has $z_h=\zeta$. By Theorem~\ref{thm:runs}(iii) the degenerate chains are finite in number, and for generic $\zeta$ none of them has $z_h=\zeta$.
\end{proof}
\subsection{The generating function and the asymptotics of \texorpdfstring{$D_h$}{D\_h}}
Let $D_0=1$, the value of the right-hand side of \eqref{eq:runformula} for $h=0$.
\begin{proposition}\label{prop:genfun}
The generic counts have the generating function
\begin{equation}\label{eq:genfun}
 \sum_{h\ge0}D_h\,x^{h+1}=\frac{x\,(1-3x^2)\sqrt{1-x}}{(1-3x)^{3/2}\sqrt{(1+x)(1-x-4x^2)}}.
\end{equation}
Consequently
\begin{equation}\label{eq:constant}
 D_h\sim\frac{2}{\sqrt\pi}\,3^h\sqrt h\qquad(h\to\infty),
\end{equation}
and for all $h\ge0$
\begin{multline}\label{eq:rec}
 (h+5)(h^2+13h+39)\,D_{h+5}-2(h+6)(2h^2+24h+67)\,D_{h+4}-2(h+1)(h^2+16h+54)\,D_{h+3}\\
 +2(h+9)(8h^2+65h+117)\,D_{h+2}+(h^3+24h^2+164h+441)\,D_{h+1}\\
 -6(2h+1)(h^2+15h+53)\,D_h=0.
\end{multline}
\end{proposition}
\begin{proof}
Let $\Phi(x,v)=\sum_{h\ge0}x^{h+1}\sum_R2^{h+1-|R|}\,\mathbb E\,v^{2a}$, with $a=\sum_r\sigma_r\ell_r$ as in \eqref{eq:runformula}, the inner sum being over all subsets $R$ of $\{0,\dots,h\}$. A run of length $k$ has $2\ell=2k-2$, $2k-1$, or $2k$ according as it contains neither end of the chain, one, or both, and a maximal set of $j$ consecutive breaks has weight $2^j$. So with
\begin{gather*}
 B=\frac{2x}{1-2x},\qquad r=\sum_{k\ge1}x^k\,\frac{v^{2k-2}+v^{2-2k}}2,\\
 e=\sum_{k\ge1}x^k\,\frac{v^{2k-1}+v^{1-2k}}2,\qquad f=\sum_{k\ge1}x^k\,\frac{v^{2k}+v^{-2k}}2
\end{gather*}
we have
\[ \Phi=f+\frac{(1+e)^2B}{1-rB} : \]
either all corners are active, or the corners form blocks of breaks separated by runs that contain no end of the chain, possibly preceded and followed by a run that contains one end. This is a rational function of $x$ and $v$ with $\Phi(x,1/v)=\Phi(x,v)$.
For small $|x|$ it is analytic in $v$ in a neighborhood of the unit circle, and since $D_h=\sum_R2^{h+1-|R|}\,\mathbb E|a|$ and $a$ is symmetric,
\[ \sum_{h\ge0}D_hx^{h+1}=\sum_{m\ge1}m\,[v^m]\Phi=\frac1{2\pi\ii}\oint_{|v|=1+\epsilon}\frac{\Phi(x,v)}{(v-1)^2}\,dv, \]
because $\sum_{m\ge1}m\,v^{-m-1}=(v-1)^{-2}$ for $|v|>1$. The residue of the integrand at $v=1$ is $\partial_v\Phi(x,1)=0$, by the symmetry. To find the other poles put $V=v^2$; the sum of the integrand over the two square roots $\pm v$ of $V$ is $g_o(V)\,dV$, where
\[ g_o(V)=\frac{-x\bigl((3x^2+4x-1)(V^2+1)-(6x^2+2x+4)V\bigr)}{(V-1)^2\bigl(A\,(V^2+1)-C\,V\bigr)} \]
with $A=x(x^2+2x-1)$ and $C=2x^3+x^2+2x-1$.
The two roots of $A(V^2+1)-CV$ have product $1$ and sum $S=C/A$, which is close to $1/x$ for small $x$; so exactly one of them, $V_0$, lies inside the contour, and it is close to $x$. There $(V_0-1)^2=V_0(S-2)$, the derivative of $A(V^2+1)-CV$ is $A(V_0-V_0^{-1})=-A\sqrt{S^2-4}$, and the numerator is
$-xV_0\bigl((3x^2+4x-1)S-(6x^2+2x+4)\bigr)=-xV_0(1-x)^2(1-3x^2)/A$. Moreover
\[ S-2=-\frac{(1-3x)(1-x)}{A},\qquad S+2=-\frac{(1+x)(1-x-4x^2)}{A}, \]
so that $A^2(S^2-4)=\Delta:=(1-3x)(1-x)(1+x)(1-x-4x^2)$ and, since $A<0$ for small $x>0$, $-A\sqrt{S^2-4}=\sqrt\Delta$. The residue of $g_o$ at $V_0$ is therefore $x(1-x)(1-3x^2)/\bigl((1-3x)\sqrt\Delta\bigr)$, which is \eqref{eq:genfun}.

For \eqref{eq:constant} write the right-hand side of \eqref{eq:genfun} as $(1-3x)^{-3/2}H(x)$. The function $H$ is analytic for $|x|<\frac18(\sqrt{17}-1)=0.39\dots$, the smallest modulus of a zero of $(1-x)(1+x)(1-x-4x^2)$, and $H(\frac13)=\frac13$. The coefficients $b_n=3^n\binom{n+1/2}{n}$ of $(1-3x)^{-3/2}$ satisfy $b_n\sim\frac{2}{\sqrt\pi}3^n\sqrt n$ and $b_{n-k}\le3^{-k}b_n$,
so $D_h/b_{h+1}=\sum_kH_k\,b_{h+1-k}/b_{h+1}\to\sum_kH_k3^{-k}=H(\tfrac13)$ by dominated convergence, where $H=\sum_kH_kx^k$. Hence $D_h\sim\frac13b_{h+1}\sim\frac2{\sqrt\pi}3^h\sqrt h$.

Finally let $F=\sum_hD_hx^h$. By \eqref{eq:genfun},
\[ \frac{F'}{F}=-\frac{6x}{1-3x^2}-\frac1{2(1-x)}+\frac9{2(1-3x)}-\frac1{2(1+x)}+\frac{1+8x}{2(1-x-4x^2)}, \]
a rational function, so every expression $P(x\frac{d}{dx})(x^{-j}F)$ with a polynomial $P$ is a rational multiple of $F$. The recurrence \eqref{eq:rec} says that a sum of six such expressions vanishes; substituting $F'/F$, this becomes an identity of rational functions, which is verified by expanding both sides.
\end{proof}
The asymptotic formula has a simple interpretation. Weighting the sets $R$ by $2^{h+1-|R|}/3^{h+1}$ makes the corners independent, each active with probability $\frac13$, and $D_h=3^{h+1}\,\mathbb E|a|$, where $a$ is a sum of independent symmetric terms, one for each run; it has variance $\frac29h+O(1)$, and \eqref{eq:constant} agrees with the mean absolute value $\sqrt{2/\pi}\,\sqrt{2h/9}$ of the normal variable with this variance.
The convergence is slow: $D_h/(3^h\sqrt h)=1.0866$ at $h=14$, $1.1201$ at $h=50$, and $1.1255$ at $h=128$, against $2/\sqrt\pi=1.1284$. The characteristic polynomial of \eqref{eq:rec} is $(x-3)(x-1)(x+1)(x^2-x-4)$.

\begin{remark}
The equations \eqref{eq:unit}--\eqref{eq:pendant} are $2h$ quadrics and one linear equation, which gives the B\'ezout bound $4^h$
for $N_h$. By Corollary~\ref{cor:D} and \eqref{eq:constant} the number of isolated critical points is $O(3^h\sqrt h)$; for $20$ sides the bound is $D_9=62910$, against $N_9=60846$ and $4^9=262144$.
\end{remark}

\subsection{The mixed volume}
The values of $D_h$ can be compared with the mixed volume of the critical system in the following form. The unknowns are $P_0=\ii y_0$ and $P_i$, $Q_i$ for $1\le i\le h$; put $Q_0=-P_0$, $P_{h+1}=P_h-1$, $Q_{h+1}=Q_h-1$, $z_i=P_{i+1}-P_i$, and $w_i=Q_{i+1}-Q_i$. The equations are
\begin{gather*}
 z_iw_i=1\quad(0\le i\le h-1),\qquad P_h+Q_h=1,\\
 4P_iQ_i+z_{i-1}w_i+z_iw_{i-1}=-4P_0^2+\ii(z_0-w_0)\quad(1\le i\le h),
\end{gather*}
which is \eqref{eq:zw} with $z_h=w_h=-1$. Let $\MV_h$ be the mixed volume of the Newton polytopes of these $2h+1$ equations. By Bernstein's theorem \cite{Bernstein}, $\MV_h$ bounds the number of isolated solutions with all coordinates nonzero for every choice of
coefficients, with equality for generic coefficients. (The critical points with $y_0=0$ or some $P_iQ_i=0$ are not counted by this bound.) The critical system has special coefficients, but its mixed volume equals the generic count in every case in which it is known.
\begin{conjecture}\label{conj:generic}
$\MV_h=D_h$ for every $h$.
\end{conjecture}
This holds for $h\le18$ (Section~\ref{sec:numerics}). Since $D_h$ is given by \eqref{eq:runformula}, the conjecture is a combinatorial statement about the Newton polytopes of the system.

\section{Lost chains and their escape rates}\label{sec:lost}

The number of critical points is smaller than $D_h$ by the number of chains that escape to infinite energy as the direction of the last side tends to the one required by the polygon problem. In this section we determine the branches along which this happens (Theorem~\ref{thm:limits}, Corollary~\ref{cor:lost}) and the second term of $z_h$ along them, which gives the rate of escape except on a few branches where it vanishes (Theorem~\ref{thm:second}, Corollary~\ref{cor:rate}); on those the escape is faster by at least one order, by a first-variation formula for the area (Lemma~\ref{lem:area}, Corollary~\ref{cor:area}, bound \eqref{eq:Nbound2}, Conjecture~\ref{conj:lost}).

\subsection{Leading coefficients}\label{sec:leadcoef}
On a branch of $G$ the leading coefficients of the $c_i$ are those of Lemmas~\ref{lem:seg} and~\ref{lem:breaks}, and by the proof of Theorem~\ref{thm:runs}(iv) a corner $i$ of a segment has $\tau_i\approx(2\lambda_iE)^{e_i}$, with $e_i=\sigma$ on the runs of the segment and $e_i=-\sigma$ at its like breaks, where $\sigma$ is the common sign of its runs.
So a segment contributes to $z_h=z_0\tau_1\cdots\tau_h$ a power of $E$ and a constant, which we evaluate next.
Consider a segment that contains neither corner $0$ nor corner $h$, with corners $i_1,\dots,i_L$ and runs of lengths $k_1,\dots,k_p$, and put
\[ \ell=\sum_jk_j-p,\qquad M=\frac{2}{\lambda_{i_1}\lambda_{i_L}}\prod_{i}|2\lambda_i|^{\pm1}, \]
with the exponent $+1$ on the runs and $-1$ at the like breaks; $\ell$ is the sum of the numbers $\ell_r$ of \eqref{eq:aword} over the runs of the segment.
\begin{proposition}\label{prop:K}
$M=2^{\ell}K$, where $K$ depends only on which runs have length $1$:
\begin{equation}\label{eq:K}
 K=\begin{cases}2p+1&\text{if all runs have length }1,\\[2pt] 4\,(q_{\mathrm L}+1)(q_{\mathrm R}+1)\prod_j(2q_j+3)&\text{otherwise,}\end{cases}
\end{equation}
$q_{\mathrm L}$ and $q_{\mathrm R}$ being the numbers of runs of length $1$ before the first and after the last longer run, and $q_j$ the numbers of runs of length $1$ between consecutive longer runs.
\end{proposition}
\begin{proof}
By \eqref{eq:piece}, in a piece with ends $s$, $e$, and $j=e-s$ the corner $k=s+m$ has
\[ \lambda_k=\frac{(m+1)(j-m+1)}{j+1}\quad\text{if it is active},\qquad|\lambda_k|=\frac{m(j-m)}{j+1}\quad\text{if it is a like break.} \]
If all runs have length $1$, the segment is one piece between two breaks, with $j=2p$, active corners at the odd $m$, and like breaks at the even $m$. As $m$ runs over the odd numbers, $m+1$ and $j-m+1$ run over the even numbers from $2$ to $2p$; as $m$ runs over the even numbers from $2$ to $2p-2$, so do $m$ and $j-m$. Hence
$\prod_i|2\lambda_i|^{\pm1}=(2p)^2\cdot\frac{2}{2p+1}$, and with $\lambda_{i_1}=\lambda_{i_L}=\frac{4p}{2p+1}$ we get $M=2p+1$, while $\ell=0$.

Otherwise the segment consists of stretches of flat corners, where $\lambda=1$, and of pieces. A piece between a break and a flat corner that contains $q\ge1$ runs has $j=2q+1$ and as many like breaks as active corners; the same count gives the product $2q+1$ for it, and the value next to the break is $\frac{2j}{j+1}=\frac{2q+1}{q+1}$.
So this piece and the factor $1/\lambda$ of its end of the segment contribute $q+1$ to $M$, which is also the contribution of an end without such a piece, where $\lambda=1$. A piece between two flat corners that contains $q\ge0$ runs has $j=2q+2$, like breaks at the odd $m$, and active corners at the even $m$; the factors $m+1$, $j-m+1$ of the active corners and $m$, $j-m$ of the like breaks cancel except for two factors $1$,
and the powers of $2/(j+1)$ leave $\frac12(2q+3)$. If there are $u$ runs of length at least $2$, with $F$ corners in all, then
\[ M=2\cdot2^{F}\,(q_{\mathrm L}+1)(q_{\mathrm R}+1)\prod_{j=1}^{u-1}\frac{2q_j+3}2 =2^{F-u}\cdot4\,(q_{\mathrm L}+1)(q_{\mathrm R}+1)\prod_j(2q_j+3), \]
and $\ell=F-u$, because a run of length $1$ contributes $0$ to $\ell$.
\end{proof}
So $K=3,5,7$ for the patterns $(1)$, $(1,1)$, $(1,1,1)$ of run lengths, $K=4$ for a single run of length at least $2$, $K=12$ for $(1,1,2)$, and $K=16$ for $(1,2,1)$.

It remains to find the contributions of the breaks and of $z_0$. For the corners with $\theta_i>0$ they follow from the signs $\varepsilon_i=e_i/\theta_i$ of the proof of Theorem~\ref{thm:runs}(iv): $\tau_i/(2c_i)^{\varepsilon_i}\to1$, and $z_0/\bigl(\ii\,(2t)^{\varepsilon_0}\bigr)\to1$ when $|t|\to\infty$.
At the breaks with bounded $c_i$ the limit of $\tau_i$ is one of the two roots of $\tau^2-2m_i\tau+1$, and the choice has to be determined. For $\lambda<4$ put
\[ p(\lambda)=\frac{2}{\sqrt{4-\lambda}},\qquad\text{so that}\qquad \lambda=4-\frac4{p^2},\qquad \mu^2=-\frac{\lambda^2}{8-2\lambda}=-\frac{\lambda^2p^2}8 \]
for a half break of type (H1) next to a corner with the value $\lambda$.

\begin{lemma}[Bounded breaks]\label{lem:bounded}
Consider a chain over a branch of $G$ that belongs to a word, with its sign pattern.
\begin{enumerate}
\item[(a)] At an unlike break $i$, with the values $\lambda$ at $i-1$ and $\lambda'$ at $i+1$, $\tau_i\to(-\lambda'/\lambda)^{\sigma}$, where $\sigma$ is the sign of the run of corner $i-1$.
\item[(b)] At any other break $i\ge1$ with $\theta_i=0$,
\[ \tau_i\to\pm\prod p(\lambda)^{\sigma}, \]
the product being over those neighbors of $i$ that are half breaks; for such a neighbor, $\lambda$ is the value at its other neighbor and $\sigma$ the sign of the run there. In particular $\tau_i\to\pm1$ if no neighbor of $i$ is a half break.
\item[(c)] If corner $0$ is a break and corner $1$ is a half break, then $z_0\to\pm p(\lambda_2)^{\sigma}$, where $\sigma$ is the sign of the run of corner $2$. If corners $0$ and $1$ are breaks and $\theta_1=0$, then $z_0\to\pm1$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use \eqref{eq:rel} for two adjacent corners, $\sigma_j\,S'_{j-1}=\sigma_{j-1}\,S_j$, the expansions \eqref{eq:orders}, and the signs $\varepsilon_j=\lim\sigma_j/c_j$ found in the proof of Theorem~\ref{thm:runs}(iv).

(a) Here $\varepsilon_{i-1}=\sigma$, $S'_{i-1}/c_{i-1}\approx-\frac12\lambda E$ (for $i=1$, with corner $0$ active: $S'_0/t=\beta_0/t^2-\beta_0\approx-\frac12E$ and $\lambda_0=1$), and
\[ S_i=\alpha_ic_i-\beta_i=\tfrac12(\lambda m_i+\lambda')E+O(E^{1/2}),\qquad \lambda m_i+\lambda'=\frac{\lambda'^2-\lambda^2}{2\lambda'} \]
by (B1). So
$\sigma_i=(\sigma_{i-1}/c_{i-1})\,S_i\,(S'_{i-1}/c_{i-1})^{-1}\to\sigma\,(\lambda^2-\lambda'^2)/(2\lambda\lambda')$, and $\tau_i=c_i+\sigma_i$ tends to $-\lambda'/\lambda$ if $\sigma=1$ and to $-\lambda/\lambda'$ if $\sigma=-1$.

(b) The neighbors of $i$ are breaks with $\theta=0$, half breaks of type (H1), or corner $0$. If neither is a half break, then $m_i=\pm1$ by (B2), and $\tau_i\to\pm1$. Suppose that $i-1$ is a half break, with $c_{i-1}\approx uE^{1/2}$, next to a corner with value $\lambda$ in a run of sign $\sigma$, and let $v=\mu_{i+1}$, which is $0$ unless $i+1$ is a half break. Then $\varepsilon_{i-1}=-\sigma$,
\[ \frac{S'_{i-1}}{c_{i-1}}=\frac{\alpha_{i-1}}{c_{i-1}}-\beta_{i-1}\approx\frac{\lambda-u^2}{2u}\,E^{1/2},\qquad S_i=\alpha_ic_i-\beta_i=\tfrac12(um_i+v)E^{1/2}+O(1), \]
and therefore
\begin{equation}\label{eq:sigmab}
 \sigma_i\to-\sigma\,\frac{u\,(um_i+v)}{\lambda-u^2}=\sigma\,\frac{p^2-1}{p^2+1}\Bigl(m_i+\frac vu\Bigr),\qquad p=p(\lambda),
\end{equation}
because $u^2/(\lambda-u^2)=-\lambda/(8-\lambda)=-(p^2-1)/(p^2+1)$. If $v=0$, then by (B2) $m_i^2=1-\frac18u^2=(p^2+1)^2/(4p^2)$, so $m_i=\pm\frac12(p+p^{-1})$ and $\tau_i\to m_i\bigl(1+\sigma\frac{p^2-1}{p^2+1}\bigr)=\pm p^{\sigma}$.
If $i+1$ is a half break as well, next to a corner with value $\lambda'$ in a run of sign $\sigma'$, write $q=p(\lambda')$, $u=\varsigma\,\ii\lambda p/\sqrt8$, and $v=\varsigma'\,\ii\lambda'q/\sqrt8$ with signs $\varsigma,\varsigma'$, so that $v/u=\varsigma\varsigma'\,p(q^2-1)/\bigl(q(p^2-1)\bigr)$. The two roots of the quadratic (B2) are
\[ m_i=\varsigma\varsigma'\,\frac{pq+(pq)^{-1}}2\qquad\text{and}\qquad m_i=-\varsigma\varsigma'\,\frac{p/q+q/p}2, \]
since their sum is $-\frac14uv=\varsigma\varsigma'(p^2-1)(q^2-1)/(2pq)$ and their product is $\frac18(u^2+v^2)-1=-\frac14(p^2+p^{-2}+q^2+q^{-2})$.
The relation between the signs of the two runs in the proof of Theorem~\ref{thm:runs}(iv) is
$\varepsilon_{i+1}\,\frac{\lambda-u^2}{2u}\bigl(-\frac14(uv+8m_i)\bigr)=\varepsilon_{i-1}\,\frac{\lambda'-v^2}{2v}\bigl(\frac14u^2-2\bigr)$. Here $\frac{\lambda-u^2}{2u}=-\varsigma\,\ii\,(p^2+1)/(\sqrt2\,p)$, likewise for $v$, $\frac14u^2-2=-(p^2+1)^2/(2p^2)$, and $uv+8m_i=\pm2\varsigma\varsigma'(p^2+1)(q^2+1)/(pq)$ for the first and the second root.
So for the first root $\varepsilon_{i+1}=\varepsilon_{i-1}$, that is, $\sigma'=\sigma$, and \eqref{eq:sigmab} gives $\tau_i\to\varsigma\varsigma'(pq)^{\sigma}$; for the second $\sigma'=-\sigma$, and $\tau_i\to-\varsigma\varsigma'(p/q)^{\sigma}$. In both cases $\tau_i\to\pm p^{\sigma}q^{\sigma'}$.
The case in which only $i+1$ is a half break is symmetric: the relation for the pair $(i,i+1)$ gives $\sigma_i\to-\sigma'\,v(vm_i+u)/(\lambda'-v^2)$.

(c) In the first case $\theta_0=0$, $t\to2r$ with $r^2=u^2/32$ and $u=\mu_1$, and $\varepsilon_1=-\sigma$. With $c_0=t$ and $\alpha_0=\beta_0/t$ we have $S'_0=\beta_0(1-t^2)/t$, where $\beta_0\approx-\frac12uE^{1/2}$, and $S_1/c_1\approx\frac{\lambda-u^2}{2u}E^{1/2}$ with $\lambda=\lambda_2$. So
\[ \sigma_0=\frac{\sigma_1}{c_1}\cdot\frac{S'_0}{S_1/c_1}\to\sigma\,\frac{u^2}{\lambda-u^2}\cdot\frac{1-4r^2}{2r}=-\sigma\,\frac{(p^2-1)(p^2+1)}{4p^2\,t},\]
using $1-4r^2=1-\frac18u^2=(p^2+1)^2/(4p^2)$. Since $t\to\pm\ii(p^2-1)/(2p)$, we get $\sigma_0\to\pm\ii\sigma(p^2+1)/(2p)$ and $z_0=\ii(t+\sigma_0)\to\mp\sigma p^{\sigma}$.
In the second case $\theta_0=-\frac12$, so $t\to0$, $\sigma_0^2=t^2-1\to-1$, and $z_0\to\pm1$.
\end{proof}

\begin{theorem}\label{thm:limits}
Consider a chain over a branch of $G$ that belongs to a word, with its sign pattern $\sigma$ and the exponent $a=\sum_r\sigma_r\ell_r$ of $z_h$.
\begin{enumerate}
\item[(i)] If corners $0$ and $h$ are breaks, then
\begin{equation}\label{eq:zhcoef}
 \frac{z_h^2}{(2E)^{2a}}\to\prod_{\text{segments }s}K_s^{2\sigma_s},
\end{equation}
where $\sigma_s$ is the sign of the runs of the segment $s$ and $K_s$ is the constant of Proposition~\ref{prop:K}; here $a=\sum_s\sigma_s\ell_s$ is an integer.
\item[(ii)] If exactly one of the corners $0$ and $h$ is active, then $2a$ is odd.
\item[(iii)] If corners $0$ and $h$ are active and $a=0$, then $z_h^2$ tends to a negative real number.
\end{enumerate}
\end{theorem}
\begin{proof}
(ii) By \eqref{eq:aword}, $2\ell_r$ is odd exactly for the runs that contain one end of the chain and not the other.

For (i) and (iii) we collect the leading terms of the squares of the factors of $z_h=z_0\tau_1\cdots\tau_h$. A corner of a segment gives $\tau_i^2\approx(2\lambda_iE)^{2e_i}$. Call an \emph{end} of a segment its first or last corner, taken once for each side on which the next corner is a break; the segment has two ends unless it contains corner $0$ or corner $h$.
Let $\lambda$ be the value at an end and $\sigma$ the sign of the segment. We claim that the breaks, and $z_0$, contribute to $z_h^2$ exactly one factor
\begin{equation}\label{eq:endfactor}
 \pm\Bigl(\frac{2}{\lambda^2E}\Bigr)^{\sigma}
\end{equation}
for every end, up to factors that tend to $1$, with the following signs.
\begin{itemize}
\item A half break $i$ of type (H1) next to the end has $\tau_i^2\approx(4\mu_i^2E)^{-\sigma}=\bigl(-\frac12\lambda^2p^2E\bigr)^{-\sigma}$, $p=p(\lambda)$. Its other neighbor is a break with $\theta=0$, whose $\tau^2$ contains the factor $p^{2\sigma}$ by Lemma~\ref{lem:bounded}(b), or corner $0$, and then $z_0^2\to p^{2\sigma}$ by Lemma~\ref{lem:bounded}(c). The product is $-(2/(\lambda^2E))^{\sigma}$.
\item The half break $h$ of type (H2) has $\tau_h^2\approx(4\mu_h^2E)^{-\sigma}=-(2/(\lambda^2E))^{\sigma}$. If corner $0$ is a break and corner $1$ is active, then $t^2\approx4r^2E=\frac18\lambda_1^2E$ by Lemma~\ref{lem:breaks}(C) and $z_0^2\approx-(2t)^{-2\sigma}=-(2/(\lambda_1^2E))^{\sigma}$.
\item Two half breaks $k$, $k+1$ of type (H3), between ends with values $\lambda$, $\lambda'$ and signs $\sigma$, $\sigma'$: if $\kappa=-1$ then $\sigma'=-\sigma$ and $\tau_k\tau_{k+1}\approx(\mu_{k+1}/\mu_k)^{\sigma}=(-\lambda'/\lambda)^{\sigma}$; otherwise $\sigma'=\sigma$ and $\tau_k\tau_{k+1}\approx(4\mu_k\mu_{k+1}E)^{-\sigma}=(-\frac12\lambda\lambda'E)^{-\sigma}$, because $4\kappa U^2=-\frac12$. In both cases $\tau_k^2\tau_{k+1}^2$ is the product of the two factors \eqref{eq:endfactor} with the sign $+$.
\item An unlike break between ends with values $\lambda$, $\lambda'$ has $\tau_i^2\to(\lambda'/\lambda)^{2\sigma}$ by Lemma~\ref{lem:bounded}(a), again the product of the two factors with the sign $+$, since the two segments have opposite signs.
\end{itemize}
All other factors tend to $1$: by Lemma~\ref{lem:bounded}, $\tau_i^2$ for a break with $\theta_i=0$ is the product of the factors $p^{2\sigma}$ already used, and $z_0^2\to1$ if $\theta_0=-\frac12$. This proves the claim. The number of ends that are next to a half break of type (H1) or (H2), or to corner $0$ as a break, is even, because the total number of ends is even and the other ends come in pairs.

(i) Every segment has two ends, with values $\lambda_{i_1}$ and $\lambda_{i_L}$, and the number of signs $-$ in \eqref{eq:endfactor} is even. So
\[ z_h^2\approx\prod_s\Bigl(\frac{4}{\lambda_{i_1}^2\lambda_{i_L}^2E^2}\Bigr)^{\sigma_s}\prod_{i\in s}(2\lambda_iE)^{2e_i}=\prod_s\bigl(M_s\,E^{\ell_s}\bigr)^{2\sigma_s}, \]
since $e_i=\sigma_s$ at the $\sum_jk_j$ active corners of $s$ and $e_i=-\sigma_s$ at its $p-1$ like breaks. By Proposition~\ref{prop:K} this is \eqref{eq:zhcoef}. For the word without active corners all factors tend to $1$.

(iii) Now the segments of corner $0$ and of corner $h$ have one end each, or no end if they coincide, so the number of ends is even and the number of signs $-$ in \eqref{eq:endfactor} is even, by the remark above (there is no half break of type (H2) and corner $0$ is not a break). The corners of the segments contribute positive leading coefficients, except corner $0$: there $z_0\approx\ii\,(2t)^{e_0}$ with $t\approx-E$, so $z_0^2\approx-(2E)^{2e_0}$.
Hence $z_h^2\approx-C\,E^{2a}$ with $C>0$.
\end{proof}

\subsection{The lost chains}
Reflection sends $z_h$ to $-1/z_h$. So if $z_h^2\to1$ along a branch of $G$, then $z_h\to-1$ on exactly one of the two chains over it; we call such a branch of $G$, and this chain, \emph{lost}. Let $s_h$ be half the number of lost branches of $G$.

\begin{corollary}[Lost chains]\label{cor:lost}
A branch of $G$ that belongs to a word, with the sign pattern of Theorem~\ref{thm:runs}(iv), is lost if and only if either the word has no active corner, or corners $0$ and $h$ are breaks and
\begin{equation}\label{eq:lostrule}
 \sum_s\sigma_s\ell_s=0\qquad\text{and}\qquad\prod_sK_s^{\sigma_s}=1,
\end{equation}
the sum and the product being over the segments of the word, with $\ell_s$ and $K_s$ as in Proposition~\ref{prop:K}. On every lost chain $\kappa_b\ge\frac12$, unless $z_h$ is identically $-1$ on it. Consequently, if the critical points are finite in number, then
\begin{equation}\label{eq:Nbound}
 N_h\le D_h-s_h,
\end{equation}
with equality if $\kappa_b=\frac12$ on every lost chain and all critical points are nonsingular solutions. Conversely, if the critical points are finite in number, equality in \eqref{eq:Nbound} implies that $\kappa_b=\frac12$ on every lost chain.
\end{corollary}
\begin{proof}
The first statement is Theorem~\ref{thm:limits}: in case (i) the limit of $z_h^2$ is $1$ exactly under \eqref{eq:lostrule}, in case (ii) $a\ne0$, and in case (iii) the limit is not $1$.
Along a chain over a branch of $G$ all coordinates are meromorphic functions of $s=E^{-1/2}$ near $s=0$: this holds for the point of $G$ by Theorem~\ref{thm:runs}(ii), the leading term of $g_1$ is a constant times $E^2$, $E$, or $1$ by the proof of Theorem~\ref{thm:runs}(iii), so that $\gamma_1=\pm\sqrt{g_1}$ is meromorphic in $s$, and the chain is a rational function of the point of $G$ and of $\gamma_1$: $y_0=\beta_0/(2t)$, $\sigma_0=S'_0/\gamma_1$, $\gamma_{i+1}=\Gamma_i/\gamma_i$, and $\sigma_i=S_i/\gamma_i$ by Lemma~\ref{lem:lift}, where $t$ and the $\gamma_i$ do not vanish by Theorem~\ref{thm:runs}(iii).
So $z_h+1$, if it is not identically zero on a lost chain, vanishes at $s=0$ to an integer order $k\ge1$, and $\kappa_b=\frac12k$.
If the critical points are finite in number, $z_h$ is identically $-1$ on no component of $W$; then $W'=W$ in \eqref{eq:Nsum}, the $2s_h$ lost chains give $\varkappa_h\ge s_h$, and \eqref{eq:NleD} gives \eqref{eq:Nbound}.
If $\kappa_b=\frac12$ on every lost chain then $\varkappa_h=s_h$, and if the critical points are nonsingular solutions then $N_h=D_h-\varkappa_h$, as noted after \eqref{eq:NleD}. Conversely, equality in \eqref{eq:Nbound} forces $\varkappa_h=s_h$.
\end{proof}
The number $2s_h$ of lost branches is computed from \eqref{eq:lostrule} and Theorem~\ref{thm:runs}: every word contributes its weight, divided equally among its sign patterns up to a change of all signs, for each of these patterns that satisfies the two conditions. This gives
\[ s_h=2,\ 4,\ 8,\ 18,\ 44,\ 114,\ 300,\ 790,\ 2064,\ 5370,\ 13964\qquad(h=1,\dots,11), \]
and $s_h=36480$, $96024$, $254840$, $681028$, $1829374$, $4931624$, $13329304$ for $h=12,\dots,18$.
For $h\le12$ the hypothesis of finiteness is satisfied (Proposition~\ref{prop:finite}), and for $h\le10$ the bound \eqref{eq:Nbound} is an equality (Section~\ref{sec:numerics}).

The simplest lost chains are out-and-back excursions, in which a segment is followed by a segment of the same pattern and the opposite sign. More generally \eqref{eq:lostrule} holds whenever the segments of the two signs have the same patterns up to reversal.
It also holds in other cases, because the constants $K$ satisfy multiplicative relations: $K(1,1,1,1)=9=K(1)^2$, $K(1,1,2)=12=K(1)\,K(2)$, and $K(2,2)=12=K(1)\,K(3)$ are the first, and they produce lost chains from $h=12$ on.
On the other hand $K(1,1,2)\ne K(1,2,1)$: the constant of a segment is not determined by the multiset of its run lengths.

The rate has a geometric meaning. Let $X=P_h+Q_h$, twice the abscissa of the vertex $v_h$; the polygon problem requires $X=1$ together with $z_h=-1$.
\begin{proposition}\label{prop:rate}
On a lost chain on which $z_h$ is not identically $-1$, $X$ has a finite limit, and $\kappa_b=\frac12$ if and only if this limit is not $1$.
\end{proposition}
\begin{proof}
Let $Y=P_h-Q_h$ and $z_h=-1+\delta$, so that $\delta\to0$ is meromorphic in $s$, hence $\delta=O(s)$. The last chain equation, $\beta_h=P_hw_h+Q_hz_h=-1$, reads $\frac12X(z_h+w_h)-\frac12Y(z_h-w_h)=-1$, where $z_h+w_h=-2+O(\delta^2)$ and $z_h-w_h=2\delta+O(\delta^2)$. So
\[ X\,(1+O(\delta^2))=1-Y\delta\,(1+O(\delta)). \]
Moreover $X^2-Y^2=4P_hQ_h=4\rho_h=2E+O(E^{1/2})$, because corner $h$ is a break. If $X$ were unbounded, then $Y\delta$ would be unbounded, so $|Y|\ge C|E|^{1/2}$; but $X\approx-Y\delta$ and $\delta=O(E^{-1/2})$ give $X^2=O(Y^2/E)$, hence $Y^2\approx-2E$ and $X=O(1)$, a contradiction.
So $X$ is bounded, $Y^2\approx-2E$, and $X\to1-\lim Y\delta$, where $\lim Y\delta\ne0$ exactly when $\delta$ vanishes to the first order in $s$.
\end{proof}

\subsection{The second term of \texorpdfstring{$z_h^2$}{z\_h\textasciicircum2}}\label{sec:second}
The rate on a lost chain is $\frac12$ unless the coefficient of $s=E^{-1/2}$ in the expansion of $z_h^2$ vanishes. We compute this coefficient on every branch whose first and last corners are breaks.
It is a sum of explicit contributions of the sets of consecutive breaks, and it does vanish on some lost chains, the first of which occur at $h=13$.

The computation rests on the ratios of the two coordinates of the vertices. Recall that $\gamma_{k+1}=P_kw_k-Q_kz_k$ for $0\le k\le h$, and that $\beta_0=P_0w_0+Q_0z_0$. For a corner $k$ with $\rho_k\ne0$ put
\[ \Lambda_k=-\frac{P_k}{Q_k}. \]
\begin{lemma}\label{lem:ratio}
For arbitrary $y_0\ne0$ and nonzero $z_k$ with $w_k=1/z_k$ we have $\Lambda_0=1$, and for every corner $k$ with $\rho_k\ne0$
\begin{equation}\label{eq:Lambda}
 \Lambda_k=-z_{k-1}^2\,\frac{\alpha_k+\gamma_k}{\alpha_k-\gamma_k}\quad(k\ge1),\qquad \Lambda_k=-z_k^2\,\frac{\beta_k+\gamma_{k+1}}{\beta_k-\gamma_{k+1}}\quad(k\ge0).
\end{equation}
Consequently, whenever the vertices involved have $\rho\ne0$,
\begin{align}
 \frac{\Lambda_{k+1}}{\Lambda_k}&=\Bigl(1+\frac2{\beta_k+\gamma_{k+1}}\Bigr)\Bigl(1+\frac2{\beta_k-\gamma_{k+1}}\Bigr)^{-1} &&(0\le k<h), \label{eq:Lstep}\\
 \frac{\Lambda_{i'}}{\Lambda_i}&=\bigl(\tau_{i+1}\cdots\tau_{i'-1}\bigr)^2\;\frac{\alpha_{i'}+\gamma_{i'}}{\alpha_{i'}-\gamma_{i'}}\cdot\frac{\beta_i-\gamma_{i+1}}{\beta_i+\gamma_{i+1}} &&(0\le i<i'\le h), \label{eq:Ljump}
\end{align}
and on a chain with $\rho_h\ne0$, $z_h^2=\Lambda_h\,(\gamma_{h+1}+1)/(\gamma_{h+1}-1)$.
\end{lemma}
\begin{proof}
$P_0=\ii y_0=-Q_0$. By the definitions, $\alpha_k\pm\gamma_k$ are $2P_kw_{k-1}$ and $2Q_kz_{k-1}$, and $\beta_k\pm\gamma_{k+1}$ are $2P_kw_k$ and $2Q_kz_k$; the quotients give \eqref{eq:Lambda}. Then \eqref{eq:Lstep} is $P_{k+1}/P_k=1+z_k/P_k$ divided by $Q_{k+1}/Q_k=1+w_k/Q_k$, and \eqref{eq:Ljump} is the first formula of \eqref{eq:Lambda} at $i'$ divided by the second at $i$, with $z_{i'-1}=z_i\,\tau_{i+1}\cdots\tau_{i'-1}$. The last statement is the second formula at $k=h$, where $\beta_h=-1$.
\end{proof}

Fix a branch of $G$ that belongs to a word whose corners $0$ and $h$ are breaks, and write, in this subsection, $c_0=E-2\rho_0=-t$ (in place of the convention $c_0=t$ used for Lemma~\ref{lem:lift}), so that $\rho_i=\frac12(E-c_i)$, $\alpha_{i+1}=\frac12(c_i-c_{i+1})+1$, and $\beta_i=\frac12(c_i-c_{i+1})-1$ also for $i=0$. For a break $i$ let $\mu_i$ be the coefficient of $E^{1/2}$ in $c_i$.
Thus $\mu_i$ is the unknown of Lemma~\ref{lem:breaks} if $i$ is a half break, $\mu_i=0$ if $\theta_i=0$, and for corner $0$: $\mu_0=-2r=\pm\lambda_1/\sqrt8$ if corner $1$ is active, and $\mu_0=0$ otherwise (this replaces the convention $\mu_0=0$ of Section~\ref{sec:branches}).
A \emph{gap} is a maximal set of consecutive corners that do not belong to segments; its corners are breaks other than like breaks, and we call them the consecutive breaks of the gap. A segment lies between two breaks, the last break $i$ of one gap and the first break $i'$ of the next.

\begin{lemma}[First-order terms on a segment]\label{lem:first}
On a branch whose corners $0$ and $h$ are breaks, let $f,\dots,l$ be the corners of a segment, $i=f-1$ and $i'=l+1$, and write $c_k=(\lambda_k+\lambda_k's+O(s^2))\,E$ for $f\le k\le l$. Then
\begin{equation}\label{eq:first}
 \sum_{k=f}^{l}\pm\frac{\lambda_k'}{\lambda_k}-\frac{\lambda_f'}{\lambda_f}-\frac{\lambda_l'}{\lambda_l}=\Bigl(1-\frac1{\lambda_f}\Bigr)\mu_i+\Bigl(1-\frac1{\lambda_l}\Bigr)\mu_{i'},
\end{equation}
with the sign $+$ at the active corners and $-$ at the like breaks.
\end{lemma}
\begin{proof}
Put $\tilde\lambda_k=c_k/E$ for $i\le k\le i'$, so that $\tilde\lambda_k=\lambda_k+\lambda_k's+O(s^2)$, with $\lambda_i=\lambda_{i'}=0$, $\lambda_i'=\mu_i$, and $\lambda'_{i'}=\mu_{i'}$. For a corner $k$ of the segment the part of degree $3$ of $F_k$ is, by \eqref{eq:tops},
$T_k=\frac12E^3\,\tilde\lambda_k\,f_k(\tilde\lambda_{k-1},\tilde\lambda_k,\tilde\lambda_{k+1})$ with $f_k$ as in \eqref{eq:bvp}, and $F_k-T_k=O(E^2)$. Since $F_k=0$ and $\lambda_k\ne0$, the numbers $\tilde\lambda_k$ satisfy $f_k=O(s^2)$: the $\lambda_k'$ solve the linearization of the equations $f_k=0$ at the solution of Lemma~\ref{lem:seg}.
At a flat corner $\lambda_k'=0$, by Lemma~\ref{lem:flat}. So on a piece with ends $s<e$ the $\lambda'_k$ solve a linear system with the matrix $M_P$ of the proof of Lemma~\ref{lem:seg}, which is nonsingular, and with the boundary values $\lambda'_s,\lambda'_e$, each of which is $0$ at a flat end and $\mu_i$ or $\mu_{i'}$ at a break.
In particular nothing changes to the first order on a piece between two flat corners, and it remains to consider a piece with $s=i$ (the case $e=i'$ is symmetric, because $f_k$ is symmetric under reversal of the order of the corners).

For numbers $r_1,r_2$ with $D=r_1-r_2-1\ne0$ let
\[ \Lambda^+(m)=-\frac{(m-r_1)(m-r_2)}{D},\qquad \Lambda^-(m)=\frac{(m-r_1+1)(m-r_2-1)}{D}. \]
Then $\Lambda^++\Lambda^-=1$, and $q=\Lambda^+-\Lambda^-=Am^2+Bm+C$ with $A=-2/D$, $B=2(r_1+r_2)/D$, and $C+1=-2r_1r_2/D$ satisfies $B^2-4A(C+1)=4(D+1)^2/D^2=(A-2)^2$, that is, $B^2=4AC+A^2+4$, the hypothesis of Lemma~\ref{lem:quad}.
So the values $\Lambda^+(m)$ at the odd $m$ and $\Lambda^-(m)$ at the even $m$, placed at the corners $s+m$, satisfy $f_k=0$. For $r_1=j+1$, $r_2=-1$ these are the values \eqref{eq:piece} of a piece that begins at a break, with $j=e-s$.
Let $r_1=j+1-\epsilon_1$ and $r_2=-1+\epsilon_2$. The value at $m=0$ is $\Lambda^-(0)=(j-\epsilon_1)\epsilon_2/D$; the value at $m=j$ is $\Lambda^-(j)=\epsilon_1(j-\epsilon_2)/D$ if $j$ is even, when $e$ is a break, and $\Lambda^+(j)=(1-\epsilon_1)(j+1-\epsilon_2)/D$ if $j$ is odd, when $e$ is flat; and $D=j+1-\epsilon_1-\epsilon_2$.
Hence, to the first order, the boundary values $\lambda'_s=\mu_i$ and $\lambda'_e$ are obtained for
\[ \epsilon_2=\frac{j+1}{j}\,\mu_i\,E^{-1/2},\qquad \epsilon_1=\frac{j+1}{j}\,\mu_{i'}\,E^{-1/2}\ \ (e=i'),\qquad \epsilon_1=0\ \ (e\text{ flat}), \]
and by uniqueness the $\lambda_k'$ are the derivatives of this family with respect to $E^{-1/2}$.
The products telescope: $\Lambda^+(m)/(-\Lambda^-(m+1))=(m-r_1)/(m+2-r_1)$ and $\Lambda^+(m)/(-\Lambda^-(m-1))=(m-r_2)/(m-2-r_2)$. Let $\Pi$ be the product of the values at the active corners of the piece divided by the absolute values at its like breaks.

If $e=i'$, the segment is this piece, with $f=s+1$, $l=e-1$, and $j$ even, and the two ways of pairing each like break with a neighboring active corner give $\Pi/\Lambda^+(j-1)=(j-\epsilon_1)/(2-\epsilon_1)$ and $\Pi/\Lambda^+(1)=(j-\epsilon_2)/(2-\epsilon_2)$; with $\Lambda^+(1)=(j-\epsilon_1)(2-\epsilon_2)/D$,
\[ \frac{\Pi}{\Lambda^+(1)\,\Lambda^+(j-1)}=\frac{j+1-\epsilon_1-\epsilon_2}{(2-\epsilon_1)(2-\epsilon_2)}=\frac{j+1}4\Bigl(1+\frac{j-1}{2(j+1)}(\epsilon_1+\epsilon_2)+\dots\Bigr). \]
The coefficient of $E^{-1/2}$ in the logarithm is $\frac{j-1}{2j}(\mu_i+\mu_{i'})$, and $\frac{j-1}{2j}=1-\frac1\lambda$ for the value $\lambda=\frac{2j}{j+1}$ at both ends: this is \eqref{eq:first}.

If $e$ is flat, $j$ is odd, the piece has as many like breaks as active corners, and $\Pi=(1-r_1)/(j-r_1)=j$ does not depend on $\epsilon_2$, while $\Lambda^+(1)=j\,(2-\epsilon_2)/(j+1-\epsilon_2)$. So this end of the segment contributes $-\lambda'_f/\lambda_f=\frac{j-1}{2j}\,\mu_i=(1-\frac1{\lambda_f})\mu_i$ to the left-hand side of \eqref{eq:first}, and the corners of the piece contribute nothing else.
Finally, if the corner $f$ is flat, then $\lambda_f=1$ and $\lambda'_f=0$. Adding the contributions of the two ends gives \eqref{eq:first}.
\end{proof}

\begin{theorem}\label{thm:second}
Consider a chain over a branch of $G$ that belongs to a word whose corners $0$ and $h$ are breaks, with its sign pattern. For every $j<h$ such that $j$ and $j+1$ are breaks, and for $j=h$,
\[ \gamma_{j+1}=\eta_j\,E^{1/2}+O(1),\qquad \eta_j^2=\tfrac14(\mu_j-\mu_{j+1})^2-2\quad(j<h),\qquad\eta_h^2=-2, \]
and
\begin{equation}\label{eq:second}
\begin{aligned}
 z_h^2&=\prod_s\bigl(K_s\,(2E)^{\ell_s}\bigr)^{2\sigma_s}\cdot\bigl(1-\ii\sqrt2\;\Omega\,E^{-1/2}+O(E^{-1})\bigr),\\
 \Omega&=\frac{\ii}{\sqrt2}\Bigl(\sum_s\sigma_s\bigl(\mu_{i_s}+\mu_{i_s'}\bigr)-2\sum_{j}\eta_j-\eta_h\Bigr),
\end{aligned}
\end{equation}
where the products and the first sum are over the segments $s$, which lie between the breaks $i_s$ and $i'_s$, and the second sum is over the $j<h$ such that $j$ and $j+1$ are breaks.
\end{theorem}
\begin{proof}
All the quantities are meromorphic in $s$ (proof of Corollary~\ref{cor:lost}). For $j<h$ we have $\gamma_{j+1}^2=\alpha_{j+1}^2-4\rho_{j+1}$ with $\alpha_{j+1}=\frac12(\mu_j-\mu_{j+1})E^{1/2}+O(1)$ and $4\rho_{j+1}=2E+O(E^{1/2})$, and $\gamma_{h+1}^2=\beta_h^2-4\rho_h=1-4\rho_h$; this gives the $\eta_j$.
The $\mu_i$ that occur here are purely imaginary or zero ($\mu_0=0$ when corner $1$ is a break), so $\eta_j\ne0$.

Since $\Lambda_0=1$, the ratio $\Lambda_h$ is the product of the quotients $\Lambda_{j+1}/\Lambda_j$ over the pairs of consecutive breaks and of the quotients $\Lambda_{i'_s}/\Lambda_{i_s}$ over the segments; at a break $\rho\approx\frac12E\ne0$.

\emph{Two consecutive breaks $j$, $j+1$.} Here $\beta_j$ and $\gamma_{j+1}$ are $O(E^{1/2})$ and $(\beta_j+\gamma_{j+1})(\beta_j-\gamma_{j+1})=4\rho_j\approx2E$, so both factors are of exact order $E^{1/2}$, and \eqref{eq:Lstep} gives
\[ \log\frac{\Lambda_{j+1}}{\Lambda_j}=\frac{2}{\beta_j+\gamma_{j+1}}-\frac2{\beta_j-\gamma_{j+1}}+O(s^2)=-\frac{\gamma_{j+1}}{\rho_j}+O(s^2)=-2\eta_j\,s+O(s^2). \]
In the same way $z_h^2/\Lambda_h=1+2/(\gamma_{h+1}-1)=1-\eta_hs+O(s^2)$, because $2/\eta_h=-\eta_h$.

\emph{A segment}, with corners $f,\dots,l$ between the breaks $i$ and $i'$ and with the sign $\sigma$. Its first and last corners are active, so $\sigma_f/c_f\to\sigma$ and $\sigma_l/c_l\to\sigma$. By Lemma~\ref{lem:lift}, $\gamma_{i+1}=S_f/\sigma_f$ with $S_f=\alpha_fc_f-\beta_f$, where $\alpha_f=\beta_i+2\approx-\frac12\lambda_fE$ and $\beta_f=O(E)$; hence $\gamma_{i+1}/\beta_i\to\sigma$.
Likewise $\gamma_{i'}=S'_l/\sigma_l$ with $S'_l=\alpha_l-\beta_lc_l$, where $\beta_l=\alpha_{i'}-2\approx\frac12\lambda_lE$ and $\alpha_l=O(E)$; hence $\gamma_{i'}/\alpha_{i'}\to-\sigma$. Since $\gamma_{i+1}^2=\beta_i^2-4\rho_i$ and $\gamma_{i'}^2=\alpha_{i'}^2-4\rho_{i'}$,
\[ \frac{\beta_i-\gamma_{i+1}}{\beta_i+\gamma_{i+1}}=\Bigl(\frac{\rho_i}{\beta_i^2}\Bigr)^{\sigma}\bigl(1+O(s^2)\bigr),\qquad \frac{\alpha_{i'}+\gamma_{i'}}{\alpha_{i'}-\gamma_{i'}}=\Bigl(\frac{\rho_{i'}}{\alpha_{i'}^2}\Bigr)^{\sigma}\bigl(1+O(s^2)\bigr), \]
and $\tau_k=(2c_k)^{\pm\sigma}(1+O(s^4))$ on the segment, with $+$ at the active corners and $-$ at the like breaks. So \eqref{eq:Ljump} gives
\[ \frac{\Lambda_{i'}}{\Lambda_i}=\Bigl(\frac{\rho_i\,\rho_{i'}}{\alpha_{i'}^2\,\beta_i^2}\prod_{k=f}^l(2c_k)^{\pm2}\Bigr)^{\sigma}\bigl(1+O(s^2)\bigr). \]
Now $\rho_i=\frac12E\,(1-\mu_is+O(s^2))$, $\beta_i=-\frac12c_f\,(1-\frac{\mu_i}{\lambda_f}s+O(s^2))$, and similarly $\rho_{i'}=\frac12E\,(1-\mu_{i'}s+O(s^2))$, $\alpha_{i'}=\frac12c_l\,(1-\frac{\mu_{i'}}{\lambda_l}s+O(s^2))$. So the bracket is
\[ \Bigl(\frac{2}{c_fc_l}\prod_k(2c_k)^{\pm1}\Bigr)^2E^2\,\Bigl(1+\Bigl(\frac2{\lambda_f}-1\Bigr)\mu_is+\Bigl(\frac2{\lambda_l}-1\Bigr)\mu_{i'}s+O(s^2)\Bigr), \]
and by Lemma~\ref{lem:first} and Proposition~\ref{prop:K} the first factor is $(M\,E^{\ell-1})^2\bigl(1+2(1-\frac1{\lambda_f})\mu_is+2(1-\frac1{\lambda_l})\mu_{i'}s+O(s^2)\bigr)$ with $M=2^\ell K$. The terms with $1/\lambda$ cancel, and
\[ \frac{\Lambda_{i'}}{\Lambda_i}=\bigl(K\,(2E)^{\ell}\bigr)^{2\sigma}\,\bigl(1+\sigma\,(\mu_i+\mu_{i'})\,s+O(s^2)\bigr). \]
Multiplying all the factors gives \eqref{eq:second}.
\end{proof}
The leading term of \eqref{eq:second} is that of Theorem~\ref{thm:limits}(i), obtained here in another way. Each set of consecutive breaks contributes to $\Omega$ the terms of its steps and of the ends of the segments next to it, and these contributions can be evaluated. Recall $p(\lambda)=2/\sqrt{4-\lambda}$.

\begin{proposition}\label{prop:gaps}
In \eqref{eq:second}, $\Omega$ is the sum of the following terms, in which $\lambda$ is the value at the end of a segment, $\sigma$ the sign of that segment, and $\varsigma=\pm1$.
\begin{enumerate}
\item[(a)] If corner $1$ is active: $\frac{\ii}{\sqrt2}\sigma\mu_0=\pm\frac14\ii\,\lambda_1$.
\item[(b)] For a half break $i$ of type {\rm(H1)}, $\mu_i=\varsigma\,\ii\lambda p/\sqrt8$, together with the step between $i$ and its neighbor with $\theta=0$ (or corner $0$): $\sigma\varsigma\sqrt{4-\lambda}$.
\item[(c)] For a step between two breaks with $\theta=0$, or between corner $0$ and such a break: $\pm2$.
\item[(d)] For two half breaks $i,i+1$ of type {\rm(H3)} between ends with the values $\lambda,\lambda'$ and the signs $\sigma,\sigma'$, with $\mu_i=\varsigma\,\ii\lambda|U|$: $\sigma\varsigma\sqrt{4-\lambda-\lambda'}$ if $\sigma'=-\sigma$, and $\frac12\sigma\varsigma\sqrt{(4-\lambda)(4-\lambda')}$ if $\sigma'=\sigma$.
\item[(e)] For the end of the chain: $\sigma\varsigma\,(1-\frac14\lambda)$ if $h$ is a half break, $\mu_h=\varsigma\,\ii\lambda/\sqrt8$; otherwise, $\pm1$, and this sign is $\sigma\varsigma$ times the sign of $m_h$ if $h-1$ is a half break as in {\rm(b)}.
\end{enumerate}
An unlike break contributes nothing. For a given sign pattern, the solutions of Lemma~\ref{lem:breaks} on a set of consecutive breaks correspond bijectively to the choices of the signs of its terms; in the set that contains corner $0$, if corner $1$ is a break, each choice occurs for the two values of $r$. (If corner $1$ is active this set is $\{0\}$ and the sign of its term (a) is determined by that of $r$.)
\end{proposition}
\begin{proof}
(a) is the term of $\mu_0$ in \eqref{eq:second}, with $r=\pm\lambda_1/\sqrt{32}$. An unlike break $i$ has $\mu_i=0$ and no step. For the steps next to a half break $i$ we use Lemma~\ref{lem:lift} and \eqref{eq:orders}; recall that $\sigma_i/c_i\to-\sigma$.
If the segment is before $i$ and $i+1$ is a break, $\gamma_{i+1}=S'_i/\sigma_i$ with $S'_i=\alpha_i-\beta_ic_i=\frac12\bigl(\lambda-\mu_i(\mu_i-\mu_{i+1})\bigr)E+O(E^{1/2})$; if the segment is after $i$ and $i-1$ is a break, $\gamma_i=S_i/\sigma_i$ with $S_i=\alpha_ic_i-\beta_i=\frac12\bigl(\lambda-\mu_i(\mu_i-\mu_{i-1})\bigr)E+O(E^{1/2})$. So in both cases the step between $i$ and the neighboring break $i^*$ has
\begin{equation}\label{eq:etastep}
 \eta=-\sigma\,\frac{\lambda-\mu_i(\mu_i-\mu_{i^*})}{2\mu_i}.
\end{equation}
(b) Here $\mu_{i^*}=0$ and $\mu_i^2=-\frac18\lambda^2p^2$, so $\lambda-\mu_i^2=\frac12\lambda(p^2+1)$ because $\lambda p^2=4(p^2-1)$, and $\eta=\sigma\varsigma\,\ii\,(p+p^{-1})/\sqrt2$. The step contributes $-\ii\sqrt2\,\eta=\sigma\varsigma(p+p^{-1})$ and the end of the segment $\frac{\ii}{\sqrt2}\sigma\mu_i=-\frac14\sigma\varsigma\lambda p=-\sigma\varsigma(p-p^{-1})$; the sum is $2\sigma\varsigma/p$.

(c) $\eta^2=-2$.

(d) Let $(\mu_i,\mu_{i+1})=(\lambda U,\lambda'\kappa U)$ with $U=\varsigma\,\ii|U|$, as in Lemma~\ref{lem:breaks}; by the proof of Theorem~\ref{thm:runs}(iv), $\kappa=-1$ exactly when $\sigma'=-\sigma$. By \eqref{eq:etastep}, $\eta=-\sigma\bigl(1-(\lambda-\lambda'\kappa)U^2\bigr)/(2U)$, and the two ends contribute $\frac{\ii}{\sqrt2}\sigma(\lambda\pm\lambda'\kappa)U$, with $+$ if $\sigma'=\sigma$. For $\kappa=-1$, with $\Delta=4-\lambda-\lambda'$ and $U^2=-1/(2\Delta)$, this gives
\[ -\ii\sqrt2\,\eta=\sigma\varsigma\,\frac{8-\lambda-\lambda'}{2\sqrt\Delta},\qquad \frac{\ii}{\sqrt2}\,\sigma(\lambda+\lambda')U=-\sigma\varsigma\,\frac{\lambda+\lambda'}{2\sqrt\Delta}, \]
with the sum $\sigma\varsigma\sqrt\Delta$. For $\kappa=\frac{4-\lambda}{4-\lambda'}$ and $U^2=-\frac{4-\lambda'}{8(4-\lambda)}$, with $R=\sqrt{(4-\lambda)(4-\lambda')}$,
\[ -\ii\sqrt2\,\eta=\sigma\varsigma\,\frac{8-\lambda-\lambda'}{R},\qquad \frac{\ii}{\sqrt2}\,\sigma(\lambda+\lambda'\kappa)U=-\sigma\varsigma\,\frac{2\lambda+2\lambda'-\lambda\lambda'}{2R}, \]
with the sum $\sigma\varsigma\,(4-\lambda)(4-\lambda')/(2R)$.

(e) $\gamma_{h+1}=S'_h/\sigma_h$ with $S'_h=\alpha_h+c_h$. If $h$ is a half break, $S'_h\approx\frac12\lambda E$ and $\eta_h=-\sigma\lambda/(2\mu_h)=\sigma\varsigma\,\ii\sqrt2$, so that $-\frac{\ii}{\sqrt2}\eta_h=\sigma\varsigma$, and the end of the segment contributes $\frac{\ii}{\sqrt2}\sigma\mu_h=-\frac14\sigma\varsigma\lambda$.
Otherwise $\eta_h^2=-2$ gives $\pm1$. If $h-1$ is a half break as in (b), then $S'_h\approx\frac12\mu_{h-1}E^{1/2}$, and $\sigma_h\to\sigma\frac{p^2-1}{p^2+1}m_h$ by \eqref{eq:sigmab}, where $m_h=\pm\frac12(p+p^{-1})$ and $\mu_{h-1}=\varsigma\,\ii\sqrt2\,(p^2-1)/p$; so $-\frac{\ii}{\sqrt2}\eta_h=\sigma\varsigma\,(p+p^{-1})/(2m_h)$.

\emph{The signs.} In (b), (d), and in the first case of (e) the sign is that of the root $\mu_i$. For a break $j$ with $\theta_j=0$ we have $\gamma_{j+1}=\gamma_jc_j-\alpha_j\sigma_j$ (proof of Lemma~\ref{lem:lift}).
If $j-1$ is a break with $\theta=0$, or corner $0$, then $\alpha_j$ and $\sigma_j$ are bounded, so $\eta_j=m_j\eta_{j-1}$: the sign of the term of the step after $j$ is that of the step before $j$ times the sign of $m_j$, also when the step after $j$ is the one of (b) or the last term of (e).
If $j-1$ is a half break as in (b), then $\alpha_j\approx\frac12\mu_{j-1}E^{1/2}$ and \eqref{eq:sigmab} give, by the computation in (e), $-\ii\sqrt2\,\eta_j=2\sigma\varsigma\,(p+p^{-1})/(2m_j)$, again a term $\pm2$ whose sign changes with the root $m_j$.
So in a set of $n$ consecutive breaks after the last segment the $n$ signs are those of $\mu$ and of the $n-1$ roots $m_j$; before the first segment, the $n-1$ signs are those of $\mu$ and of $m_1,\dots,m_{n-2}$, for either value of $r$; and between two segments with given signs there are $2^{n-1}$ solutions (for $n=3$ see Lemma~\ref{lem:bounded}) and $n-1$ terms, whose signs are those of the two roots $\mu$ and of all but the last of the roots $m_j$; the last root is determined by the others, since changing the sign of one $m_l$ changes the sign of $\Gamma_l$ in the relation used in the proof of Theorem~\ref{thm:runs}(iv). For the word without active corners, which has no segment, it suffices that every term is $\pm2$ or $\pm1$.
\end{proof}

\begin{corollary}[The rate of the lost chains]\label{cor:rate}
On a lost chain on which $z_h$ is not identically $-1$, $1-\lim X=\pm\Omega$; so $\kappa_b=\frac12$ if and only if $\Omega\ne0$.
\begin{enumerate}
\item[(i)] If corner $1$ is active, then $\operatorname{Im}\Omega=\pm\frac14\lambda_1\ne0$.
\item[(ii)] If the word has no active corner, then $\Omega$ is an odd integer.
\item[(iii)] If corners $0$ and $1$ are breaks, then $\Omega$ is real: it is a sum, with signs, of one term $\sqrt{4-\lambda}$ for every half break of type {\rm(H1)}, the terms {\rm(d)} of the pairs of type {\rm(H3)}, a term $2$ for every step between breaks with $\theta=0$, and either $1-\frac14\lambda$ or $1$ for the end of the chain.
\end{enumerate}
For $h\le12$, $\Omega\ne0$ and $\kappa_b=\frac12$ on every lost chain. For $h=13$, $\Omega=0$ on exactly $8$ of the $192048$ lost branches of $G$.
\end{corollary}
\begin{proof}
With $z_h=-1+\delta$, \eqref{eq:second} gives $\delta=\frac{\ii}{\sqrt2}\Omega\,s+O(s^2)$ on a lost chain, and in the proof of Proposition~\ref{prop:rate}, $Y=-\gamma_{h+1}(1+O(\delta))$ with $\gamma_{h+1}\approx\eta_hE^{1/2}$ and $\eta_h=\pm\ii\sqrt2$; so $1-\lim X=\lim Y\delta=\pm\Omega$.
(i)--(iii) By Proposition~\ref{prop:gaps} all terms are real except (a), which occurs exactly when corner $1$ is active. In (ii) there are $h$ terms $\pm2$ and one term $\pm1$.

For $h\le12$ it remains to consider the lost branches of (iii). The values $\lambda$ at the ends of the segments are determined by the word (Lemma~\ref{lem:seg}), so the terms are determined by the word and its sign pattern, and an enumeration in exact arithmetic shows that for no word and sign pattern satisfying \eqref{eq:lostrule} with $h\le12$ does a choice of the signs of the terms give the sum $0$ (Section~\ref{sec:numerics}).
For $h=13$ there is exactly one such word and sign pattern: corners $0,1$ are breaks, corners $2,\dots,5$ form a segment with runs of lengths $(2,1)$ and the sign $+$, corners $6,7$ are breaks, corners $8,\dots,11$ form a segment with runs of lengths $(1,2)$ and the sign $-$, and corners $12,13$ are breaks.
Both segments have $\ell=1$ and $K=8$, the values at their ends are $1,\frac32$ and $\frac32,1$, and by Proposition~\ref{prop:gaps}
\[ \Omega=\varsigma_1\sqrt3+\varsigma_6-\varsigma_{12}\sqrt3-\varsigma_{12}\,\varepsilon, \]
where $\varsigma_1,\varsigma_6,\varsigma_{12}$ are the signs of the roots $\mu_1,\mu_6,\mu_{12}$ and $\varepsilon$ that of $m_{13}$. This vanishes for $\varsigma_1=\varsigma_{12}$ and $\varsigma_6=\varsigma_{12}\varepsilon$, which with the two values of $r$ gives $8$ of the $32$ branches of this word and sign pattern.
\end{proof}
The values of $1-\lim X$ for small $h$ illustrate the corollary: $\pm\frac23\pm\frac13\ii$ on the lost chains of $h=4$ that have active corners (corners $1$ and $3$, separated by an unlike break; here $\lambda=\frac43$), and $\pm(\sqrt{8/3}\pm1)\pm\frac13\ii$, $\pm(\frac{2}{\sqrt3}\pm\frac23)\pm\frac13\ii$, and $\pm(\sqrt{8/3}\pm\frac23)$ on those of the three such words of $h=5$.

\subsection{The area along the chains, and the exceptional branches}\label{sec:area}

The third term of $z_h^2$ is determined by the first two. The reason is that the area, continued along the chains, has minus the energy as its derivative with respect to the direction of the last side; this is what one expects if the chains are regarded as the critical configurations of the area for a prescribed direction of that side.
For two points $a,b$ of the plane let $a\times b=a_xb_y-a_yb_x$, and for a chain put $v_{h+1}=v_h+u_h$ and $p=v_0+(0,1)$, and
\begin{equation}\label{eq:B}
 B=\sum_{i=0}^{h-1}v_i\times v_{i+2}+p\times v_1.
\end{equation}
In the coordinates of \eqref{eq:zw}, $v_i\times v_j=\frac1{2\ii}(Q_iP_j-P_iQ_j)$ with $P_{h+1}=P_h+z_h$, $Q_{h+1}=Q_h+w_h$, and $p\times v_1=-\frac12(y_0+1)(z_0+w_0)$; so $B$ is a polynomial on $W$. At a real critical point $B$ is the signed area $\mathcal A$ of Section~\ref{sec:morse}: the terms $v_i\times v_{i+2}$ and $v_{2h-1-i}\times v_{2h+1-i}$ of $\mathcal A$ are equal by the mirror symmetry, and so are $v_{2h}\times p$ and $p\times v_1$.

\begin{lemma}[First variation]\label{lem:area}
On $W$,
\[ dB=\ii\,E\,\frac{dz_h}{z_h}, \]
that is, $dB=-E\,d\theta_h$ if $z_h=e^{\ii\theta_h}$.
\end{lemma}
\begin{proof}
We use the notation of Sections~\ref{sec:energy} and~\ref{sec:morse}: $u_j=(\cos\theta_j,\sin\theta_j)$ for $0\le j\le h$, $J$ is the rotation by a quarter turn, $a\times b=Ja\cdot b$, and $S_j=v_{j-1}+v_j+v_{j+1}+v_{j+2}$ with $v_{-1}$ replaced by $p$ for $j=0$. With $d\theta_j=-\ii\,dz_j/z_j$ and the scalar product extended bilinearly, each step below is an identity of polynomial $1$-forms in $y_0,z_k,w_k$ modulo the equations of $W$ and their differentials; so the resulting identity holds on the Zariski tangent spaces of $W$ and along every analytic arc in $W$.
Let the chain depend on a parameter, and denote derivatives by a dot. Then $\dot v_k=\dot v_0+\sum_{j<k}\dot\theta_jJu_j$ for $k\le h+1$, $\dot p=\dot v_0=(0,\dot y_0)$, and
\[ \dot B=\sum_{k=0}^{h+1}g_k\cdot\dot v_k,\qquad g_k=J(v_{k-2}-v_{k+2}), \]
where in $g_k$ the term $v_{k-2}$ is omitted for $k=0$ and replaced by $p$ for $k=1$, the term $v_{k+2}$ is omitted for $k\ge h$, and $g_0$ has the additional term $-Jv_1$ that comes from $\dot p$. The sums telescope:
\begin{gather*}
 \sum_{k=j+1}^{h+1}g_k=J\bigl(S_j-v_h-v_{h+1}\bigr)\quad(0\le j\le h-1),\qquad g_{h+1}=Jv_{h-1},\\
 \sum_{k=0}^{h+1}g_k=J\bigl(p+v_0-v_h-v_{h+1}\bigr).
\end{gather*}
Hence
\[ \dot B=\dot v_0\cdot J(p+v_0-v_h-v_{h+1})+\sum_{j=0}^{h-1}\dot\theta_j\,u_j\cdot\bigl(S_j-v_h-v_{h+1}\bigr)+\dot\theta_h\,u_h\cdot v_{h-1}. \]
On a chain $u_j\cdot S_j=0$ for $0\le j\le h-1$: for $j\ge1$ this is \eqref{eq:local}, which by the proof of Proposition~\ref{prop:energy} is $E_{j+1}=E_j$ and holds also for $j=h-1$ with $v_{h+1}=v_h+u_h$; for $j=0$ it is \eqref{eq:pendant}, as in the proof of Proposition~\ref{prop:variational}.
The mirror condition $2v_h\cdot u_h=-1$ says that $(v_h+v_{h+1})\cdot u_h=0$, so $v_h+v_{h+1}=\nu\,Ju_h$ with $\nu=2v_h\cdot Ju_h$, and $\nu^2=4|v_h|^2-1$. Since $\sum_{j<h}\dot\theta_ju_j=-J(\dot v_h-\dot v_0)$,
\[ -\sum_{j=0}^{h-1}\dot\theta_j\,u_j\cdot(v_h+v_{h+1})=\nu\,u_h\cdot(\dot v_h-\dot v_0),\qquad -\dot v_0\cdot J(v_h+v_{h+1})=\nu\,u_h\cdot\dot v_0, \]
and $\dot v_0\cdot J(p+v_0)=0$ because $p+v_0$ and $\dot v_0$ are vertical. The derivative of the mirror condition is $u_h\cdot\dot v_h=-\dot\theta_h\,v_h\cdot Ju_h=-\frac12\nu\,\dot\theta_h$. Therefore
\[ \dot B=\dot\theta_h\bigl(-\tfrac12\nu^2+u_h\cdot v_{h-1}\bigr)=-\dot\theta_h\bigl(2|v_h|^2+u_{h-1}\cdot u_h\bigr)=-E\,\dot\theta_h, \]
since $u_h\cdot v_{h-1}=u_h\cdot v_h-u_h\cdot u_{h-1}=-\frac12-u_{h-1}\cdot u_h$.
\end{proof}

\begin{corollary}\label{cor:area}
Along a chain over a branch of $G$ at infinite energy, write
\[ z_h^2=M\,E^{e}\exp\bigl(a_1s+a_2s^2+a_3s^3+\dots\bigr) \]
with an integer $e$ and $s=E^{-1/2}$. Then
\[ a_2=0\qquad\text{and}\qquad B=\frac{\ii}2\bigl(e\,E-a_1E^{1/2}\bigr)+B_0+\frac{3\ii}2\,a_3\,s+O(s^2). \]
In particular:
\begin{enumerate}
\item[(i)] on a branch whose first and last corners are breaks, \[ z_h^2=\prod_s\bigl(K_s(2E)^{\ell_s}\bigr)^{2\sigma_s}\bigl(1-\ii\sqrt2\,\Omega\,E^{-1/2}-\Omega^2E^{-1}+O(E^{-3/2})\bigr) \] and $B=\ii\sum_s\sigma_s\ell_s\,E-\frac1{\sqrt2}\,\Omega\,E^{1/2}+O(1)$;
\item[(ii)] on a lost chain with $\Omega=0$, $z_h+1=O(s^3)$, so that $\kappa_b\ge\frac32$ unless $z_h$ is identically $-1$ on it, and $\kappa_b=\frac32$ if and only if the coefficient of $s$ in the expansion of $B$ is not zero.
\end{enumerate}
\end{corollary}
\begin{proof}
By the proof of Corollary~\ref{cor:lost} the coordinates of the chain are meromorphic functions of $s$, so $B$ is a Laurent series in $s$, and $z_h^2$ has an expansion of this form; here $e$ is an integer because $z_h$ is itself meromorphic in $s$, so that the order of $z_h^2$ in $s$ is even. By Lemma~\ref{lem:area}, $-2\ii\,dB=E\,d\log z_h^2$, and with $E=s^{-2}$,
\[ E\,d\log z_h^2=\bigl(-2e\,s^{-3}+a_1s^{-2}+2a_2s^{-1}+3a_3+\dots\bigr)\,ds. \]
The differential of a Laurent series has no term $s^{-1}ds$; so $a_2=0$, and integration gives the expansion of $B$.
(i) By Theorem~\ref{thm:second}, $e=2\sum_s\sigma_s\ell_s$ and $a_1=-\ii\sqrt2\,\Omega$. (ii) Here $e=0$, $M=1$, and $a_1=a_2=0$, so $z_h^2-1=a_3s^3+O(s^4)$.
\end{proof}

So $-\Omega/\sqrt2$ is the coefficient of $E^{1/2}$ in the area $B$ along the chain, and the lost chains with $\Omega=0$ are those along which the area stays bounded.

Let $x_h$ be the number of lost branches of $G$ on which $\Omega=0$. Each lost branch of $G$ carries exactly one chain with $z_h\to-1$, so there are $2s_h$ such branches of $W$, and $x_h$ of them have $\Omega=0$. By Corollary~\ref{cor:area}(ii), $\kappa_b\ge\frac32$ on these, so that $\varkappa_h\ge\frac12(2s_h-x_h)+\frac32x_h$ in \eqref{eq:Nsum}, and \eqref{eq:Nbound} improves to
\begin{equation}\label{eq:Nbound2}
 N_h\le D_h-s_h-x_h
\end{equation}
when the critical points are finite in number; and then equality in \eqref{eq:Nbound2} implies that $\kappa_b=\frac32$ on every lost chain with $\Omega=0$.

\begin{proposition}\label{prop:finite}
If the critical points are infinite in number, then $z_h$ is identically $-1$ on a lost chain, and $\Omega=0$ and $a_3=0$ on it. Consequently:
\begin{enumerate}
\item[(i)] for $h\le12$ the critical points are finite in number, and $N_h\le D_h-s_h$;
\item[(ii)] for every $h$, $N_h\le D_h-s_h+\frac12x_h$.
\end{enumerate}
\end{proposition}
\begin{proof}
$W$ is a curve (Theorem~\ref{thm:curve}), so if the critical points are infinite in number then $z_h$ is identically $-1$ on an irreducible component $C$ of $W$. The map $E$ is finite on $C$, so $C$ contains one of the two chains over a branch of $G$ at infinite energy (Theorem~\ref{thm:runs}(iii)). On this chain $z_h^2$ is identically $1$; so the branch is lost, $\Omega=0$ by Theorem~\ref{thm:second}, and $a_3=0$ by Corollary~\ref{cor:area}.
(i) By Corollary~\ref{cor:rate}, $\Omega\ne0$ on every lost branch for $h\le12$; the bound is then \eqref{eq:Nbound}.
(ii) The $2s_h-x_h$ lost chains with $\Omega\ne0$ lie in the curve $W'$ of \eqref{eq:Nsum} and have $\kappa_b=\frac12$, so $\varkappa_h\ge\frac12(2s_h-x_h)$, and the bound follows from \eqref{eq:NleD}.
\end{proof}
The condition $\Omega=0$ is arithmetic. By Lemma~\ref{lem:seg} the value at the end of a segment is $\lambda=2j/(j+1)$, where $j=e-s$ for the piece that contains the end corner, and $j=1$ if that corner is flat. Hence the terms of Corollary~\ref{cor:rate}(iii) are
\begin{equation}\label{eq:terms}
 \sqrt{\frac{2(j+2)}{j+1}},\qquad \sqrt{\frac2{j+1}+\frac2{j'+1}},\qquad \sqrt{\frac{(j+2)(j'+2)}{(j+1)(j'+1)}},\qquad 2,\qquad \frac{j+2}{2(j+1)}\ \text{or}\ 1
\end{equation}
for a half break of type (H1), for a pair of type (H3) between segments of opposite signs and of the same sign, for a step between breaks with $\theta=0$, and for the end of the chain.

\begin{proposition}\label{prop:xh}
\begin{enumerate}
\item[(i)] Write each term of \eqref{eq:terms} as a rational multiple of $\sqrt d$ with $d$ a squarefree positive integer. Then $\Omega=0$ if and only if, for every $d$, the terms with this $d$ add up to $0$ with their signs.
\item[(ii)] $x_h$ is twice the number of triples formed by a word whose corners $0$, $1$, and $h$ are breaks, a sign pattern of it up to a change of all signs that satisfies \eqref{eq:lostrule}, and a choice of the signs of the terms of $\Omega$ for which the sum is $0$.
\item[(iii)] If $\Omega=0$ on a lost branch, then corners $0$ and $1$ are breaks and the word contains either a pair of type {\rm(H3)} whose term is rational, or a half break of type {\rm(H1)} next to an end with $2(j+1)(j+2)$ a square ($j=7,\ 48,\ 287,\dots$).
\item[(iv)] For $h\ge13$,
\[ x_h\ \ge\ 8\,(h-12)\binom{h-13}{\lfloor (h-13)/2\rfloor} ; \]
in particular, $x_h>0$ for every $h\ge13$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The square roots of distinct squarefree positive integers are linearly independent over $\mathbb Q$~\cite[Theorem~2]{Besicovitch}.
(ii) By Corollary~\ref{cor:rate}(i) corner $1$ is a break, and by Proposition~\ref{prop:gaps} the branches of a word and sign pattern correspond to the choices of the signs of the terms, two branches (the two values of $r$) for each choice.
(iii) The rational terms other than those named are the terms $2$ and the term of the end of the chain, which is $1$ or lies strictly between $\frac12$ and $1$; a sum of such terms with signs is not $0$.
(iv) Let $a,b\ge2$ with $a+b=h-9$, and consider the word that consists of $a$ breaks, a segment with runs of lengths $(2,1)$ and the sign $+$, two breaks, a segment with runs $(1,2)$ and the sign $-$, and $b$ breaks. As for $h=13$ it satisfies \eqref{eq:lostrule}, and the terms of $\Omega$ are $\sqrt3,\sqrt3,1,1$ and $n=h-13$ terms $2$. The sum vanishes for $2\cdot2\binom{n}{\lfloor n/2\rfloor}$ choices of the signs (for even $n$ the two $1$'s cancel and the $n$ terms $2$ sum to $0$, while for odd $n$ the two $1$'s add to $\pm2$ and the $n$ terms $2$ sum to $\mp2$), and there are $h-12$ such words.
\end{proof}

So the vanishing of $\Omega$ requires a coincidence among the values at the ends of the segments, and (ii) reduces the computation of $x_h$ to a count of words. By Corollary~\ref{cor:rate}, $x_h=0$ for $h\le12$; the next values are
\begin{center}
\begin{tabular}{r|rrrrrrrrrrrr}
$h$ & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\\hline
$x_h$ & 8 & 16 & 56 & 112 & 328 & 648 & 1904 & 3808 & 11888 & 25116 & 79352 & 176572
\end{tabular}
\end{center}
(Section~\ref{sec:numerics}). In this range $x_h$ is between $1.6\cdot10^{-5}$ and $4.2\cdot10^{-5}$ times the number $2s_h$ of lost branches.
For $h\le16$ the branches with $\Omega=0$ belong to the words of (iv) and to those obtained from them by lengthening the two runs of length $2$; from $h=17$ on there are others. Some use the same cancellation $\sqrt q+1-\sqrt q-1$ with other ends ($q=\frac52$ for segments with runs $(1,2,1)$, $q=\frac83$ with additional segments of one corner attached by unlike breaks); in others the term of a pair of type (H3) between segments of the same sign is rational, as in $\sqrt3+\frac32+\frac32-\sqrt3-1-2$ for four segments of two corners with the signs $++--$ ($h=17$).
Numerical computation indicates that the vanishing is exactly of the third order on these chains. By Corollary~\ref{cor:area}, $|z_h+1|\approx\frac12|a_3|\,|E|^{-3/2}$ on a lost chain with $\Omega=0$ and $a_3\ne0$.
We computed $a_3$ on all $18768$ lost chains with $\Omega=0$ for $13\le h\le21$, and it is nonzero on each of them: the smallest value of $|a_3|$ is
$0.580$, $0.276$, $0.276$, $0.092$, $0.102$, $0.077$, $0.022$, $0.011$, and $0.015$ for $h=13,\dots,21$ (Section~\ref{sec:numerics}).
This smallest value tends to decrease as the number of branches grows, and the computation does not rule out that $a_3$ vanishes on some branch for larger $h$.

\begin{conjecture}\label{conj:lost}
For every $h$, $a_3\ne0$ on every lost chain with $\Omega=0$; equivalently, $z_h$ is not identically $-1$ on these chains and $\kappa_b=\frac32$.
\end{conjecture}
By Proposition~\ref{prop:finite} the conjecture implies that the critical points are finite in number for every $h$. With \eqref{eq:Nsum} it implies that $N_h=D_h-s_h-x_h$ whenever the critical points are nonsingular solutions (Conjecture~\ref{conj:nondeg}); for $h=13$ this is $N_{13}=D_{13}-s_{13}-8$.
For $h\le12$ there are no lost chains with $\Omega=0$, and $N_h=D_h-s_h$ as soon as the critical points are nonsingular solutions.

\begin{remark}[Growth of $s_h$]
The ratio $s_{h+1}/s_h$ is $2.60$ at $h=10$, $2.71$ at $h=19$, and $2.75$ at $h=25$. The numbers $s_h$ are small compared with $D_h$:
$s_h/D_h=2.2\%$, $0.57\%$, $0.29\%$ at $h=11,20,26$.
\end{remark}

\subsection{Asymptotics of \texorpdfstring{$N_h$}{N\_h}}
\begin{corollary}\label{cor:asym}
For every $h$, $N_h\le D_h$, so that $\limsup_hN_h/(3^h\sqrt h)\le2/\sqrt\pi$. If all critical points are nonsingular solutions and the rates $\kappa_b$ on the branches with $z_h\to-1$ are bounded by a constant independent of $h$, then
\[ N_h\sim\frac{2}{\sqrt\pi}\,3^h\sqrt h. \]
\end{corollary}
\begin{proof}
The first statement is Corollary~\ref{cor:D} with \eqref{eq:constant}. Under the hypotheses $N_h=D_h-\varkappa_h$, as noted after \eqref{eq:NleD}, and $0\le\varkappa_h\le2\kappa\,3^{h+1}$, where $\kappa$ is the bound for the rates, because $W$ has $2\cdot3^{h+1}$ branches (Theorem~\ref{thm:runs}); this is $O(D_h/\sqrt h)$.
\end{proof}
\begin{conjecture}\label{conj:asym}
$N_h\sim\dfrac{2}{\sqrt\pi}\,3^h\sqrt h$. In particular $N_h/N_{h-1}\to3$.
\end{conjecture}
The ratio $N_h/(3^h\sqrt h)$ is $1.051$ at $h=11$ (Table~\ref{tab:counts}), and for $h=26$ the values $D_h-3s_h$ and $D_h-s_h$, between which $D_h-s_h-x_h$ lies, give $1.100$ and $1.106$, approaching $2/\sqrt\pi=1.128$ slowly from below (Figure~\ref{fig:ratio}).
The ratios $N_h/N_{h-1}$ in Table~\ref{tab:counts} decrease toward $3$ accordingly.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.78\textwidth, height=0.42\textwidth, xlabel={$h$}, ylabel={count${}/(3^h\sqrt h)$}, xmin=0, xmax=27, ymin=0.6, ymax=1.4,
  legend pos=south east, legend cell align=left, legend style={font=\small, draw=none}, tick label style={font=\small}, label style={font=\small}]
\addplot[black, dashed, domain=0:27, samples=2] {1.12838};
\addlegendentry{$2/\sqrt\pi$}
\addplot[black, mark=o, mark size=1.6pt] coordinates {(1,1.33333) (2,1.09994) (3,1.06917) (4,1.04938) (5,1.04902) (6,1.05058) (7,1.05526) (8,1.06018) (9,1.06539) (10,1.07032) (11,1.07496) (12,1.07922) (13,1.08309) (14,1.08659) (15,1.08975) (16,1.09259) (17,1.09515) (18,1.09744) (19,1.09951) (20,1.10137) (21,1.10305) (22,1.10457) (23,1.10595) (24,1.10720) (25,1.10833) (26,1.10936)};
\addlegendentry{$D_h$ (run formula)}
\addplot[black, only marks, mark=*, mark size=1.6pt] coordinates {(1,0.66667) (2,0.78567) (3,0.89810) (4,0.93827) (5,0.96804) (6,0.98674) (7,1.00341) (8,1.01760) (9,1.03043) (10,1.04156) (11,1.05120)};
\addlegendentry{$N_h$ (computed)}
\addplot[black, only marks, mark=x, mark size=2.2pt] coordinates {(12,1.05940) (13,1.06639) (14,1.07235) (15,1.07750) (16,1.08197) (17,1.08588) (18,1.08933) (19,1.09238) (20,1.09509) (21,1.09749) (22,1.09963) (23,1.10154) (24,1.10326) (25,1.10480) (26,1.10618)};
\addlegendentry{$N_h$ (conjectured)}
\end{axis}
\end{tikzpicture}
\caption{The generic count $D_h$ and the values of $N_h$, divided by $3^h\sqrt h$, against the limit $2/\sqrt\pi$ of Proposition~\ref{prop:genfun}. The values of $N_h$ for $h\ge12$ are the conjectural values $D_h-s_h-x_h$; the correction $x_h$ is invisible at this scale ($x_h/D_h<2\cdot10^{-6}$ for $h\le24$; for $h=25$ and $26$ the value $D_h-s_h$ is shown).}\label{fig:ratio}
\end{figure}

\section{Computations}\label{sec:numerics}

This section describes the computations on which the numerical statements of the paper rest: the values of $N_h$, the polynomial of the area for $20$ sides, the trace test for $h=11$, the nondegeneracy of the critical points, the mixed volumes, the enumeration of the lost branches, and the third coefficient on the exceptional branches.

\subsection{The values of \texorpdfstring{$N_h$}{N\_h}}\label{sec:values}
For $h\le11$ the energy form \eqref{eq:zw}, with $z_h=w_h=-1$ substituted, was solved by polyhedral homotopy continuation
\cite{HC}, and the distinct nonsingular solutions of several runs with different random start
systems were collected. Their number is $D_h-s_h$ in every case (Table~\ref{tab:counts}).
For $h\le10$ each of these solutions was certified by interval arithmetic \cite{cert} to be a nonsingular solution, distinct from the others. Nonsingular solutions are isolated, so $N_h\ge D_h-s_h$, and with Proposition~\ref{prop:finite}(i)
\[ N_h=D_h-s_h\qquad(h\le10). \]
Moreover every critical point is then one of the certified solutions, so for $h\le10$ all critical points are nonsingular solutions; this is the hypothesis of Theorem~\ref{thm:morse}. (The equations of \eqref{eq:zw} are
constant-coefficient triangular combinations of \eqref{eq:unit}--\eqref{eq:pendant}, with $2\xi_h=1$ in place of $4\xi_h^2=1$, so a solution is nonsingular for one system exactly when it is for the other.)
For $h=11$ the $617610$ solutions are numerical and not certified.

Reference~\cite{BLP} reports counts of solutions of the critical equations---by Gr\"obner bases for $h\le7$, and by interval-arithmetic certification for $2\le h\le10$ (together giving the values of $N_h$ for $h\le7$, the count $18884$ for $h=8$, equal to the degree of the reconstructed polynomial, the lower bounds $60846$ for $h=9$ and $194482$ for $h=10$, and the numbers of real solutions)---and observes that consecutive ratios appear to tend to $3$.

\begin{table}[ht]
\begin{tabular}{rrrrrrl}
\toprule
$h$ & sides & $N_h$ & $N_h/N_{h-1}$ & real & $B_h$ & status \\
\midrule
1 & 4 & 2 & & 2 & 2 & proved \\
2 & 6 & 10 & 5.000 & 6 & 2 & proved \\
3 & 8 & 42 & 4.200 & 14 & 8 & proved \\
4 & 10 & 152 & 3.619 & 34 & 10 & proved \\
5 & 12 & 526 & 3.461 & 78 & 32 & proved \\
6 & 14 & 1762 & 3.350 & 172 & 44 & proved \\
7 & 16 & 5806 & 3.295 & 370 & 128 & proved \\
8 & 18 & 18884 & 3.252 & 816 & 186 & proved \\
9 & 20 & 60846 & 3.222 & 1704 & 512 & proved \\
10 & 22 & 194490 & 3.196 & 3694 & 772 & proved \\
11 & 24 & 617610 & 3.176 & 7656 & 2048 & numerical\\
\bottomrule
\end{tabular}
\smallskip
\caption{Numbers of critical points. For $h\le10$ the value of $N_h$ is proved (Proposition~\ref{prop:finite} and certified solutions); for $h=11$ it is the number of solutions found numerically. The column ``real'' counts the solutions with $|\operatorname{Im}y_0|<10^{-8}$ and $\bigl||z_k|-1\bigr|<10^{-8}$ for all $k$, and $B_h$ is the Morse bound of Theorem~\ref{thm:morse}.}\label{tab:counts}
\end{table}

\subsection{The polynomial of the area for 20 sides}\label{sec:poly20}
For $h=9$ we computed the minimal polynomial of the optimal area by the method used in \cite{BLP} for $16$ and $18$ sides. The areas of the $60846$ critical points were computed to $220000$ digits by Newton's method, and the product of the factors $x-A$ over all of them
was formed in ball arithmetic (FLINT), which gives its coefficients with errors below $10^{-188324}$. Their common denominator, an integer of $66094$ digits, was found by continued fractions; multiplied by it, every coefficient lies within $10^{-122242}$ of an integer.
The result is a primitive polynomial $P$ of degree $60846$ with integer coefficients of up to $97761$ digits and leading coefficient
\[ 2^{160843}\cdot3^{30998}\cdot5^{3247}\cdot7^{380}\cdot11^{8}\cdot13^{131}\cdot17^{36}\cdot29^{2}\cdot37^{28}\cdot41^{28}\cdot101^{2}. \]
The following tests are those of \cite{BLP}. Eight critical points chosen at random were refined to $1500$ digits from the equations of \cite{BLP}; at each of their areas $|P|$ is less than $10^{-530}$ times its value at distance $10^{-1000}$.
The optimal area, refined in the same way, agrees with the root of $P$ to the $1000$ digits compared, and $P$ changes sign within $10^{-1400}$ of it. Modulo $1073741789$, $998244353$, and $754974721$ the degrees of the irreducible factors of $P$ are
\begin{align*}
1073741789:\quad &1,\ 2,\ 27,\ 229,\ 326,\ 569,\ 596,\ 3391,\ 3947,\ 9249,\ 14548,\ 27961;\\
998244353:\quad &1,\ 2,\ 3,\ 89,\ 216,\ 60535;\\
754974721:\quad &7,\ 41,\ 137,\ 433,\ 2527,\ 3566,\ 5281,\ 6089,\ 7239,\ 35526,
\end{align*}
and the only numbers that are sums of degrees in all three lists are $0$ and $60846$. So $P$ is irreducible over $\mathbb Q$.
As for $16$ and $18$ sides in \cite{BLP}, the passage from numerical roots to integer coefficients is not a formal proof that $P$ is the polynomial of the area: the solution set is complete by the preceding subsection, but the integrality of the coefficients is observed, with a margin of $122242$ digits, and not proved. With this reservation, the optimal area of the small polygon with $20$ sides has degree $60846=N_9$.
The first digits of the area are
\[0.77685875600108768954403897411198825029536870271598.\]

\subsection{Completeness for \texorpdfstring{$h=11$}{h = 11}: the trace test}
For $h\le10$ the solution sets are complete by Section~\ref{sec:values}. For $h=11$ completeness is tested as follows. The last equation of \eqref{eq:zw}, in the form
$P_h+Q_h=s$ with $z_h=-1$, is linear: the critical points are the slice $s=1$ of a fixed curve. For a generic family of parallel hyperplanes, the sum of a linear function over a complete set of intersection points with a curve is an affine-linear function of $s$; if the function takes distinct values at these points, its sum over a set containing some but not all of the points of an irreducible
component is not \cite[Corollary~2.2 and Theorem~3.6]{SVW}, \cite[Propositions~3 and~4]{LRS}. The family used here is not generic, so these theorems do not apply to it as stated, and we use the test as a numerical check, whose sensitivity is measured by removing a solution. All solutions were tracked to four further values of $s$, and the
finite differences of the sums of $y_0$, $z_0$, $z_{h-1}$, and $w_0$ were computed. The second and higher differences
are below $2\cdot10^{-13}$ in relative size, while removing a single solution, in two trials, produces second differences
between $3\cdot10^{-11}$ and $1.4\cdot10^{-9}$. The test cannot detect a whole component
of the curve on which no solution was found.

\subsection{Nondegeneracy of the critical points}
By Theorem~\ref{thm:runs}(iii) only finitely many chains are degenerate. For the critical points computed, the smallest value of $|\gamma_i|/(|P_iw_{i-1}|+|Q_iz_{i-1}|)$ over all critical points and all $i$ is
$7.6\cdot10^{-2}$, $1.4\cdot10^{-2}$, $1.5\cdot10^{-2}$, $4.2\cdot10^{-3}$, $4.5\cdot10^{-3}$,
$1.2\cdot10^{-3}$, $4.2\cdot10^{-4}$, $2.5\cdot10^{-4}$, $3.3\cdot10^{-5}$, $4.7\cdot10^{-5}$ for $h=2,\dots,11$, and the smallest value of $|t|$ is
$2.0\cdot10^{-1}$, $4.6\cdot10^{-2}$, $7.5\cdot10^{-4}$, $2.1\cdot10^{-3}$, $9.0\cdot10^{-4}$, $4.7\cdot10^{-4}$, $6.4\cdot10^{-4}$, $1.1\cdot10^{-4}$, $6.7\cdot10^{-5}$, $9.1\cdot10^{-6}$
for $h=2,\dots,11$. The solutions are computed in double precision. The largest recorded residual $|z_kw_k-1|$ is $1.1\cdot10^{-11}$, $3.5\cdot10^{-10}$, $7.3\cdot10^{-8}$ for $h=7,8,9$, and the largest residual of the equations \eqref{eq:zw} is $4.1\cdot10^{-9}$ for $h=11$; these are at least three orders of magnitude below the values above. For $h\le6$ and $h=10$ no residuals were recorded. For $h=1$ the two critical points have $t=\mp\frac{\sqrt3}2$ and $\gamma_1\ne0$.
So, numerically, for $h\le10$ every critical point, and for $h=11$ every critical point found, is nondegenerate; for $h\le10$ the critical points then correspond one-to-one with the nondegenerate points of $G$ with $T=0$ (Proposition~\ref{prop:countG}).

\subsection{The mixed volumes}
The mixed volumes $\MV_h$ of the critical system in the coordinates $P_i$, $Q_i$, and $\ii y_0$ were computed with the software of \cite{HC} for $h\le18$. They equal the values of $D_h$ in Table~\ref{tab:formula} in all eighteen cases, which is Conjecture~\ref{conj:generic} for $h\le18$.

\subsection{The lost branches}
The numbers $s_h$ are obtained from \eqref{eq:lostrule} by counting the words and sign patterns that satisfy it, with their weights, for $h\le26$.
The numbers $x_h$ are computed from Proposition~\ref{prop:xh}(ii) in exact arithmetic for $h\le24$: the beginnings of the words up to a segment, and their possible ends, are grouped by the values of $\sum\sigma_s\ell_s$, of $\prod K_s^{\sigma_s}$, and of the coefficients of the square roots in the partial sum of $\Omega$, and matched. This gives $x_h=0$ for $h\le12$ and the values of $x_h$ given after Proposition~\ref{prop:xh}.

\subsection{The third coefficient on the exceptional branches}
For $13\le h\le21$ and each word that carries lost branches with $\Omega=0$, every branch of $G$ of that word was computed by Newton's method in multiprecision arithmetic, starting from its leading solution (Lemmas~\ref{lem:seg} and~\ref{lem:breaks}). The branches with $|z_h^2-1|<10^{-12}$ at $E=10^{12}$ are the lost branches with $\Omega=0$. On each of them $\log z_h^2$ was expanded in powers of $s$, using
\[ z_h^2=-\prod_{i=0}^{h}\frac{T_i-\gamma_{i+1}}{T_i+\gamma_{i+1}},\qquad T_i=\rho_i+\rho_{i+1}-1\ (i<h),\quad T_h=-1, \]
where $\gamma_{i+1}^2=T_i^2-4\rho_i\rho_{i+1}$ for $i<h$ and $\gamma_{h+1}^2=1-4\rho_h$, which involves the invariants only. The expansion is a fit of eight terms to the values at $E=10^8,10^{10},\dots,10^{22}$, computed with at least $145$ digits; on the branches where this fit does not meet the tolerances below, which belong to words with long runs of breaks, it is a fit of twelve terms to the values at $E=10^{10},10^{12},\dots,10^{32}$, computed with at least $225$ digits.
On every branch the fitted expansion has $e=0$, $|\log M|<10^{-30}$, $|a_1|<10^{-25}$, $|a_2|<10^{-18}$, and a value of $a_3$ with $|a_3|\ge0.0105$. These values are numerical: the branches are approximate solutions refined by Newton's method, and the truncation error of the fit is not bounded rigorously.

\section{Open problems}\label{sec:conj}

\begin{conjecture}\label{conj:nondeg}
For every $h$, all critical points are nonsingular solutions (in particular, isolated) and nondegenerate in the sense of Section~\ref{sec:gram}. Consequently
$2^{h-1}\le B_h\le N_h=D_h-\varkappa_h$, with $\varkappa_h$ as in \eqref{eq:Nsum}.
\end{conjecture}
For $h\le10$ the critical points are nonsingular solutions and, numerically, nondegenerate (Section~\ref{sec:numerics}). A proof for all $h$ would make Theorem~\ref{thm:morse} unconditional and turn the inequality $N_h\le D_h-\varkappa_h$ of \eqref{eq:NleD} into an equality. The critical points are finite in number for $h\le12$, and for every $h$ if Conjecture~\ref{conj:lost} holds (Proposition~\ref{prop:finite}); in that case the bound \eqref{eq:Nbound2} is unconditional.
The following problems also remain open.

\begin{enumerate}
\item \emph{The exceptional lost chains.} Prove Conjecture~\ref{conj:lost}: on a lost chain with $\Omega=0$ the coefficient $a_3$ of Corollary~\ref{cor:area}, which is $-\frac{2\ii}3$ times the coefficient of $E^{-1/2}$ in the area $B$, does not vanish. Together with the nonsingularity of the critical points, this is what separates the bound \eqref{eq:Nbound2} from the value of $N_h$.
A closed formula for $a_3$, like the one for $\Omega$ in Proposition~\ref{prop:gaps}, would decide whether it can vanish together with $\Omega$. The first case with $x_h\ne0$ is $h=13$, where the conjecture gives $N_{13}=6130026$ against $D_{13}-s_{13}=6130034$.
\item \emph{The growth of $x_h$.} By Proposition~\ref{prop:xh}, $x_h$ grows at least like $2^h$, and for $h\le24$ it is a small proportion of $s_h$; its rate of growth is not known. Since $x_h\le2s_h$, it does not affect the asymptotics of $N_h$, which would follow from a uniform bound for the rates $\kappa_b$ (Corollary~\ref{cor:asym}).
\item \emph{A lower bound.} Find a lower bound for $N_h$ with rate greater than $2$. Theorem~\ref{thm:morse} cannot provide one, since it counts real critical points. By \eqref{eq:Nsum}, a lower bound of the right order would follow from the nonsingularity of the critical points and a bound for $\varkappa_h$.
\item \emph{The mixed volume.} Prove that the right-hand side of \eqref{eq:runformula} is the mixed volume $\MV_h$ (Conjecture~\ref{conj:generic}), a purely combinatorial statement.
\item \emph{Irreducibility.} Prove Conjecture~\ref{conj:degree}: the degree of the optimal area equals $N_h$ exactly when the eliminant of the area is irreducible, which holds for the polynomials computed for $2\le h\le9$ (\cite{BLP} and Section~\ref{sec:poly20}).
\end{enumerate}

\section*{Data and code}
The programs used for the computations of Section~\ref{sec:numerics} are available, with their output, at \url{https://github.com/shankarsivarajan/blp-algebraic-degree}, together with programs that check the formulas of Sections~\ref{sec:infinity} and~\ref{sec:lost} numerically for small $h$. The polynomials of the area for $16$, $18$, and $20$ sides are deposited at Zenodo \cite{data}.

\section*{Acknowledgments}

The author expresses gratitude for the contributions of Claude Fable 5.2.

\end{document}